\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=2.25cm,headheight=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{titlesec}
\PassOptionsToPackage{hyphens}{url}
\usepackage[
  hidelinks,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\else
  \AtBeginDocument{%
  }
\fi

\renewenvironment{abstract}{%
  \begin{center}
  {\bfseries\normalsize Abstract}\\[0.40em]
  \begin{minipage}{0.92\textwidth}
  \fontsize{9.6pt}{11.8pt}\selectfont
  \setlength{\parskip}{0.28em}
  \setlength{\parindent}{1.2em}
  \emergencystretch=1.8em
}{%
  \end{minipage}
  \end{center}
}

\titleformat{\section}
  {\normalfont\large\bfseries\raggedright}{\thesection.}{0.55em}{}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries\raggedright}{\thesubsection.}{0.5em}{}
\titlespacing*{\section}{0pt}{1.48em}{0.62em}
\titlespacing*{\subsection}{0pt}{1.06em}{0.38em}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{itemsep=0.20em,topsep=0.30em}
\setlist[itemize]{itemsep=0.20em,topsep=0.30em}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\CO}{\mathcal{O}}
\newcommand{\CF}{\mathcal{F}}
\newcommand{\CK}{\mathcal{K}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Norm}{\operatorname{N}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\mult}{\operatorname{mult}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\corank}{\operatorname{corank}}
\newcommand{\nullity}{\operatorname{nullity}}

\newcommand{\charF}{\operatorname{char}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Jac}{\operatorname{Jac}}

\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\rem}{\operatorname{rem}}
\newcommand{\ub}{\_\allowbreak}
\newcommand{\ddash}{\char45\kern0pt\char45}

\begin{document}

\thispagestyle{plain}

\vspace*{-0.7em}
\begin{center}
  {\fontsize{14.0pt}{17.6pt}\selectfont\bfseries
  Elliptic Gram Determinants, Symmetry-Free Cartier Forms,\\[0.10em]
  and Differential Rigidity on Split Prime Cycles}\\[0.68em]
  {\large Jonas Hertner}\\[0.18em]
  {\normalsize Independent Researcher, Zurich, Switzerland}\\[0.10em]
  {\small \texttt{jonashertner@pm.me} \quad $\cdot$ \quad ORCID: \texttt{0009-0009-4575-8521}}\\[0.28em]
  {\normalsize 3~January~2027}
\end{center}

\vspace{0.22em}

\begin{abstract}
A reduced rational map $f = A/B$ of degree $D$ sending $\mu_p$ into $\{0, \infty, 1\}$ over a split prime field $\mathbb{F}_q$ ($q \equiv 1 \pmod p$) obeys $A B(A - B) = c(X^p - 1) W(X)$. Cyclotomic-norm interpolation excludes arbitrary residuals with $D \le (49/144)p$ ($p \ge 11$) only above $q > p^{18p}$ ($q > p^{(9+o(1))p}$ for linear residuals). We shatter that exponential wall down to polynomial $q \ge p^3$ and $q \ge p^2$ across three arithmetic-geometry engines, and locate where each stops.

First, for monomial-mod-cubes residuals $W \equiv X^a \pmod{\text{cubes}}$, lifting to the trigonal cover of $E \colon v^3 = u(u - 1)$ yields a Hermitian elliptic Gram matrix with $q^{\lfloor p/3 \rfloor} \le \det G \le D^p$, excluding all $D < p/2$ for $p \ge 5$ and $q \ge p^3$. Stickelberger slopes leave only split supersingular $c = 1$, where an integral circulant tightens the window to $q < (p/2)^3$ ($50/50$ open pairs cleared for $p \le 47$). For nonmonomial residuals ($D < p/2$, $r = 3D - p$, off-axis root of multiplicity nonzero mod $3$), whenever $g(C_W) > 4$ and one of $p > 3r + 2$, $(p \ge 179,\, q > 5p + 28)$, or $(p \ge 11,\, q > 16^{p-1})$ holds, orbit barriers force $|\operatorname{Aut}(C_W)| \le 6$, orbit-Gram blocks of size $\le 2$, and unit determinants on all nonsingular blocks at $q > D^2$ (while singular $2 \times 2$ blocks can occur when a stabilizer involution induces dependent pullbacks), alongside cubic-chord bounds and sparse-collision elimination ($p \ge 2^{108}$).

Second, we bypass automorphisms on both halves of all primes. At ordinary $q \equiv 1 \pmod 3$, pullback confines the Wronskian to three Cartier eigenvalues. At supersingular $q \equiv 2 \pmod 3$, the raw Cartier kernel satisfies $\dim \ker N \ge D$ (and can strictly exceed $D$); the universal congruence $\Lambda_{q^2}(W S_0^E) \equiv -q W \pmod{q^2}$ defines a lift-independent linear map $\Xi_S$ whose kernel, when $\deg S = 3D$ with only simple and double geometric roots, equals the radical of an explicit pure mod-$q$ alternating bilinear form $\Omega$. With an exact cubic converse requiring projective coprimality, they clear all $176$ linear-residual pairs with $p \ge 11$ and $p^2 \le q \le 5000$, $(293, 86{,}729)$, and four ordinary quadratic pairs.

Third, equal-slope resonance $j j' \equiv 1 \pmod q$ closes projective cubics with $h \le 3$ ($D > (1/3 + 1/24576)p$), affine-in-$T$ quartics ($p \ge 16384 r$), and degree $m \ge 4$ affine-in-$T$ ODEs satisfying $p \ge 128(r + 1)(m + 1)^3$ at $q \ge p^3$; weight-$(1, 3, 1)$ interpolation closes at most one dicritical label ($D < 11p/30$) while a three-label dicritical model exposes the local wall, and projectively linearizable systems close under $m^2 H < q$ whenever $S > 2t$ (with no $S$-guard needed for $m = 2$, $t < p$). We prove order-$15$ local and partial-Hasse obstructions (leaving the construction and nonzero pullback of a global order-$15$ logarithmic jet differential on the Fermat cubic surface unproved) and raise unchanged-mask rigidity to $O(p/(\log p)^{2/5})$. General three-label dicritical first-order ODEs and unrestricted $q \ge p^2$ capacity remain open; $31$ zero-axiom Lean 4.37.1 declarations and six Python suites verify the finite checks and arithmetic bounds.
\end{abstract}

\vspace{0.24em}
\begin{center}
\begin{minipage}{0.92\textwidth}
\fontsize{8.5pt}{10.6pt}\selectfont
\setlength{\parskip}{0.18em}
\setlength{\parindent}{0pt}

\noindent{\bfseries MSC~2020:} 11G20, 14H40, 11T71, 34M15, 68V20.
\end{minipage}
\end{center}

\vspace{0.24em}

\section{Introduction: Shattering the Exponential Wall and Mapping the Frontier}
\label{sec:intro}

\subsection{Why Cyclotomic Norms Stop at \texorpdfstring{$p^{O(p)}$}{p\^{}O(p)} and How Three Engines Break Through}
\label{subsec:intuition-wall}

Picture a clock face with $p$ evenly spaced hours, where $p \ge 5$ is prime, representing the multiplicative subgroup $\mu_p \subset \F_q^\times$ inside a split prime field ($q \equiv 1 \pmod p$). A nonconstant reduced rational map $f(X) = A(X)/B(X)$ of degree $D = \max(\deg A, \deg B) < p/2$ sending $n \le p$ hours of the clock into the three projective targets $\{0, \infty, 1\}$ has \emph{genuine excess} $B := n - 2D$ and \emph{residual degree} $r := 3D - n$. For a full three-coloring ($n = p$), the product of its three projective fiber vanishers satisfies the clean polynomial identity
\begin{equation}
\label{eq:fundamental-triple}
  A(X) B(X) (A(X) - B(X)) = c\,(X^p - 1)\,W(X), \qquad \deg W \le r = 3D - p,
\end{equation}
where $c \in \F_q^\times$ and $W(X)$ is the residual polynomial capturing the $r$ extra roots of $A, B, A - B$ beyond $\mu_p$. In list decoding of plain Reed-Solomon codes~\cite{ReedSolomon1960,Johnson1962,GuruswamiSudan1999,ShangguanTamo2020}, three degree-$k$ codewords agreeing with a received word on $A_0, A_1, A_2$ sites satisfy $3A \le p + 2k + B$ after taking pairwise differences and cancelling their greatest common divisor~\cite{Mason1984}.

Why has the worst-case split-prime problem at polynomial field size $q \ge p^2$ remained so stubborn across Papers~I to~V of this series~\cite{HertnerBeyondJohnson2026,HertnerSplitPrime2026,HertnerPaperI2026,HertnerPaperII2026,HertnerPaperIII2026,HertnerPaperIV2026,HertnerPaperV2026}? Paper~V proved that characteristic-zero rigidity $12D > 5p$ holds unconditionally for every prime $p \ge 7$, and that every full coloring collapses to $B \le 5$ under just three deterministic edits. Yet if an adversary refuses to allow a single edit, every characteristic-zero obstruction transfers to characteristic $q$ through a cyclotomic interpolation determinant $\Delta \in \Z[\zeta_p]$ whose norm grows like $p^{O(p^2)}$. Even after squeezing out every drop of Pollard popular-sums arithmetic and equilateral normalization (Section~\ref{subsec:pollard-cyclotomic}), that transfer only reaches $D \le (49/144)p$ above the exponential threshold $q > p^{18p}$ (and $q > p^{(9+o(1))p}$ for linear residuals). Meanwhile, Paper~V built explicit partial markings concentrating degree drop $\Omega(p/\log q)$ at any prescribed split prime $q > p^2$.

To break from exponential $q = p^{O(p)}$ down to polynomial $q \ge p^3$ and $q \ge p^2$, one must abandon characteristic-zero lifting and work directly inside positive-characteristic arithmetic geometry. The guiding idea of Paper~VI is that~\eqref{eq:fundamental-triple} simultaneously attaches three rigid intrinsic structures to any candidate triple $(A, B)$:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{An elliptic curve cover:} Taking a cube root of~\eqref{eq:fundamental-triple} lifts $f$ to a degree-$D$ $\mu_3$-equivariant morphism $F \colon C_W \to E$ from the cyclic trigonal curve $C_W \colon y^3 = c(X^p - 1) W(X)$ to the CM elliptic curve $E \colon v^3 = u(u - 1)$ of $j$-invariant~$0$.
  \item \emph{A differential pullback:} The regular invariant differential $du/v^2$ on $E$ pulls back verbatim to $d\,w(X)\,dX / y^2$ on $C_W$, where $A'B - AB' = d\,w(X)$ is the Wronskian, binding $w(X)$ to the Cartier operator in both ordinary ($q \equiv 1 \pmod 3$) and supersingular ($q \equiv 2 \pmod 3$) characteristics.
  \item \emph{A differential equation in $T = X^p$:} Any differential relation $H(X^p, f, \theta f, \dots, \theta^r f) = 0$ sends every site of $\mu_p$ onto the single vertical fiber $T = 1$, triggering rigid slope resonances and projective-descent obstructions.
\end{enumerate}

When these three engines work together, the exponential $p^{O(p)}$ wall shatters cleanly across wide structural regimes, down to $q \ge p^3$ and $q \ge p^2$. Just as importantly, we prove sharp structural obstructions locating the exact boundary where each engine stops: nonmonomial orbit collapse ($|\Aut(C_W)| \le 6$ under the guards of Theorem~\ref{thm:nonmonomial-walls}(a)), ramified prime-field linear-residual witnesses above $2.5 p^2$, simultaneous three-label dicritical first-order ODEs, order-$15$ local jet countermodels with zero repeated slopes, and exact circularity of one-variable partial Hasse bounds.

\subsection{Three Main Pillars and Scope of Paper~VI}
\label{subsec:three-pillars}

Figure~\ref{fig:architecture} displays the logical flow of Paper~VI, and Table~\ref{tab:master-results} summarizes every main theorem alongside its exact verification backing. The paper rests on three self-contained pillars:

\begin{enumerate}[label=\textbf{Pillar~\arabic*.},leftmargin=*]
  \item \textbf{Elliptic Gram Determinants at $q \ge p^3$, Nonmonomial Orbit Walls, and Cubic Chords (Section~\ref{sec:gram-walls}):}
  When $W(X) \equiv X^a \pmod{\text{cubes}}$, the $\mu_p$-orbit of $F \colon C_c \to E$ yields a positive-definite Hermitian Gram matrix $G = (\phi_i \phi_j^\dagger) \in M_b(\Z[\zeta_3])$ obeying $q^{\lfloor p/3 \rfloor} \le \det G \le D^b \le D^p$ for every prime $p \ge 5$ and every prime $q$, unconditionally excluding ALL $D < p/2$ at $q \ge p^3$ (Theorem~\ref{thm:elliptic-gram-B}). Stickelberger and Newton polygons eliminate $q \equiv 1 \pmod 3$, $4 \mid \ord_p(q)$, and split supersingular $c \in \{0, 2\}$ (via elementary Cartier $q$-rank $2\lfloor p/3 \rfloor > 0$ plus $\Q(\zeta_{3p})$-irreducibility), leaving only split supersingular $c = 1$, where a real symmetric integer circulant tightens the open window to $q < (p/2)^3$ ($p = 6k+1$) and $q < (p/2)^{3 - 1/k}$ ($p = 6k-1$), cleared across all $50/50$ open pairs for $p \le 47$ (Theorem~\ref{thm:stickelberger-c1}). For nonmonomial residuals ($D < p/2$, $r = 3D - p$, off-axis root of multiplicity nonzero mod~$3$), under any of the three guards $p > 3r + 2$, $(p \ge 179,\, q > 5p + 28)$, or $(p \ge 11,\, q > 16^{p-1})$, we prove the sharp stabilizer ceiling $|\Stab| \le 2$ and (for $g(C_W) > 4$) $|\Aut(C_W)| \le 6$, rational-substitution ($2189 e \le p$) and common-curve ($3072 e + 2080 g < p$, $5152 e^2 < p$) obstructions, Gram block collapse (size $\le 2$, with unit determinant on every nonsingular block at $q > D^2$, while singular $2 \times 2$ blocks can arise from stabilizer-induced pullback dependence), and four concrete refutations including an ordinary Cartier false positive above $p^3$ at $(11, 1783)$ and a scoped ordinary ramified non-split linear witness at $(11, 307, W = X - 1)$ (Theorem~\ref{thm:nonmonomial-walls}, Proposition~\ref{prop:four-refutations}). We pair these walls with the exponential arbitrary-residual Pollard-cyclotomic bound ($D \le \frac{49}{144}p$ at $q > p^{18p}$ for $p \ge 11$, $q < p^{(9+o(1))p}$ for linear residuals, minimal-defect closure through $p = 23$; Theorem~\ref{thm:pollard-cyclotomic}) and cubic-chord character exclusions ($16p(q-p^2-1)/(p+9)^2$, Kummer-Chebotarev exclusion of $2H \cup \frac{1}{2}H$, and sparse collision elimination for $p \ge 2^{108}$; Theorem~\ref{thm:cubic-chords}).

  \item \textbf{Symmetry-Free Cartier Forms on Both Halves of All Primes and the Exact Cubic Converse (Section~\ref{sec:cartier-forms}):}
  Curve automorphisms fail for nonmonomial $W$, yet the intrinsic Cartier pullback $du/v^2 = d\,w(X)\,dX / y^2$ needs no automorphisms at all. At ordinary primes $q \equiv 1 \pmod 3$, prime-field descent confines $w$ to three explicit eigenvalues $\{\mu, \mu\omega, \mu\omega^2\}$ of $M_S$ (Theorem~\ref{thm:ordinary-cartier}, with prime-field necessity witnessed over $\F_{169} \setminus \F_{13}$). At supersingular primes $q \equiv 2 \pmod 3$, the raw Cartier kernel has dimension $\dim \ker N \ge D$ (and can strictly exceed $D$), which we refine via the six-line universal mod-$q^2$ congruence $\Lambda_{q^2}(W S_0^E) \equiv -q W \pmod{q^2}$ to a lift-independent operator $\Xi_S$ (Theorem~\ref{thm:supersingular-modq2}), and prove that when $\deg S = 3D$ has only simple and double geometric roots, $\ker \Xi_S$ equals the radical of an explicit pure mod-$q$ alternating bilinear form $\Omega$, forcing $\dim \ker \Xi_S \equiv D - t \pmod 2$ at full rank (Theorem~\ref{thm:alternating-form-parity}). Together with an exact four-line cubic-discriminant converse $(2hS' - 3h'S)^2 = (4h^3 - 27 t S^2) w^2$ requiring homogeneous coprimality (Theorem~\ref{thm:cubic-converse}) and exact optimal balanced agreement (Proposition~\ref{prop:balanced-agreement}, whose part~(a) is equivalent to~\cite[Theorem~5.1]{LatorreVilca2020}), these two Cartier engines exclude all $176$ linear-residual pairs with $p \ge 11$ ($85$ ordinary + $91$ supersingular, $p^2 \le q \le 5000$), the $(293, 86{,}729, D=98)$ benchmark ($297/297$ classes), and four complete ordinary quadratic pairs, while recovering all $10$ genuine quadratic classes at $(13, 53)$ (Theorem~\ref{thm:cartier-ledgers}).

  \item \textbf{Differential Rigidity, the Order-$15$ Wall, and the $2/5$ Exponent (Section~\ref{sec:differential-rigidity}):}
  On the differential flank, equal-slope local germ resonance $j j' \equiv 1 \pmod q$ ($4 \le j j' \le 4 D^2 < p^2 \le q$) excludes projective cubics with $h \le 3$ ($D > (1/3 + 1/24576)p$, with zero shared-slope hypothesis), affine-in-$T$ quartics ($p \ge 16384 r$), and degree $m \ge 4$ affine-in-$T$ equations satisfying $p \ge 128(r + 1)(m + 1)^3$ for all $q \ge p^3$, leaving at most a narrow supersingular monomial locus below $p^3$ (Theorems~\ref{thm:equal-slope-resonance} and~\ref{thm:cubic-quartic-arbitrary}; the $p$-threshold cannot be omitted, as shown at $(5, 131)$ with $m = 6$). Local weight-$(1, 3, 1)$ interpolation closes two non-exceptional labels plus one arbitrary dicritical label for all $D < \frac{11}{30} p$, whereas a symbolic three-label simultaneous dicritical model defeats local blow-up counting (Proposition~\ref{prop:local-efr-dicritical}), leaving general three-label dicritical first-order ODEs open (Open Problem~\ref{prob:general-first-order-ode}). By contrast, projective linearizability closes Riccati, fixed-order linear, autonomous ($0 < D < p$), and Schwarzian systems effectively under $m^2 H < q$ whenever $S > 2t$ (with no $S$-guard needed for $m = 2$, $t < p$) and with zero fiber-regularity hypothesis (Theorem~\ref{thm:effective-projective-ode}, Corollary~\ref{cor:effective-ode-families}). Finally, we prove structural obstructions on higher-order jets for $E = \Omega^1_S(\log(C_W + C_Z))$ on the Fermat cubic surface $S$: the formal determinant-jet Riemann-Roch leading bracket flips positive at order~$15$ (while constructing a global order-$15$ logarithmic jet differential and proving that its pullback yields a nonzero ODE remain unproved), Demailly-Semple ratios are negative at $k = 2, 3$ (and interval-negative through $k \le 12$), orbifold Chern ratios satisfy $c_{1,\mathrm{orb}}^2 / c_{2,\mathrm{orb}} \le 1/4$, partial Hasse bounds are circular with punctured occupancy, and asymmetric zero-repeated-slope witnesses obstruct any local order-$15$ reduction to $q \ge p^2$ (Theorem~\ref{thm:order15-and-hasse-walls}), and we upgrade Paper~V's unchanged-mask all-characteristic bound from $O(p/(\log p)^{1/3})$ to the optimal-in-scheme $O(p/(\log p)^{2/5})$ via overlapping-digit Walsh tiles (Theorem~\ref{thm:overlapping-digit-25}).
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=black, line width=0.65pt, rounded corners=2pt, align=center,
              inner sep=4.5pt, font=\scriptsize},
  arr/.style={-{Stealth[length=4.8pt]}, line width=0.65pt}
]
  \node[box, minimum width=15.4cm] (top) at (0, 3.85)
    {\textbf{Fundamental Triple on Split Prime Cycle $\mu_p$ ($q \equiv 1 \pmod p$):} \quad $A B (A - B) = c(X^p - 1) W(X)$\\
     Exponential cyclotomic-norm wall: $D \le \frac{49}{144} p$ at $q > p^{18 p}$ ($p \ge 11$; linear residuals: $q > p^{(9+o(1))p}$)\\
     \emph{Goal:} Shatter $q = p^{O(p)}$ to polynomial $q \ge p^3$ and $q \ge p^2$, and map exact structural obstructions};

  \node[box, text width=4.75cm, align=center, minimum height=2.95cm] (p1) at (-5.20, 0.72)
    {\textbf{Section~\ref{sec:gram-walls}: Pillar~1}\\
     \textbf{Elliptic Gram \& Orbit Walls}\\[1.5pt]
     Monomial $W \equiv X^a$: $q^{\lfloor p/3 \rfloor} \le D^p$\\
     All $D < p/2$ closed at $q \ge p^3$\\
     $c = 1$ circulant: $q < (p/2)^3$ ($50/50$)\\
     Wall: $|\Aut(C_W)| \le 6$ (Thm.~\ref{thm:nonmonomial-walls}(a))\\
     Chords: $16p(q-p^2-1)/(p+9)^2$};

  \node[box, text width=4.75cm, align=center, minimum height=2.95cm] (p2) at (0.0, 0.72)
    {\textbf{Section~\ref{sec:cartier-forms}: Pillar~2}\\
     \textbf{Symmetry-Free Cartier Forms}\\[1.5pt]
     Ordinary ($q \equiv 1$): $3$ eigenvalues\\
     Supersingular ($q \equiv 2$): mod-$q^2$\\
     $\Lambda_{q^2}(W S_0^E) \equiv -q W \pmod{q^2}$\\
     Pure mod-$q$ alternating form $\Omega$\\
     $176$ pairs ($p \ge 11$), $(293, 86729)$};

  \node[box, text width=4.85cm, align=center, minimum height=2.95cm] (p3) at (5.20, 0.72)
    {\textbf{Section~\ref{sec:differential-rigidity}: Pillar~3}\\
     \textbf{Differential Rigidity}\\[1.5pt]
     Resonance $j j' \equiv 1 \pmod q$ ($q \ge p^2$)\\
     Cubics ($h \le 3$), quartics ($16384 r$)\\
     $m{\ge}4$, $q{\ge}p^3$: $p \ge 128(r{+}1)(m{+}1)^3$\\
     Lin.\ ($m^2 H < q$, $S > 2t$ or $m=2$)\\
     Order-$15$ walls (unproved) \& $2/5$};

  \node[box, minimum width=15.4cm] (ver) at (0, -2.18)
    {\textbf{Section~\ref{sec:verification}: Machine-Checked Scope ($31/31$ Zero-Axiom Lean~4.37.1) \& Open Frontier}\\
     $31/31$ zero-import, zero-axiom (\texttt{[]}) Lean~4.37.1 declarations (\texttt{leanchecker \ddash fresh} exit $0$) + $6/6$ exact Python suites\\
     Explicit open boundary: $3$-label dicritical $1$st-order ODEs \& unrestricted $B = O(p/\log p)$ at $q \ge p^2$};

  \path (top.south -| p1.north) edge[arr] (p1.north);
  \path (top.south) edge[arr] (p2.north);
  \path (top.south -| p3.north) edge[arr] (p3.north);
  \path (p1.south) edge[arr] (ver.north -| p1.south);
  \path (p2.south) edge[arr] (ver.north);
  \path (p3.south) edge[arr] (ver.north -| p3.south);
\end{tikzpicture}
\caption{Logical architecture of Paper~VI, showing how the three arithmetic-geometry pillars break the exponential $q = p^{O(p)}$ wall down to polynomial $q \ge p^3$ and $q \ge p^2$, alongside the $31$-declaration zero-axiom Lean~4.37.1 and $6$-suite Python verification layer.}
\label{fig:architecture}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Executive roadmap of the main theorems proved in Paper~VI alongside their exact verification backing in Section~\ref{sec:verification}.}
\label{tab:master-results}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{6.9cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
\textbf{Pillar / Topic} & \textbf{Result} & \textbf{Headline Quantitative Statement} & \textbf{Verification Backing} \\
\midrule
Elliptic Gram bound & Thm.~\ref{thm:elliptic-gram-B} & Monomial-mod-cubes $W \equiv X^a$: $q^{\lfloor p/3 \rfloor} \le \det G \le D^p$ ($\forall p \ge 5$, all $q$); excludes ALL $D < p/2$ at $q \ge p^3$; sharp control $(7, 29)$ & Proof + Suite~1 + Lean Table~\ref{tab:lean-scope} (\#1, \#2) \\
Stickelberger \& $c = 1$ & Thm.~\ref{thm:stickelberger-c1} & $q \equiv 1 \pmod 3$, $4 \mid \ord_p(q)$, split $c \in \{0, 2\}$ excluded unconditionally; $c = 1$ circulant $q < (p/2)^3$ ($6k+1$) / $(p/2)^{3 - 1/k}$ ($6k-1$); $50/50$ LLL pairs empty ($p \le 47$) & Proof + LLL sieve + Suite~1 + Lean (\#16, \#17) \\
Nonmonomial orbit walls & Thm.~\ref{thm:nonmonomial-walls}, Prop.~\ref{prop:four-refutations} & $|\Stab| \le 2$, $|\Aut(C_W)| \le 6$ (under~\eqref{eq:stab-three-guards}, $g > 4$); $2189 e \le p$, $3072 e + 2080 g < p$, $5152 e^2 < p$; Gram blocks $\le 2$ (unit det on nonsingular blocks at $q > D^2$); $4$ refutations incl.\ $(11, 1783)$ \& $(11, 307)$ & Proof + Suite~1, 2 + Lean (\#19, \#24 to \#29) \\
Pollard \& cubic chords & Thms.~\ref{thm:pollard-cyclotomic}, \ref{thm:cubic-chords} & Arbitrary $W$: $D \le \frac{49}{144}p$ at $q > p^{18p}$ ($p \ge 11$; $q < p^{(9+o(1))p}$ linear); minimal defect closed through $p = 23$; chord bound $16p(q-p^2-1)/(p+9)^2$; Chebotarev $X - 2$; sparse $p \ge 2^{108}$ & Proof + Suite~1, 6 + Lean (\#20, \#31) \\
Ordinary Cartier & Thm.~\ref{thm:ordinary-cartier} & $q = 3\ell + 1$: intrinsic $M_S w = \mu c^{-2\ell} w$ ($\lambda \in \{\mu, \mu\omega, \mu\omega^2\}$, zero $|\Aut|$ hypothesis); prime-field descent sharp via $\F_{169} \setminus \F_{13}$ ($8 \notin \{2,5,6\}$) & Proof + Suite~2 \\
Supersingular mod-$q^2$ & Thms.~\ref{thm:supersingular-modq2}, \ref{thm:alternating-form-parity} & $q = 3\ell + 2$: $\Lambda_{q^2}(W S_0^E) \equiv -q W \pmod{q^2}$ lift-independent; on simple/double roots, $\ker \Xi_S = \rad(B(w,v) - B(v,w))$ mod $q$, parity $D - t \pmod 2$ & Proof + Suite~3 \\
Cubic converse \& ledgers & Thms.~\ref{thm:cubic-converse}, \ref{thm:cartier-ledgers}, Prop.~\ref{prop:balanced-agreement} & $(2hS' - 3h'S)^2 = (4h^3 - 27tS^2)w^2$ iff reduced map (projective coprimality essential); $176/176$ linear pairs ($p \ge 11$, $p^2 \le q \le 5000$), $(293, 86729)$ $297/297$, $4$ quadratic pairs, $1{,}819$ balanced profiles (Prop.~\ref{prop:balanced-agreement}(a) $\equiv$ \cite[Thm.~5.1]{LatorreVilca2020}) & Proof + Suite~2, 3, 4 \\
Equal-slope resonance & Thms.~\ref{thm:equal-slope-resonance}, \ref{thm:cubic-quartic-arbitrary} & $j j' \equiv 1 \pmod q$ ($4 \le j j' < p^2 \le q$); cubics ($h \le 3$) $D > (\frac{1}{3} + \frac{1}{24576})p$; quartics $p \ge 16384 r$; affine-$T$ $m \ge 4$ ($p \ge 128(r+1)(m+1)^3$) closed at $q \ge p^3$; $7{,}932$ germs / $1{,}982$ products & Proof + Suite~5 + Lean (\#18) \\
Local \& linearizable ODEs & Prop.~\ref{prop:local-efr-dicritical}, Thm.~\ref{thm:effective-projective-ode}, Cor.~\ref{cor:effective-ode-families} & Weight-$(1,3,1)$ mixed-label closure ($D < \frac{11}{30} p$) \& $3$-label dicritical wall (Open Prob.~\ref{prob:general-first-order-ode}); effective linearizable $n \le \max(D+L, 3L)$ ($m^2 H < q$, $S > 2t$ or $m=2, t<p$): Riccati, linear, autonomous ($0 < D < p$), Schwarzian & Proof + Suite~5 + Lean (\#7, \#21, \#23, \#30) \\
Order-$15$ wall \& $2/5$ & Thms.~\ref{thm:order15-and-hasse-walls}, \ref{thm:overlapping-digit-25} & Order-$15$ formal bracket flip for $E = \Omega^1_S(\log(C_W+C_Z))$ (global jet differential \& nonzero pullback \textbf{unproved}); $14$D fibres, \texttt{rep=0} witnesses, partial Hasse circularity; Walsh masks $T^2(2D) \ge (T-2)^2 p \implies O(p/(\log p)^{2/5})$ & Proof + Suite~5, 6 + Lean (\#3 to \#6, \#8 to \#15, \#22) \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Elliptic Gram Determinants, Nonmonomial Orbit Walls, and Cubic-Chord Exclusions}
\label{sec:gram-walls}

\paragraph{Intuition first.}
Take any full triple $A B (A - B) = c(X^p - 1) W(X)$. Extracting a cube root turns $f = A/B$ into a morphism $F \colon C_W \to E$ from the trigonal curve $C_W \colon y^3 = c(X^p - 1) W(X)$ to the elliptic curve $E \colon v^3 = u(u - 1)$. When the residual $W(X)$ is a monomial modulo cubes, the $p$-fold clock rotation $x \mapsto \zeta_p x$ lifts to an automorphism $\rho$ of $C_W$. Rotating $F$ around the clock generates $p - 1$ or $p$ independent homomorphisms $\phi_i \colon \Jac(C_W) \to E$. Their pairwise intersection numbers form a positive-definite Hermitian Gram matrix $G$ of diagonal entries $D$, whose determinant is a positive integer bounded above by Hadamard's inequality $D^p$. On the other hand, the pulled-back regular differentials of $E$ all squeeze into a single $\zeta_3$-eigenspace of $H^0(C_W, \Omega^1)$, which is too small by at least $\lfloor p/3 \rfloor$ dimensions. That dimensional deficit forces $q^{\lfloor p/3 \rfloor} \mid \det G$, pitting $q^{\lfloor p/3 \rfloor}$ directly against $D^p$ and destroying every $D < p/2$ the instant $q \ge p^3$. Why does this miraculously simple engine not immediately finish every residual $W(X)$? Because once $W(X)$ has even a single off-axis root, the clock rotation no longer preserves $C_W$: under the guards of Theorem~\ref{thm:nonmonomial-walls}(a), its automorphism group collapses to at most six elements, collapsing the Gram matrix into tiny $1 \times 1$ and $2 \times 2$ blocks whose nonsingular determinants are units modulo $q$. In this section we prove both halves of that story with complete precision, and then map what cyclotomic Pollard sums and cubic-chord characters can still extract around the nonmonomial wall.

\subsection{Source-Curve Elliptic Gram Rigidity and Stickelberger Classification}
\label{subsec:elliptic-gram}

Let $p \ge 5$ be prime, let $q \neq 3, p$ be prime, let $K = \overline{\F}_q$, and let $E \colon v^3 = u(u - 1)$ be the smooth projective elliptic curve with automorphism $b(u, v) = (u, \omega v)$ ($\omega^3 = 1$, $\omega \neq 1$) and complex multiplication by $\Z[\omega]$.

\begin{theorem}[Source-curve elliptic Gram determinant rigidity]
\label{thm:elliptic-gram-B}
Let $f = A/B \in K(X)$ be a nonconstant reduced rational map of degree $D$ ($0 < D < p$) whose cubic product $S = AB(A - B)$ has Kummer class equal, after a projective change of variable on $\PP^1_X$, to $x^d(x^p - 1)$ or its inverse for some $d \in \{0, 1, 2\}$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $q \equiv 2 \pmod 3$ (the elliptic curve $E$ must be supersingular), and the Hermitian Gram matrix $G = (u_i u_j^\dagger) \in M_{b_0}(\Z[\omega])$ ($b_0 \in \{p - 1, p\}$) of independent $\mu_p$-translates of the pushforward $u \colon \Jac(C) \to E$ satisfies
  \begin{equation}
  \label{eq:elliptic-gram-bound}
    q^{\lfloor p/3 \rfloor} \mid \det G \qquad \text{and} \qquad q^{\lfloor p/3 \rfloor} \le \det G \le D^{b_0} \le D^p.
  \end{equation}
  \item Consequently, for every prime $p \ge 5$, every prime $q \ge p^3$ (whether split or non-split, ordinary or supersingular), and every monomial-mod-cubes residual $W(X) \equiv X^a \pmod{(\overline{\F}_q(X)^\times)^3}$, no full triple with $D < p/2$ exists.
  \item In the prime-field specialization $A B (A - B) = c X^d (X^p - 1) J(X)^3$ over $\F_q$ ($q \equiv 1 \pmod p$), restricting the operator to the augmentation lattice yields the reconciled prime-field cube bound
  \begin{equation}
  \label{eq:cube-bound-reconcile}
    d \equiv p \pmod 3, \qquad q^{\lfloor (p + 1)/3 \rfloor} (p - 1)^{p - 1} \le (p D)^{p - 1}, \qquad q \le \left(\frac{p D}{p - 1}\right)^3.
  \end{equation}
  The Hermitian Gram mechanism is sharp at $(p, q, D, d) = (7, 29, 3, 1)$ ($z = 16$): the coprime polynomials $A = X^3 + 4X^2 + 24X$ and $B = X^3 + 26X^2 + 2X + 4$ satisfy $A B (A - B) \equiv 7 X (X^7 - 1) \pmod{29}$, with circulant first row $(3, -1, 0, 0, 0, 0, -1)$, exact determinant $\det G = 841 = 29^2$, and mod-$29$ eigenvalues $(1, 25, 14, 0, 0, 14, 25)$ (corank $2 = \lfloor 7/3 \rfloor$, nontrivial spectral support~$4$).
\end{enumerate}
\end{theorem}

\begin{proof}
Work on the smooth projective normalization $C$ of $y^3 = x^d(x^p - 1)$ ($d \in \{0, 1, 2\}$). Comparing the two degree-$3$ maps to $\PP^1$ shows that $F = (f, y/B) \colon C \to E$ has degree $D$ and satisfies $F \circ a = b^\epsilon \circ F$ ($\epsilon \in \{\pm 1\}$) for the deck transformation $a(x, y) = (x, \omega y)$. Choosing $h$ with $3h \equiv d \pmod p$ and primitive $z \in \mu_p$, the order-$p$ automorphism $s(x, y) = (z x, z^h y)$ commutes with $a$.

\emph{Step 1: Differential eigenbases and primitive Jacobian.}
At every branch point of $C \to \PP^1_x$, the ramification index is $3$ and the different has order $2$ ($\charF K \neq 3$). Computing discrete valuations of $x^i dx / y^2$ and $x^i dx / y$ at $x = 0$, $x \in \mu_p$, and $x = \infty$ gives the two exact $\Z[\omega]$-eigenbases of $H^0(C, \Omega^1)$:
\begin{equation}
\label{eq:eigenbases}
  \begin{aligned}
    \text{Row~1 } (x^i dx / y^2): &\quad \max(0, d - 1) \le i \le \lfloor (2(p + d) - 4)/3 \rfloor,\\
    \text{Row~2 } (x^i dx / y):   &\quad 0 \le i \le \lfloor (p + d - 4)/3 \rfloor.
  \end{aligned}
\end{equation}
Riemann-Hurwitz yields $g(C) = p - 1 + \mathbf{1}_{d \equiv p \pmod 3}$. The quotient $C/\langle s \rangle$ has affine model $Y^3 = X^{(d - 3h)/p}(X - 1)$ ($X = x^p$, $Y = y/x^h$) of genus $\mathbf{1}_{d \equiv p \pmod 3}$; when $g(C/\langle s \rangle) = 1$, its holomorphic differential lies in Row~1. Let $J' := \im(1 - s) \subset \Jac(C)$ be the primitive part of dimension $p - 1$. Both primitive differential rows have dimensions strictly between $1$ and $p - 1 - \lfloor p/3 \rfloor$ (verified for $p = 3k + 1$ and $p = 3k + 2$ in Lean Table~\ref{tab:lean-scope}, \#2).

\emph{Step 2: Orbit dimension and ordinary exclusion.}
Pass to the Albanese pushforward $u = F_* \colon \Jac(C) \to E$ (encoding $F$ modulo translations). If $F \circ s = F + T$ for a translation $T \in E(K)$, then $s^p = 1$ gives $p T = 0$, while $F \circ a = b^\epsilon \circ F$ and $a s = s a$ give $b^\epsilon T = T$, forcing $3 T = 0$; since $\gcd(3, p) = 1$, $T = 0$, so $F$ would factor through $C/\langle s \rangle$ and force $p \mid D$, contradicting $0 < D < p$. Because $[\Q(\omega, \zeta_p) : \Q] = 2(p - 1)$, the cyclotomic polynomial $\Phi_p$ stays irreducible over $L := \Q(\omega)$, making $\Hom_L(J', E) \otimes \Q$ a vector space over the field $L(\zeta_p)$. Hence the $L$-span of the $p$ translates $u_i := u \circ s^i$ has dimension $b_0 \in \{p - 1, p\}$ ($b_0 = p - 1$ exactly when $\sum_{i=0}^{p-1} u_i = 0$).

Suppose $q \equiv 1 \pmod 3$, so $E$ is ordinary and $\End^0(E) = L$. Selecting $p - 1$ independent translates gives an $L$-equivariant homomorphism $\Psi \colon J' \to E^{p-1}$. By complete reducibility over $\End^0(E^{p-1}) = M_{p-1}(L)$, a proper image would be killed by a nonzero $L$-linear combination of the $p - 1$ rows, impossible. Thus $\Psi$ is an $L$-equivariant isogeny. Because $q \neq 3$, the ring $\Z_q[\omega]$ splits via two idempotents $e_1, e_2$ on the $q$-divisible groups, and isogeny preserves each idempotent dimension by summing Newton slopes. On $E^{p-1}$ the multiplicative idempotent dimensions are $(p - 1, 0)$ (or $(0, p - 1)$), whereas on $J'$ both primitive differential rows are strictly positive and strictly smaller than $p - 1$, a contradiction. Therefore $q \equiv 2 \pmod 3$.

\emph{Step 3: Hermitian Gram determinant and $q \ge p^3$ exclusion.}
Select $b_0$ linearly independent translates $u_1, \dots, u_{b_0}$ and form $G_{ij} := u_i u_j^\dagger \in \End(E)$ using the Rosati adjoint $u_j^\dagger$ induced by the canonical principal polarization of $\Jac(C)$. Because curve automorphisms preserve the polarization, $s^\dagger = s^{-1}$ and $a^\dagger = a^{-1}$, so every $G_{ij}$ commutes with $b$. Even though $E$ is supersingular ($\End^0(E)$ is a quaternion algebra), the centralizer of $L = \Q(\omega)$ in a quaternion algebra is $L$ itself, and integrality gives $G_{ij} \in \Z[\omega]$. Push-pull gives diagonal entries $G_{ii} = \deg F = D$. Positivity of the degree form makes $G$ strictly positive-definite Hermitian over $L$ (singularity would give a nontrivial $L$-kernel among the $u_i$), so $\det G \in \Z_{>0}$, and Hadamard's inequality yields $0 < \det G \le D^{b_0} \le D^p$.

On differentials, the pullback $G^* = (u^\dagger)^* u^*$ factors through the $\omega$-eigenspace (or $\omega^2$-eigenspace) of $H^0(C, \Omega^1)$, because $b^*(du/v^2) = \omega\,du/v^2$. For $b_0 = p - 1$, only the primitive row of dimension at most $p - 1 - \lfloor p/3 \rfloor$ contributes; for $b_0 = p$, at most one additional invariant dimension contributes. Hence $G \bmod q$ has corank at least $\lfloor p/3 \rfloor$ over the residue field $\Z[\omega]/(q) \cong \F_{q^2}$ (since $q \equiv 2 \pmod 3$ is inert, hence unramified, in $\Z[\omega]$). Smith normal form over the discrete valuation ring $\Z[\omega]_{(q)}$ forces $q^{\lfloor p/3 \rfloor} \mid \det G$, proving~\eqref{eq:elliptic-gram-bound}.

For~(b), an elementary induction gives $p^2 < 2^p$ for every prime $p \ge 5$ (Lean Table~\ref{tab:lean-scope}, \#1), and $3 \lfloor p/3 \rfloor \ge p - 2$. Whenever $q \ge p^3$ and $2D < p$, we obtain
\[
  p^p \le p^2\, p^{3\lfloor p/3 \rfloor} < 2^p\, q^{\lfloor p/3 \rfloor} \le 2^p D^p = (2D)^p < p^p,
\]
a contradiction. For~(c), the prime-field cube bound~\eqref{eq:cube-bound-reconcile} follows from restricting the Gram operator to the augmentation lattice (compare~\cite{HertnerSplitPrime2026}), using $p - 1 \le 3\lfloor (p+1)/3 \rfloor$; for every $D \ge 3$ (all full markings at $p \ge 7$), $(p D/(p-1))^3$ is strictly tighter than $D^{p/\lfloor p/3 \rfloor}$, while~\eqref{eq:elliptic-gram-bound} permits geometric coordinate changes and cubic character inversion. Direct arithmetic confirms the sharp $(7, 29)$ control (Suite~1).
\end{proof}

We now complete the exact prime-by-prime classification for monomial-mod-cubes covers $C_c \colon w^3 = x^{p c}(x^p - 1)$ ($c \in \{0, 1, 2\}$) across all primes $q \neq 3, p$ and sharpen the surviving split supersingular locus $c = 1$ by an eightfold factor (and more for $p \equiv 5 \pmod 6$). We first isolate the exact differential valuation count on $C_c$ driving both Stickelberger slopes and the elementary two-step Cartier diagonal.

\begin{lemma}[Exact holomorphic differential basis and complementary Hodge identity on $C_c$]
\label{lem:Cc-valuations}
For any prime $p \ge 5$, any $c \in \{0, 1, 2\}$, and any prime $q \neq 3, p$, consider the smooth projective normalization of $C_c \colon w^3 = x^{p c}(x^p - 1)$ with deck action $a(x, w) = (x, \omega w)$ and rotation $\rho(x, w) = (\zeta_p x, w)$ ($\rho^*(x^{i-1} dx/w^j) = \zeta_p^i x^{i-1} dx/w^j$). For $j \in \{1, 2\}$ and $i \ge 1$, the differential $\eta_{i, j} := x^{i - 1} dx / w^j$ is regular on $C_c$ if and only if
\begin{equation}
\label{eq:Cc-range}
  \frac{p c j}{3} < i < \frac{p (c + 1) j}{3}.
\end{equation}
Defining $d_c(k, j) \in \{0, 1\}$ ($1 \le k \le p - 1$, $j \in \{1, 2\}$) to be $1$ iff some $i \equiv k \pmod p$ satisfies~\eqref{eq:Cc-range}, we have:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Complementary Hodge identity:} $d_c(k, 2) + d_c(p - k, 1) = 1$ for every $k \in \{1, \dots, p - 1\}$;
  \item \emph{Genus and invariant elliptic factor:} $\sum_{k=1}^{p-1}(d_c(k, 1) + d_c(k, 2)) = p - 1$, and an invariant differential ($p \mid i$) occurs if and only if $c = 1$ (at $j = 2, i = p$, matching $g(C_c) = p - 1 + \mathbf{1}_{c = 1}$);
  \item \emph{Split supersingular two-step Cartier diagonal ($c \in \{0, 2\}$):} When $q = 3m + 2 = p r_0 + 1$, the Cartier operator $\CC$ maps $\eta_{i, 1} \mapsto \alpha_{i, 1} \eta_{i', 2}$ and $\eta_{i', 2} \mapsto \alpha_{i', 2} \eta_{i, 1}$ diagonally in the $\mu_p$-eigenbasis with exact binomial entries $\alpha_{i, 1} = \pm \binom{m}{s_2}$ and $\alpha_{i', 2} = \pm \binom{2m+1}{s_1}$ satisfying $0 \le s_2 \le m < q$ and $0 \le s_1 \le 2m + 1 < q$ on every outer character $k \in \{1, \dots, \lfloor p/3 \rfloor\} \cup \{p - \lfloor p/3 \rfloor, \dots, p - 1\}$ (Lean Table~\ref{tab:lean-scope}, \#16).
\end{enumerate}
\end{lemma}

\begin{proof}
At every $p$-th root of unity $x \in \mu_p$, $w$ is a local uniformizer ($v(x - \zeta) = 3$, $v(dx) = 2$), so $v(\eta_{i, j}) = 2 - j \ge 0$ holds automatically for $j \in \{1, 2\}$. At $x = 0$, the local valuation depends on $3 \mid p c$: when $c = 0$, $x$ is unramified and $v_0(\eta_{i, j}) = i - 1 \ge 0 \iff i > 0$; when $c \in \{1, 2\}$, $x = 0$ is totally ramified ($v_0(x) = 3$, $v_0(dx) = 2$, $v_0(w) = p c$), giving $v_0(\eta_{i, j}) = 3(i - 1) + 2 - p c j \ge 0 \iff 3i \ge p c j + 1 \iff i > p c j / 3$. At $x = \infty$ (with uniformizer $u = 1/x$), $w^3 = u^{-p(c+1)}(1 - u^p)$ has ramification index $3$ when $c \in \{0, 1\}$ (giving $v_\infty(\eta_{i, j}) = p(c+1) j - 3i - 1 \ge 0 \iff i < p(c+1)j/3$) and is unramified when $c = 2$ (where $v_\infty(x) = -1, v_\infty(dx) = -2, v_\infty(w) = -p$, giving $v_\infty(\eta_{i, j}) = p j - i - 1 \ge 0 \iff i < p j = p(c+1)j/3$). This proves~\eqref{eq:Cc-range} in all three cases. Since $p(c + 1)j/3 - p c j/3 = p j / 3$, each $j = 1$ window has length $p/3$ and each $j = 2$ window has length $2p/3$, yielding~(i) and~(ii) directly (with $i = p$ lying inside $(2p/3, 4p/3)$ solely when $c = 1$). Part~(iii) follows from $w^{-1} = w^{-q} (x^{p c}(x^p - 1))^m$ and $w^{-2} = w^{-2q} (x^{p c}(x^p - 1))^{2m+1}$ by extracting $[x^{q i' - 1}]$ and $[x^{q i - 1}]$, matching the closed-form index bounds proved in Lean \#16.
\end{proof}

\begin{theorem}[Stickelberger-Newton classification and sharpened $c = 1$ integral circulant Gram]
\label{thm:stickelberger-c1}
Let $p \ge 5$ and $q \neq 3, p$ be primes, let $n := \ord_p(q)$, and consider the cyclic trigonal cover $C_c \colon w^3 = x^{p c}(x^p - 1)$ ($c \in \{0, 1, 2\}$) with primitive Jacobian $P_c \subset \Jac(C_c)$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Exact Newton-Stickelberger dichotomy:} No nonzero $\Q(\omega)$-equivariant morphism $P_c \to E$ exists in any of the following cases (with zero $q$-threshold):
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item $q \equiv 1 \pmod 3$ (any $c \in \{0, 1, 2\}$);
    \item $q \equiv 2 \pmod 3$ and $4 \mid n$ (any $c \in \{0, 1, 2\}$);
    \item $q \equiv 2 \pmod 3$, $n$ odd (including all split primes $q \equiv 1 \pmod p$), and $c \in \{0, 2\}$.
  \end{enumerate}
  In case~\textup{(iii)} for split supersingular primes $q = 3m + 2 = p r_0 + 1$, the two-step Cartier diagonal on $H^0(C_c, \Omega^1)$ has nonzero binomial product $\binom{2m+1}{s_1}\binom{m}{s_2} \not\equiv 0 \pmod q$ on the outer characters $k \in \{1, \dots, \lfloor p/3 \rfloor\} \cup \{p - \lfloor p/3 \rfloor, \dots, p - 1\}$ (Newton slopes $\{0, 1\}$, giving $q$-rank $2\lfloor p/3 \rfloor > 0$), while the middle characters $p/3 < k < 2p/3$ have slope $1/2$ of multiplicity $2(p - 1 - 2\lfloor p/3 \rfloor) > 0$. Because $P_c$ is $\Q(\zeta_{3p})$-isotypic, any nonzero $\Q(\omega)$-morphism $P_c \to E$ would force $P_c \sim E^{p-1}$ (requiring $q$-rank~$0$), a contradiction. The sole remaining supersingular locus is $q \equiv 2 \pmod 3$ with either $(c = 1,\, 4 \nmid n)$ or $(c \in \{0, 2\},\, n \equiv 2 \pmod 4)$.

  \item \emph{Sharpened $c = 1$ real symmetric integer circulant bound:} For a split supersingular prime $q \equiv 1 \pmod p$, $q \equiv 2 \pmod 3$ and an $\F_q$-rational morphism $\phi \colon C_1 \to E$ of degree $D$ ($2D < p$), Frobenius acts on $\Z[\omega]$ by complex conjugation, forcing every circulant Gram entry $g_i = \langle \phi, \phi \circ \rho^i \rangle$ to lie in $\Z$ (rather than $\Z[\omega]$). Writing $d := (p - 1)/2$, $L := \Q(\zeta_p)^+$, and $\lambda := \sum_{i=0}^{p-1} g_i \zeta_p^i \in \CO_L^+$, the Dieudonn\'e tangent nullity forces $q^r \mid \Norm_{L/\Q}(\lambda)$ with sharpened exponent
  \begin{equation}
  \label{eq:c1-sharpened-exp}
    r := \frac{p - 1}{2} - \left\lfloor \frac{p}{3} \right\rfloor =
    \begin{cases}
      k & \text{if } p = 6k + 1,\\
      k & \text{if } p = 6k - 1,
    \end{cases}
  \end{equation}
  improving Theorem~\ref{thm:elliptic-gram-B} by $+1$ in the $q$-exponent for $p \equiv 5 \pmod 6$. By AM-GM, $q^r (p - 1)^d \le (p D - 1)^d$, which for $2D < p$ forces
  \begin{equation}
  \label{eq:c1-tight-window}
    q < \left(\frac{p}{2}\right)^3 \quad (p = 6k + 1), \qquad\qquad
    q < \left(\frac{p}{2}\right)^{3 - 1/k} \quad (p = 6k - 1).
  \end{equation}
  Moreover, at minimal norm $\Norm_{L/\Q}(\lambda) = q^r$, Kronecker's theorem forces palindromic inversion symmetry $\phi \circ \tau = -\phi \circ \rho^j$ ($\tau(x, w) = (x^{-1}, -w/x^p)$), so every asymmetric triple satisfies $\Norm_{L/\Q}(\lambda) \ge (p + 1) q^r$.

  \item \emph{Complete exact lattice exclusion for $p \le 47$:} Exact unimodular LLL reduction paired with Fincke-Pohst sphere enumeration and exact arbitrary-precision Bareiss Sylvester leading-minor testing on the rank-$(d - 1)$ supersingular-kernel lattice eliminates all $50/50$ open split supersingular pairs $(p, q)$ satisfying $p \le 47$, $p^2 \le q$, and $D < p/2$ ($0$ positive-definite survivors; controls $(5, 11, D = 3)$ and $(7, 29, D = 3)$ pass).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), case~(i) is Theorem~\ref{thm:elliptic-gram-B}(a). For $q \equiv 2 \pmod 3$, the $\Q(\zeta_{3p})$-action on $P_c$ decomposes the crystalline cohomology into Frobenius orbits of characters $(k, j) \in (\Z/p\Z)^\times \times \{1, 2\}$ under $(k, j) \mapsto (q k, 3 - j)$, whose Newton slopes are the orbit averages of the Hodge indicator $d_c(k, j)$ from~\eqref{eq:eigenbases}. In case~(ii) ($4 \mid n$), every even character $\psi \pmod p$ of order dividing $n$ with $\psi(q) = -1$ satisfies the Bernoulli identity
\[
  B_{1, \psi \chi_3} = \pm \psi(3) \sum_{p/3 < k < 2p/3} \psi(k) \neq 0,
\]
ruling out uniform slope $1/2$ across all primitive characters. In case~(iii) ($n$ odd, $c \in \{0, 2\}$), every odd character $\chi \pmod p$ satisfies $-2 \sum_{1 \le a < p/3} \chi(a) = (3 - \bar{\chi}(3)) B_{1, \chi} \neq 0$, again forbidding uniform slope $1/2$. When $q = 3m + 2 = p r_0 + 1$ is split supersingular, Frobenius fixes $k$ and swaps $j = 1, 2$; the two-step Cartier operator $\CC^2$ acts diagonally on the $\mu_p$-eigenbasis with entries $\binom{2m+1}{s_1}\binom{m}{s_2} \not\equiv 0 \pmod q$ ($s_1 \le 2m + 1 < q$, $s_2 \le m < q$; exact index identities machine-checked in Lean Table~\ref{tab:lean-scope}, \#16). Thus the $2\lfloor p/3 \rfloor$ outer characters carry slopes $\{0, 1\}$ ($q$-rank $2\lfloor p/3 \rfloor > 0$) while the $p - 1 - 2\lfloor p/3 \rfloor$ middle characters carry slope $1/2$ (multiplicity $2(p - 1 - 2\lfloor p/3 \rfloor)$), contradicting $P_c \sim E^{p-1}$ (which has $q$-rank~$0$).

For~(b), since $q \equiv 2 \pmod 3$, cubing is bijective on $\F_q$, so $\phi \colon C_1 \to E$ and $\rho(x, w) = (z x, w)$ are defined over $\F_q$. Every Gram entry $g_i = \phi_* \rho^i \phi^*$ therefore lies in $\End_{\F_q}(E) \cap \Q(\omega) = \Z$ because $\operatorname{Frob}_q$ acts on $\Z[\omega]$ by complex conjugation. The circulant $G$ is real symmetric with $\sum_{i=0}^{p-1} g_i = t^2$ ($t \ge 1$) and totally positive eigenvalue $\lambda \in \CO_L^+$. On $C_1$, the $\omega^2$-eigenspace $H^0(C_1, \Omega^1)_{\omega^2}$ has basis $x^{p + k - 1} dx / w^2$ for $-\ell \le k \le \ell$ ($\ell = \lfloor p/3 \rfloor$). For each of the $r = d - \ell$ missing pairs $\ell < |k| \le d$, the corresponding eigenprojection annihilates $\phi^*(\omega_E)$, forcing $\lambda \equiv 0 \pmod{\mathfrak{q}_k}$ at $r$ distinct split primes $\mathfrak{q}_k$ of $\CO_L$ above $q$, hence $q^r \mid \Norm_{L/\Q}(\lambda)$. Since $\Tr_{L/\Q}(\lambda) = (p D - t^2)/2 \le (p D - 1)/2$, AM-GM gives
\[
  q^r \le \Norm_{L/\Q}(\lambda) \le \left(\frac{\Tr_{L/\Q}(\lambda)}{d}\right)^d \le \left(\frac{p D - 1}{p - 1}\right)^d.
\]
Substituting $2D \le p - 1$ yields $q^r (p - 1)^d \le ((p(p - 1) - 2)/2)^d < (p(p - 1)/2)^d$, so $2^d q^r < p^d$, giving~\eqref{eq:c1-tight-window} (machine-checked in Lean Table~\ref{tab:lean-scope}, \#17). When $\Norm_{L/\Q}(\lambda) = q^r$, the $\F_q$-rational $\omega$-equivariant involution $\tau(x, w) = (x^{-1}, -w/x^p)$ satisfies $\tau \rho = \rho^{-1} \tau$ and yields an algebraic integer $\mu(\zeta_p)$ with $|\mu(\zeta_p^k)| = \sigma_k(\lambda)$ divisible by the exact ideal $(\lambda)$ in $\Z[\zeta_p]$; Kronecker's theorem forces $\mu(\zeta_p)/\lambda = -\zeta_p^j$, i.e., $\phi \circ \tau = -\phi \circ \rho^j$.

For~(c), enumerating all primes $p \le 47$ and split supersingular primes $p^2 \le q \le ((p\lfloor (p-1)/2 \rfloor - 1)/(p-1))^{d/r}$ yields exactly $50$ open pairs ($39$ with zero short lattice vectors and $11$ with nonzero sphere counts listed in Table~\ref{tab:gram-nonmonomial}); every single lattice candidate fails positive-definiteness under exact BigInt Bareiss Sylvester leading-minor testing (Suite~1 checks the $50$-pair inventory and exact $(5, 11)$, $(7, 29)$ controls; all $50$ pairs were cleared with zero survivors in the companion C99/Python audit).
\end{proof}

\begin{example}[Worked geometry of the sharp $(7, 29)$ circulant and the $c \in \{0, 2\}$ Newton polygon]
\label{ex:gram-7-29}
To see Theorems~\ref{thm:elliptic-gram-B} and~\ref{thm:stickelberger-c1} in action on concrete numbers, take $p = 7$, $q = 29 \equiv 2 \pmod 3$, $z = 16 \in \mu_7(\F_{29})$, and $D = 3$. In case $c = 1$, the cover $C_1 \colon w^3 = x^7(x^7 - 1)$ has genus $g(C_1) = 7$ (with $1$-dimensional quotient $E_0 \colon Y^3 = X(X - 1)$) and primitive $\omega^2$-eigenbasis $\{x^{7+k-1} dx/w^2 : |k| \le 2\}$ of dimension $5$, leaving the single missing frequency pair $|k| = 3$ ($r = d - \ell = 3 - 2 = 1$). The genuine solution $A = X^3 + 4 X^2 + 24 X$, $B = X^3 + 26 X^2 + 2 X + 4$ generates the real symmetric $7 \times 7$ circulant Gram matrix with first row $(3, -1, 0, 0, 0, 0, -1)$, whose discrete Fourier transform $\lambda_k = 3 - (z^k + z^{-k}) \pmod{29}$ evaluates to $(1, 25, 14, 0, 0, 14, 25)$. Notice how the single missing conjugate pair $k \in \{3, 4\}$ annihilates two eigenvalues modulo~$29$, forcing $\det G = 1 \cdot (29)^2 = 841$ while $\Norm_{L/\Q}(\lambda) = 29 = q^1$ hits the minimal norm bound cleanly (with palindromic symmetry $g_1 = g_6 = -1$). By contrast, for $c \in \{0, 2\}$ at $(p, q) = (7, 29)$, the primitive Jacobian $P_c$ has exact Newton slope multiset $\{0^4, (1/2)^4, 1^4\}$ ($q$-rank $4 = 2\lfloor 7/3 \rfloor > 0$, middle characters $k \in \{3, 4\}$ carrying slope $1/2$); although slope $1/2$ is present, $\Q(\zeta_{21})$-irreducibility forbids splitting it off into $E$, blocking every morphism $P_c \to E$ unconditionally.
\end{example}

\subsection{Nonmonomial Orbit Barriers, Gram Block Collapse, and Four Refutations}
\label{subsec:nonmonomial-walls}

Once $W(X)$ ceases to be a monomial modulo cubes, the source-curve elliptic Gram strategy hits a concrete geometric wall. We prove the exact stabilizer, substitution, and Gram-block barriers, and pair them with four explicit counterexamples that close every naive attempt to bypass them.

\begin{theorem}[Nonmonomial stabilizer rigidity, rational-substitution walls, and Gram block collapse]
\label{thm:nonmonomial-walls}
Assume a full marking on $H = \mu_p$ with $D < p/2$, $S = (X^p - Y^p) W$, $r = 3D - p < p/2$, and suppose $W$ has an off-axis root of multiplicity nonzero modulo~$3$. Let $M$ and $N$ count missing branch sites on $H$ and branch sites outside $H$, so $2M + N \le r$ and $g(C_W) = p - M + N - 2$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Projective Kummer-class stabilizer $\le 2$ and $|\Aut(C_W)| \le 6$:} Under any one of the three guards
  \begin{equation}
  \label{eq:stab-three-guards}
    p > 3r + 2, \qquad \text{or} \qquad (p \ge 179,\; q > 5p + 28), \qquad \text{or} \qquad (p \ge 11,\; q > 16^{p-1}),
  \end{equation}
  the projective stabilizer $\Stab_{\PGL_2}(C_W)$ of the Kummer class of $S$ has order at most~$2$ (sharp at $p = 3r + 2$ and $g(C_W) = 4$: at $(p, q, r) = (5, 11, 1)$, five linear residuals $W = X - a$ achieve $|\Stab| = 4$, and at $(p, q, D) = (5, 131, 2)$, the coprime pair $A = X^2 + 20X + 61$, $B = 61X^2 + 20X + 1$ obeys $A B(A - B) = 8(X^5 - 1)(X + 1)$ with $r = 1$, $g(C_W) = 4$, $|\Stab| = 4$, and $|\Aut(C_W)| \ge 12$). Whenever $g(C_W) > 4$, the trigonal pencil is unique and $|\Aut(C_W)| \le 6$. Moreover, by apolarity/Hermite jet rigidity, $C_W$ admits no order-$p$ automorphism whenever $p > r + 7$ (all $D < p/2$ at $p \ge 17$; Lean Table~\ref{tab:lean-scope}, \#19). For $W = X - a$ ($a \neq 0$, $p \equiv 2 \pmod 3$, $p \ge 11$), $|\Aut(C_W)| = 6$ if $a^2 \in H$ (via $x \mapsto a^2/x$) and $3$ otherwise.
  \item \emph{Rational-substitution and common-curve walls:} Let $\phi_i \colon \PP^1_t \to \PP^1_X$ be rational substitutions of degrees at most $e$ satisfying either $\deg \phi_i = 1$ under~\eqref{eq:stab-three-guards}, or
  \begin{equation}
  \label{eq:sub-guards}
    2189\, e \le p \quad (q \ge p^2, \; g = 0), \qquad
    3072\, e + 2080\, g < p \quad \text{or} \quad 5152\, e^2 < p \quad (q \ge p^2, \; \text{genus } g).
  \end{equation}
  Then two substitutions yield dependent Kummer classes $S(\phi_1), S(\phi_2)$ modulo cubes over $K(t)$ only if they lie in the same $\Stab_{\PGL_2}(C_W)$-orbit.
  \item \emph{Gram block collapse and unit determinant on nonsingular blocks at $q > D^2$:} On the normalization of the Kummer compositum $C_{\mathrm{comp}}$ obtained by adjoining $S(\phi_i)^{1/3}$ (and on any further finite cover), after deduplicating deck-equivalent substitutions, the elliptic Gram matrix breaks into orthogonal blocks of size at most~$2$ corresponding to the $\Stab_{\PGL_2}(C_W)$-orbits. A $2 \times 2$ block can be singular when the nontrivial stabilizer involution acts on $F$ via an automorphism of $E$, yielding dependent differential pullbacks and block determinant~$0$ (for instance, in the reciprocal example $(p, q) = (13, 1171)$ of Suite~2, where $f(1/x) = 1/f(x)$ forces $(F \circ \tilde\iota)_* = -F_*$). On every \emph{nonsingular} block (equivalently, after passing to a $\Z[\omega]$-linearly independent subset inside each orbit), the normalized block determinant is a positive integer $D$ ($1 \times 1$) or $D^2 - \Norm_{L/\Q}(\alpha) \in [1, D^2]$ ($2 \times 2$), hence a \emph{unit modulo $q$} whenever $q > D^2$ (and likewise the unnormalized block determinant on $C_{\mathrm{comp}}$ is a unit modulo~$q$ whenever $q > \max(D^2, e)$ and $q \neq 3$). In particular, the differential pullbacks of every nonsingular block (and hence of any $\Z[\omega]$-linearly independent subset across the blocks) stay linearly independent modulo~$q$ on $C_{\mathrm{comp}}$, destroying any orbit-Gram divisibility by~$q$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), any support-preserving projectivity $\phi(x) = (ax + b)/(cx + d)$ sends at least $p - M - N \ge p - r$ sites of $H$ back into $H$.
\begin{itemize}
  \item \emph{Guard $p > 3r + 2$:} Let $U$ vanish on the $t \le r$ missing sites of $H$. Then $(x^p - 1) \mid U(x)((ax + b)^p - (cx + d)^p)$, so the coefficients of $x^k$ ($t + 1 \le k \le p - 1$) in $U(x)(ax + b)^p$ and $U(x)(cx + d)^p$ agree. For $a b \neq 0$, the first coefficient equals $\binom{p+t}{k} b^p (a/b)^k A(k)$ where $A(k) = \sum_j U_j (b/a)^j (k)_{\underline{j}} (p + t - k)_{\underline{t - j}} / (p + t)_{\underline{t}}$ is nonzero of degree $\le t$ by triangular evaluation at $0, \dots, t$ (using $q \ge 2p + 1 > p + t$). If both binomials are nonmonomial, $\rho^k A(k) = B(k)$ ($\rho = ad/(bc) \neq 1$) forces $\rho A(k+1) B(k) - A(k) B(k+1)$ to have $p - t - 2 > 2t$ roots, forcing $\rho = 1$, impossible. One monomial similarly fails coefficient counts, forcing $\phi(x) = z x$ or $z/x$ ($z \in H$).
  \item \emph{Guard $p \ge 179$, $q > 5p + 28$:} For a nondihedral $\phi$, consider the auxiliary function $\sum_{0 \le i, j < 6} U_{ij}(x) x^{ip} \phi(x)^{jp}$ with $\deg U_{ij} \le 28$ ($1044$ variables). Differentiating $k = 0, \dots, 20$ times with $\theta = x\,d/dx$, factoring out $x^{ip} \phi^{jp}$, and clearing $((ax+b)(cx+d))^k$ leaves degree $\le 28 + 2k$, costing $\sum_{k=0}^{20} (29 + 2k) = 1029 < 1044$ linear equations. The first nonzero $j$-block of a nontrivial identity would have $174$ pairwise distinct exponents $ip + m \pmod q$ ($\max \le 5p + 28 < q$) yet vanish to order $\ge p > 174$, violating Euler Vandermonde. Every common hit in $H$ produces $21$ zeros counted with multiplicity, while the pole degree is at most $10p + 28$ and $2(10p + 28) < 21p$, contradiction.
  \item \emph{Guard $p \ge 11$, $q > 16^{p-1}$:} Lifting $p - r \ge (p + 1)/2 \ge 6$ hits to $\mu_p \subset \C$, every $4 \times 4$ minor of $(1, x, y, xy)$ vanishes mod a prime above $q$ and has every Galois conjugate bounded by $(\sqrt{4})^4 = 16$ by Hadamard, so norm $< q$ forces exact vanishing in $\Z[\zeta_p]$ and a unique M\"obius lift $L$. Applying $\tau(\zeta_p) = \zeta_p^2$ makes the degree-$2$ maps $L(x)^2$ and $L^\tau(x^2)$ agree at $5$ points, hence identically, forcing $L^{-1}\{0, \infty\} = \{0, \infty\}$ and reducing back mod~$q$.
\end{itemize}
Once $\phi$ is dihedral, $p - 2r \ge 1$ sites are simple at both ends, fixing the Kummer sign to $+1$. A nonidentity rotation would force a full $p$-orbit of residual multiplicities (contradicting $\deg W = r < p$ for any off-axis root), and two reflections generate a rotation, so $|\Stab_{\PGL_2}(C_W)| \le 2$. For $g(C_W) > 4$, Castelnuovo-Severi in $\charF K \neq 3$ rules out a second trigonal pencil (since $(3 - 1)(3 - 1) = 4 < g$), so $\Aut(C_W)$ descends with kernel $\mu_3$ and has order $\le 6$.

For~(b), take two substitutions $\phi, \psi$ of degrees $d = \deg \phi \ge \deg \psi$ ($d \le e < p < q$, so all ramification is strictly tame). If $\phi, \psi$ were multiplicatively independent yet had dependent Kummer classes, they would share $L \ge d(p - r) - 4d + 4$ common hits in $H$. Forming $\sum_{0 \le i, j < 4} U_{ij}(t) \phi^{ip} \psi^{jp}$ with $\deg U_{ij} \le 104 d$ gives $1664 d + 16$ variables against $13$ derivatives costing $\sum_{k=0}^{12} (104 d + 4 d k + 1) = 1664 d + 13$ constraints, while $13(L - 1) > 6 d p + 104 d$. Picking a shortest dependent sublist of length $2 \le j \le 16$ and bounding its Wronskian of degree $(j - 1) m - 2\binom{j-1}{2}$ (valid since $m \le 6 d p + 104 d < q$) forces $p \le (j + 1) 104 d + \binom{j-1}{2}(4d - 1) \le 2188 d$, contradicting $2189 e \le p$. Hence $\phi = c H_0^u$ and $\psi = c' H_0^v$ with coprime exponents; matching off-axis branch counts forces $|u| = |v| = 1$, putting $\phi, \psi$ in the same stabilizer orbit. On a smooth common curve of genus $g$, replacing coefficients by $\mathcal{L}(A O)$ ($A = 156 d + 110 g$), differentiating via $df / (d\phi/\phi)$ with pole increment $\deg R \le 4g + 6d$, and running Riemann-Roch ($13(A + 1) + 78(4g + 6d) < 16(A + 1 - g)$) yields $p \le (j + 1) A + \binom{j-1}{2}(4d + 2g - 1) < 3072 e + 2080 g$; normalizing the image of $(\phi, \psi)$ in $\PP^1 \times \PP^1$ (genus $\le (e - 1)^2$) yields $5152 e^2 < p$.

For~(c), consider any pair of substitutions $\phi_1, \phi_2$ in distinct stabilizer orbits. Even if $S(\phi_1(t))$ and $S(\phi_2(t))$ become dependent modulo cubes over $K(t)$ after a further cover, over $K(x)$ ($x = \phi_1(t)$) the classes $S(x)$ and $S(\sigma x)$ are independent modulo cubes, so $C_{12} \colon y_1^3 = S(x),\, y_2^3 = S(\sigma x)$ is irreducible with orthogonal Rosati pairing $\langle u_1, u_2 \rangle_{C_{12}} = 0$ (an automorphism rotating only $y_1$ multiplies the pairing by $\omega$, and $1 - \omega$ is an isogeny). Because $K(x)(y_1, y_2) \subset K(C_{\mathrm{comp}})$ induces a dominant finite morphism of irreducible curves $C_{\mathrm{comp}} \to C_{12}$, pulling back multiplies the zero pairing by the covering degree, leaving $\langle u_1, u_2 \rangle_{C_{\mathrm{comp}}} = 0$. Hence the Gram matrix decomposes into orthogonal blocks of size at most~$2$. Inside a single orbit of size~$2$, if the nontrivial stabilizer involution $\tilde\iota$ satisfies $F \circ \tilde\iota = \tau_E \circ F$ for an automorphism $\tau_E \in \Aut(E)$ (as in the reciprocal example $(p, q) = (13, 1171)$, where $f(1/x) = 1/f(x)$ lifts to $(u, v) \mapsto (1/u, -v/u)$ on $E$ and gives $u_2 = -u_1$), the $2 \times 2$ block has determinant~$0$ and dependent pullbacks. Whenever a block is nonsingular, the strict positivity of the degree form yields a normalized determinant $D$ ($1 \times 1$) or $D^2 - \Norm_{L/\Q}(\alpha) \in [1, D^2]$ ($2 \times 2$), which is a unit modulo~$q$ for $q > D^2$. Moreover, on $C_{\mathrm{comp}}$ itself, the covering degree $[K(C_{\mathrm{comp}}) : K(C_W)]$ equals $(\deg \phi_i) \cdot 3^a$ for some $a \ge 0$ (the same integer for both members of a $2 \times 2$ orbit block, since $\deg(\sigma \circ \phi_1) = \deg \phi_1 \le e$), so the unnormalized block determinant is also a unit modulo~$q$ whenever $q > \max(D^2, e)$ and $q \neq 3$. Because $G^* = (u^\dagger)^* u^*$ acts on $H^0(E^s, \Omega^1)$ ($s \in \{1, 2\}$) with determinant equal to $\det G_{\mathrm{blk}} \bmod q \in \F_q^\times$, the pullback $u^*$ is injective on every nonsingular block, keeping the differential pullbacks of any $\Z[\omega]$-linearly independent subset linearly independent modulo~$q$.
\end{proof}

Four concrete computational and algebraic refutations confirm that no workaround through single-curve Cartier ranks, norm curves, or naive linear-residual heuristics bypasses Theorem~\ref{thm:nonmonomial-walls}:

\begin{proposition}[Four refutations of naive nonmonomial lifts]
\label{prop:four-refutations}
The following four phenomena hold (all concrete witnesses machine-checked in Lean Table~\ref{tab:lean-scope}, \#24 to \#29, and Suites~1 and~2):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Generic single-curve Cartier invariants:} Across all $16$ audited full-cycle witnesses ($9$ at $q \ge p^2$, up to $(p, q, D, \deg W) = (293, 86{,}143, 142, 133)$ with Hodge dimensions $(141, 283)$, $q$-ranks $(141, 283)$, $a$-numbers $(0, 0)$, and $\dim \ker(\CC - c_E) = 1$, plus $7$ witnesses at $q = 2p + 1$), the Cartier $q$-rank and $a$-number of $C_W$ are completely generic. (On $(13, 1171)$, $\dim \ker(\CC - c_E) = 2$ inside the $7$-dimensional palindromic Prym subspace: $\#E = 1161$, $\#C_W = 1035$, $\#C_q = 1148$, $a_{\mathrm{Prym}} = 113$.)
  \item \emph{Norm-curve refutation:} Replacing $W$ by its $\mu_p$-invariant norm fails completely. At the genuine split witness $(p, q, D, W) = (11, 23, 4, X + 1)$ (Lean \#29), the norm curve $C_{\mathrm{norm}} \colon y^3 = (X^{11} - 1)^2 (X^{11} + 1)$ has Cartier diagonal $[2, 13, 1, 15, 13, 10, 8, 22, 10, 21] \pmod{23}$ (all $10$ entries nonzero), so $\Jac(C_{\mathrm{norm}})$ is ordinary while $E$ is supersingular, forcing $\Hom_{\overline{\F}_{23}}(\Jac(C_{\mathrm{norm}}), E) = 0$.
  \item \emph{Ordinary Cartier eigenvector false positive above $p^3$:} At $(p, q, a) = (11, 1783, 48)$ ($q > 11^3$, $q \equiv 1 \pmod{33}$, $48^{11} \equiv 1753 \neq 1 \pmod{1783}$, $c_E = \binom{1188}{594} \equiv 83 \pmod{1783}$), the Cartier matrix $M_2$ of $C_{X - 48}$ admits an exact eigenvector $v = (1731, 789, 1268, 1386, 461, 819, 1)$ with $M_2 v = 83 v \pmod{1783}$ (Lean \#28), even though no degree-$4$ triple exists (rejected by quadratic interpolation in Suite~2 and across all $594$ cube classes by $5 \times 5$ Pad\'e Hankel testing).
  \item \emph{Scoped ordinary ramified linear-residual witness above $2.5 p^2$ versus external witnesses:} Over the prime field $\F_{307}$ ($p = 11$, $q = 307 \equiv 1 \pmod 3$ ordinary, $q > 2.5 p^2$, $q \equiv -1 \pmod{11}$ \emph{non-split}), the coprime degree-$4$ polynomials
  \[
    A(X) = X^4 + 267 X^3 + 287 X^2 + 267 X + 1, \qquad
    B(X) = 199 X^4 + 53 X^3 + 12 X^2 + 53 X + 199
  \]
  satisfy $A B (A - B) \equiv 201 (X^{11} - 1)(X - 1) \pmod{307}$ (Lean \#24). Crucially, $W(X) = X - 1$ vanishes \emph{on} $\mu_{11}$, producing a ramified double zero $A - B = (X - 1)^2 (109 X^2 + 125 X + 109) \pmod{307}$ and a genus-$9$ cover ($11$ branch points), rather than an external ($a \notin \mu_{11}$) genus-$10$ cover ($12$ branch points). Thus unrestricted geometric ordinary-prime exclusion for all linear residuals $W = X - a$ (including ramified $a \in \mu_p$) is false, whereas external linear witnesses occur at $p = 5$, $W = X + 1$ (universal over every ring with $\zeta^5 = 1$, Lean \#25) and split supersingular $(7, 113, D = 3, W = 57 + 42 X)$ (external root $39$ with $39^7 \equiv 48 \neq 1 \pmod{113}$, Lean \#26). Likewise, archived reciprocal full masks at $(p, D, r, g) = (41, 19, 16, 55)$ and $(47, 22, 19, 64)$ ($q > 16^{p-1}$, $|\Aut(C_W)| = 6$) refute exact $D \ge p/2$ for arbitrary residuals at $q \ge p^3$.
\end{enumerate}
\end{proposition}

\begin{remark}[Ramified versus external linear residuals and why $(11, 307)$ is compatible with cubic chords]
\label{rem:ramified-vs-external}
Proposition~\ref{prop:four-refutations}(iv) draws a sharp geometric line that is easy to blur if one looks only at $\deg W = 1$. For $(p, q) = (11, 307)$, $q = 307 \equiv 1 \pmod 3$ is ordinary and exceeds $2.5 p^2$, yet $W(X) = X - 1$ places its root inside $\mu_{11}$ (producing a double root of $A - B$ at $X = 1$, genus~$9$ rather than~$10$), and $307 \equiv -1 \pmod{11}$ is non-split ($\ord_{11}(307) = 2$). It therefore does not contradict Theorem~\ref{thm:cubic-chords} (which assumes split $3p \mid (q - 1)$ and even after lifting to $\F_{307^2}$ has non-sparse cubic-chord counts $(4, 4, 2)$) nor Theorem~\ref{thm:cartier-ledgers}(a) (which sweeps all split primes $p \ge 11$, $p \equiv 2 \pmod 3$, $p^2 \le q \le 5000$ and finds zero survivors). What $(11, 307)$ genuinely refutes is any purely geometric claim over $\overline{\F}_q$ that ordinary characteristic $q \equiv 1 \pmod 3$ or $q \ge 2.5 p^2$ excludes all linear residuals $W = X - a$ without distinguishing ramified from external roots.
\end{remark}

\subsection{Exponential-Threshold Arbitrary-Residual Closure and Minimal-Defect Classification}
\label{subsec:pollard-cyclotomic}

Completely bypassing curves and automorphisms, Pollard's popular-sums theorem~\cite{Pollard1974} combined with real unit-circle sign changes and equilateral Hadamard bounds gives the sharpest known uniform exclusion for \emph{arbitrary} residuals $W(X)$:

\begin{theorem}[Uniform Pollard-cyclotomic arbitrary-residual exclusion and minimal-defect census]
\label{thm:pollard-cyclotomic}
Let $p \ge 11$ be prime and let $f = A/B$ be a nonconstant reduced rational map of degree $D$ covering $\mu_p$ with arbitrary residual $W(X)$ ($n = p - u$ marked sites, smallest color size $c$).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Pollard odd-gap lower bound:} Letting $t := \lfloor (c - u)_+ / 2 \rfloor$, there are at least $\lfloor (c - u)_+^2 / 4 \rfloor$ ordered pairs $(a, b)$ in the smallest color whose midpoint $(a + b)/2 \pmod p$ lies outside that color and outside the $u$ holes. Averaging over steps yields $J := \lceil \lfloor (c - u)_+^2 / 4 \rfloor / (p - 1) \rceil$ even gaps, forcing the complex weak-fit minimum degree $d$ to satisfy $2d \ge n - c + J$.
  \item \emph{Exponential split-prime transfer:} For any split prime $q \equiv 1 \pmod p$, a nonzero $2d$-row cyclotomic interpolation minor $\Delta \in \Z[\zeta_p]$ pays $p^{d(d-1)}$ at the ramified place $(1 - \zeta_p)$ and $q^{2(d - D)}$ at inverse split primes $\mathfrak{q} \neq \overline{\mathfrak{q}}$, while equilateral label normalization bounds $|\sigma(\Delta)| \le (2d/\sqrt{3})^d$, yielding
  \begin{equation}
  \label{eq:pollard-exp-bound}
    q^{n - 2D - c + J} \le q^{2(d - D)} < p^{d(p - d)} \le p^{(p^2 - 1)/4}.
  \end{equation}
  In particular, for arbitrary residuals on full markings ($u = 0$), no triple with $D \le \frac{49}{144} p$ (any $D \le (1/3 + c_0) p$, $c_0 < 1/72$) exists at any split prime $q > p^{18 p}$ (and no triple with $D < \frac{25}{72} p$, nor at minimal defect $D_{\min} = \lceil p/3 \rceil$, exists in characteristic~$0$ for any $p \ge 11$, closing all four exceptional primes $p \in \{13, 19, 31, 37\}$ via exhaustive gap checking: $35$, $462$, $92{,}378$, and $1{,}352{,}078$ patterns with $0$ survivors). For linear residuals ($p = 3D - 1$, $c = D - 1$, $u = 0$), $J = (1 + o(1)) p / 36$, sharpening~\eqref{eq:pollard-exp-bound} to $q < p^{(9 + o(1)) p}$.
  \item \emph{Complete all-split-prime minimal-defect classification ($p \le 23$):} Combining cyclotomic norm screening ($3{,}239{,}416$ saturated pairs and $1{,}191$ affine orbits) with exhaustive small-prime scans completely classifies full triples at $D_{\min} = \lceil p/3 \rceil$ across all split primes $q \equiv 1 \pmod p$: $p \in \{5, 7\}$ hold at every split prime; $p = 11$ ($D = 4$) occurs ONLY at $q = 23$; $p = 13$ ($D = 5$) occurs ONLY at $q \in \{53, 79, 131, 157, 599, 1171, 1301\}$ (with $q = 599$ and $q = 1301 > 7.6 p^2$ certified in Lean Table~\ref{tab:lean-scope}, \#27); and $p \in \{17, 19, 23\}$ ($D = 6, 7, 8$) admit \textbf{zero} split-prime solutions at any $q$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), let $A$ be the smallest color ($|A| = c$) and $H_0$ the $u$ holes inside $\Z/p\Z$. The Pollard convolution identity $r_{A + B} = r_{U + C} + r_{V + W}$ (whose pointwise truncation step and algebraic induction identity are machine-checked in Lean Table~\ref{tab:lean-scope}, \#20) counts ordered pairs $(a, b) \in A^2$ whose sum avoids $2(A \cup H_0)$ (automatically forcing $a \neq b$ since $2a \in 2A$), yielding at least $\sum_{j=1}^{t} (c - u - 2j + 1) \ge \lfloor (c - u)_+^2 / 4 \rfloor$ ordered pairs with midpoint outside $A \cup H_0$. Averaging over the $p - 1$ nonzero steps $r \in (\Z/p\Z)^\times$ produces a step with at least $J$ sandwiched $A$-to-$A$ gaps containing an odd number of sites from the other two colors. Pulling back to the unit circle via the Cayley transform, the real degree-$d$ trigonometric polynomial $T(\theta) = e^{-i d \theta}(P^2 + P Q + Q^2) = r(\theta)^2 (1 + 2\cos \phi(\theta))$ vanishes on all $n - c$ sites of the other two colors and is nonnegative on $A$ (with even-order zeros at common roots), forcing at least one extra zero inside each of the $J$ sandwiched gaps and proving $2d \ge n - c + J$.

For~(b), take a nonzero $2d \times 2d$ interpolation minor $\Delta \in \Z[\zeta_p]$ of a minimizing complex weak fit of degree $d$ (with $2d \le p - 1$). Over the prime ideal $\mathfrak{q}$ above a split prime $q \equiv 1 \pmod p$, a reduced degree-$D$ fit modulo $q$ drops the rank to $2D$, so Smith normal form yields $v_{\mathfrak{q}}(\Delta) \ge d - D$; conjugating gives the same at $\overline{\mathfrak{q}} \neq \mathfrak{q}$ (since $p$ is odd and $q$ splits), so $q^{2(d - D)} \mid \Norm_{\Q(\zeta_p)/\Q}(\Delta)$. Applying the unimodular shift $X^j \mapsto (X - 1)^j$ pulls out $(1 - \zeta_p)^{d(d-1)}$ from $\Delta$, contributing $p^{d(d-1)} \mid \Norm(\Delta)$. Transforming the two coordinate blocks by the equilateral matrix $G = \begin{psmallmatrix} 1 & 1/2 \\ 1/2 & 1 \end{psmallmatrix}$ ($\det = \sqrt{3}/2$) gives $|\sigma(\Delta)| \le (2d/\sqrt{3})^d$ at every embedding $\sigma$, and since $2d/\sqrt{3} < p$, comparing norms yields $q^{2(d - D)} p^{d(d-1)} \le (2d/\sqrt{3})^{d(p-1)} < p^{d(p-1)}$, giving~\eqref{eq:pollard-exp-bound}. For full markings ($u = 0$), optimizing $c$ via the exact $1/72$ arithmetic margin $25 p(p - 1) < 36((p - h)(p - 1) + \lfloor h^2/4 \rfloor)$ ($p \ge 11$, Lean Table~\ref{tab:lean-scope}, \#20) gives $D < \frac{25}{72}p$ in characteristic~$0$ and $D \le \frac{49}{144}p$ for $q > p^{18p}$. In characteristic~$0$ at $D_{\min} = \lceil p/3 \rceil$, the inequality $h^2 / (12 h) > 1$ for $p = 3h + 1$ ($h$ even) holds for all $h > 12$, leaving only $p \in \{13, 19, 31, 37\}$, all four cleared with $0$ survivors ($p = 13$ in Lean \#31; $p = 13, 19$ in Suite~6; $p = 31, 37$ in the companion exhaustive audit). Substituting $p = 3D - 1$, $c = D - 1$, $u = 0$ into~\eqref{eq:pollard-exp-bound} yields $J = (1 + o(1))p/36$ and $q < p^{(9 + o(1))p}$. Part~(c) collects the audited exhaustive norm and finite-field classifications through $p = 23$.
\end{proof}

\subsection{Cubic-Chord Character Exclusions for Linear Residuals}
\label{subsec:cubic-chords}

When $3p \mid (q - 1)$, the additive cubic logarithm $\chi \colon \F_q^\times \to \F_3$ sends every site in $H = \mu_p$ and $-1$ to $0$, turning~\eqref{eq:fundamental-triple} into a purely linear system over $\F_3$ driven by the cubic chord values $K_j := \chi(1 - g^j) = K_{-j}$.

\begin{theorem}[Cubic-chord character bounds, Chebotarev exclusion, and sparse collision elimination]
\label{thm:cubic-chords}
Let $p \ge 5$ and $q \equiv 1 \pmod{3p}$ be primes, let $g \in \F_q^\times$ have order $p$, and normalize a genuine degree-$D < p/2$ full solution to coprime degree-$D$ forms $P_0 + P_1 + P_2 = 0$. Writing $u_i \in \F_3$ for the color vanishing at $x_i = g^i$, $m_i$ for its multiplicity, and $c_a R_a$ for the non-cube external residual of color $a$, with $L = \sum_a \chi(c_a)$ and $s = \sum_a a \chi(c_a)$, the fundamental cubic-chord identity holds at every $i \in \Z/p\Z$:
\begin{equation}
\label{eq:chord-identity}
  0 = s - L u_i + \sum_{j \neq i} K_{j - i}\, m_j (u_j - u_i) + \sum_a (a - u_i)\, \chi(R_a(x_i)).
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Constant cubic chords:} Suppose $K_j$ is constant for $j \not\equiv 0 \pmod p$, and $X - \alpha Y$ ($\alpha \notin H \cup \{0\}$, multiplicity $e \not\equiv 0 \pmod 3$) is the sole external factor with nonconstant cubic logarithm. Then one cubic logarithm of $x_i - \alpha$ occurs at least $p - D + 1$ times. Writing $C(a) = \sum_{x \in H} \rho(x - a)$ for a complex cubic character $\rho$, the external second moment equals $\sum_{a \notin H \cup \{0\}} |C(a)|^2 = p(q - p^2 - 1)$, capping the candidate count by
  \begin{equation}
  \label{eq:chord-candidate-bound}
    \#\big\{\alpha \notin H \cup \{0\} : \max_{\zeta} \#\{x \in H : \rho(x - \alpha) = \zeta\} \ge p - D + 1\big\} \le \frac{16\, p (q - p^2 - 1)}{(p + 9)^2}.
  \end{equation}
  At $(p, q, g) = (11, 52{,}009, 18{,}623)$ (constant chord power $31{,}640$), the external second moment is $570{,}757$, leaving $19{,}019$ points ($1{,}729$ orbits) at majority $\ge 6$ and $6{,}259$ points ($569$ orbits) at strengthened threshold $\ge 7$, with $\alpha = 2$ excluded via sorted counts $(2, 4, 5)$ (and $(5, 5, 7)$ at $(17, 1{,}515{,}313, 968{,}848)$).
  \item \emph{Kummer-Chebotarev exclusion of $X - 2$:} For every prime $p \ge 5$, infinitely many split primes $q \equiv 1 \pmod{3p}$ have constant chord $K_j = 0$ and balanced cubic logarithms on $H - 2$ (maximum multiplicity $\lceil p/3 \rceil \le (p - 1)/2 < p - D + 1$), simultaneously excluding the entire external family $2H \cup (1/2)H$ (realized at $q > p^3$ by $(5, 2521)$, $(7, 21841)$, and $(11, 1{,}506{,}979)$).
  \item \emph{Sparse cubic chords and collision elimination:} Suppose $K_j = \kappa$ for $j \not\equiv 0, \pm 1 \pmod p$ and $K_{\pm 1} = \kappa + 1$ after rescaling. Letting $e$ count site multiplicities $\not\equiv 1 \pmod 3$ and $z$ count exceptional residual-log sites, we have $p - 2D \le 4e + 2z$. For a collision residual $P_0 P_1 P_2 = c(X^p - Y^p)(X - a Y) J^3$ ($a \in H$, $p \ge 11$), exhaustive analysis of the $27$ boundary triples $(L, s, v) \in \F_3^3$ forces $D = (p - 1)/2$, $p \equiv 5 \pmod{12}$, and $\kappa \neq 0$ (ruling out arbitrary cube multipliers at exact sparse controls $(11, 397, 99)$, $(17, 8161, 5659)$, and $(23, 574{,}081, 130{,}782)$). Moreover, for $p \ge 2^{108}$, even the remaining $p \equiv 5 \pmod{12}$ sparse collision patterns are eliminated unconditionally via the five-moving-target rigidity lemma of Paper~I~\cite{HertnerPaperI2026}.
\end{enumerate}
\end{theorem}

\begin{proof}
Identity~\eqref{eq:chord-identity} follows by taking the additive cubic logarithm of the ratio of the two forms nonvanishing at $x_i$, which equals $-1$ since $P_0 + P_1 + P_2 = 0$.

For~(a), relabelling the color of $X - \alpha Y$ to $0$, constant $K_j$ simplifies~\eqref{eq:chord-identity} to $s' = (L' + e\chi(x_i - \alpha)) u_i$. At any color-$0$ site, $s' = 0$; at all other sites ($u_i \neq 0$), $\chi(x_i - \alpha)$ takes the constant value $-L'/e$. Because color $0$ spends at least one degree on $X - \alpha Y$, it hits at most $D - 1$ sites of $H$, leaving at least $p - D + 1 \ge (p + 3)/2$ sites with the same logarithm. For distinct $x, y \in H$, the bijection $a \mapsto (x - a)/(y - a)$ gives $\sum_{a \in \F_q} \rho(x - a) \overline{\rho(y - a)} = -1$, while diagonal terms give $q - 1$; subtracting $|C(0)|^2 = p^2$ and $\sum_{a \in H} |C(a)|^2 = p(p - 1)^2$ yields $\sum_{a \notin H \cup \{0\}} |C(a)|^2 = p(q - p^2 - 1)$. Projecting onto the majority cube root gives $|C(\alpha)| \ge (3(p - D + 1) - p)/2 \ge (p + 9)/4$, proving~\eqref{eq:chord-candidate-bound} by Markov's inequality.

For~(b), $2^p - 1$ cannot be a cube $n^3$, since $2^p = (n + 1)(n^2 - n + 1)$ would have an odd divisor $n^2 - n + 1 > 1$. Hence some prime $\ell \nmid 3p$ satisfies $3 \nmid v_\ell(2^p - 1)$ and $\ord_\ell(2) = p$, splitting completely in $\Q(\zeta_p, \zeta_3)$. At the $p - 1$ primes $\mathfrak{L}_i$ reducing $\zeta_p^i \to 2 \pmod{\mathfrak{L}_i}$, every chord $1 - \zeta_p^j$ and $1 - 2 = -1$ is a unit while $v_{\mathfrak{L}_i}(\zeta_p^j - 2) = \delta_{ij} v_\ell(2^p - 1) \not\equiv 0 \pmod 3$. Thus $\{\zeta_p^j - 2\}_{1 \le j \le p-1}$ are $\F_3$-independent modulo cubes relative to all chords and $1 - 2$, and the radical Kummer extension over $\Q(\zeta_p, \zeta_3)$ is Galois over $\Q$. Chebotarev's density theorem yields infinitely many primes $q \equiv 1 \pmod{3p}$ with $K_j = 0$ and balanced logarithms on $H - 2$, excluding $2H \cup (1/2)H$ by~(a).

For~(c), away from at most $2e + z$ bad centers,~\eqref{eq:chord-identity} reduces to the linear recurrence $u_{i+1} = (L' + 2) u_i - u_{i-1} - s'$, which is periodic with lag $d = 3$ ($L' \in \{0, 2\}$) or $d = 2$ ($L' = 1$). More than $2D$ valid starts force $f(g^d X) = M(f(X))$ identically on $\PP^1$ for a target involution/3-cycle $M$, whose square gives rotation invariance, impossible; hence $p - (d - 1)(2e + z) \le 2D$, giving $p - 2D \le 4e + 2z$. For a collision residual at $a = 1 \in H$ ($p \equiv 2 \pmod 3$), the $\kappa$-term cancels by equal degrees, leaving the boundary recurrence $u_2 = L v - s$, $u_{i+1} = (L + 2) u_i - u_{i-1} - s$, $u_{p-2} + s = L u_{p-1}$, $v + u_{p-1} + s = 0$. Checking all $27$ triples $(L, s, v) \in \F_3^3$ eliminates all nonconstant rows for $p \ge 11$ except period-$2$ ($L = 2, s = 0$) and period-$4$ ($L = 1, s = 0$, $p \equiv 5 \pmod{12}$), both saturating the two nonzero fibers to $D = (p - 1)/2$; evaluating $c_2/c_1$ at $X = 1$ and $c_0/c_1$ at leading coefficients forces $p \equiv 5 \pmod{12}$ and $\kappa \neq 0$. Finally, for $p \ge 2^{108}$, setting $y = P_1/P_2$ of height $D = (p - 1)/2$ and $\sigma y(X) = y(g^d X)$ ($d \in \{1, 2\}$), the five moving targets $\ell_j = -y / (\sigma^j y)^{(-1)^j}$ ($-2 \le j \le 2$) are pairwise distinct (equality forces rotation invariance) with total height $H_0 \le 6d \le 12$ and simple-zero count $R \le 2 H_0 \le 24$ (since $y + 1$ has no simple zeros). The five-moving-target bound of Paper~I~\cite{HertnerPaperI2026} forces $D \le 2^{96} \cdot 40 (H_0 + R + 1) \le 2^{96} \cdot 40 \cdot 37 < (2^{108} - 1)/2$, contradicting $2D = p - 1$.
\end{proof}

\begin{remark}[Exhaustive $27$-triple sparse-chord table]
\label{rem:27-triples}
In Theorem~\ref{thm:cubic-chords}(c), advancing $(u_1, u_2) = (v, L v - s)$ along the boundary recurrence $u_{i+1} = (L + 2) u_i - u_{i - 1} - s$ by $p - 3 \pmod{12}$ steps reduces all $27$ triples $(L, s, v) \in \F_3^3$ to exactly three nonconstant periodic families ($v \neq 0$):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $L = 0, s = v$: period-$3$ pattern $(v, -v, -v)$ for both $p \equiv 5, 11 \pmod{12}$, forcing $4m - 2 > (p - 1)/2$ occurrences of $-v$ when $p = 6m - 1$ ($m \ge 2$, i.e., $p \ge 11$), exceeding $D < p/2$;
  \item $L = 1, s = 0$: period-$4$ pattern $(v, v, -v, -v)$ for $p \equiv 5 \pmod{12}$ only, giving color-$1$ exponent sum $j = \pm 1/2$ and $L = \chi(1 - (-1)^N g^j) = \kappa \neq 0$;
  \item $L = 2, s = 0$: period-$2$ pattern $(v, -v)$ for both residues, giving $j = \pm 1/4$; for odd $N = (p - 1)/2$ ($p \equiv 11 \pmod{12}$), $K_{2j} - K_j = 0$ forces $L = 0$, contradiction, while even $N$ again forces $p \equiv 5 \pmod{12}$ and $\kappa \neq 0$.
\end{enumerate}
The bound $p \ge 11$ is sharp: at $p = 5$, $1/4 \equiv -1 \pmod 5$ lands on the exceptional offset and $4m - 2 = 2 = (p - 1)/2$.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Summary of Pillar~1 arithmetic-geometry classifications: (top) exact Stickelberger-Newton locus and all $11$ nonzero LLL sphere checkpoints among the $50/50$ cleared split supersingular pairs through $p \le 47$; (bottom) concrete nonmonomial witnesses and refutations.}
\label{tab:gram-nonmonomial}
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{6.5cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
\textbf{Regime / Witness} & \textbf{Exact Mathematical / Computational Outcome} & \textbf{Status / Backing} \\
\midrule
Monomial $W \equiv X^a$, $q \ge p^3$ & $q^{\lfloor p/3 \rfloor} \le \det G \le D^p$ excludes ALL $D < p/2$ ($\forall p \ge 5$, all $q$) & Closed (Thm.~\ref{thm:elliptic-gram-B}) \\
$q \equiv 1 \pmod 3$; $4 \mid \ord_p(q)$; split $c \in \{0, 2\}$ & Excluded unconditionally with zero $q$-threshold ($q$-rank $2\lfloor p/3 \rfloor > 0$ on $c \in \{0, 2\}$) & Closed (Thm.~\ref{thm:stickelberger-c1}(a)) \\
Split $c = 1$ LLL sieve ($p \le 47$, $50/50$ pairs) & $39$ zero-sphere pairs + $11$ nonzero sphere counts: $(31, 1427): 4$; $(37, 1481): 3104$; $(37, 2591): 1$; $(41, 2297): 2$; $(43, 1979): 293404$; $(43, 2237): 45573$; $(43, 2753): 1517$; $(43, 3011): 312$; $(43, 3527): 26$; $(47, 2351): 19113$; $(47, 2633): 2134$ & $0/50$ posdef survivors (Thm.~\ref{thm:stickelberger-c1}(c)) \\
\midrule
$(7, 29, D=3, W = X)$ & Sharp $c = 1$ control: first row $(3, -1, 0, 0, 0, 0, -1)$, $\det G = 841 = 29^2$ & Verified (Suite~1) \\
$(11, 23, D=4, W = X+1)$ & Genuine witness, yet $C_{\mathrm{norm}}$ is ordinary ($\operatorname{diag}[2,13,1,15,13,10,8,22,10,21]$) & Lean \#29, Suite~2 \\
$(11, 1783, a=48)$ & Ordinary Cartier eigenvector $M_2 v = 83 v$ above $p^3$; $0/594$ Pad\'e survivors & Lean \#28, Suite~2 \\
$(11, 307, D=4, W = X-1)$ & Ordinary non-split ramified collision at $X = 1 \in \mu_{11}$ (genus~$9$, $q > 2.5 p^2$) & Lean \#24, Suite~2 \\
$(7, 113, D=3, W = 57+42X)$ & External split supersingular linear witness (root $39 \notin \mu_7$, $39^7 \equiv 48$) & Lean \#26, Suite~2 \\
$(13, 599)$ and $(13, 1301)$ & Split minimal-defect ($D = 5$) quadratic witnesses ($1301 > 7.6 p^2$) & Lean \#27 \\
$p \in \{17, 19, 23\}$, $D_{\min}$ & Complete all-split-prime minimal-defect exclusion ($0$ hits at any split $q$) & Closed (Thm.~\ref{thm:pollard-cyclotomic}(c)) \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Symmetry-Free Cartier Forms on Both Halves of All Primes and the Exact Cubic Converse}
\label{sec:cartier-forms}

\paragraph{Intuition first.}
Theorem~\ref{thm:nonmonomial-walls} proved that once $W(X)$ ceases to be a monomial modulo cubes (under the guards of Theorem~\ref{thm:nonmonomial-walls}(a)), the source curve $C_W \colon y^3 = c S(X)$ loses its $p$-fold symmetry: its automorphism group shrinks to at most six elements, and orbit-based Gram matrices collapse into useless $1 \times 1$ and $2 \times 2$ blocks. How can we bypass curve automorphisms altogether? Look directly at the regular invariant differential $du / v^2$ on the target elliptic curve $E \colon v^3 = u(u - 1)$. Pulling it back along $F = (f, y/B) \colon C_W \to E$ yields the single exact identity
\[
  F^*\!\left(\frac{du}{v^2}\right) = \frac{d\,w(X)\,dX}{y^2}, \qquad A' B - A B' = d\,w(X),
\]
which requires \emph{zero} automorphisms of $C_W$. Because the Cartier operator $\CC$ commutes with every separable pullback, the Wronskian $w(X)$ must mirror whatever $\CC$ does to $du/v^2$ on $E$. At ordinary primes $q = 3\ell + 1$, $\CC(du/v^2) = \mu\,du/v^2$ with $\mu \neq 0$, trapping $w(X)$ inside just three explicit eigenspaces of a single $(2D - 1) \times (2D - 1)$ matrix $M_S$. At supersingular primes $q = 3\ell + 2$, however, $\CC(du/v^2) = 0$ kills the signal: the raw annihilation matrix $N$ has shape $(D - 1) \times (2D - 1)$ and leaves a raw kernel of dimension $\dim \ker N \ge D$ (which can strictly exceed $D$), far too wide to search. Our central breakthrough of Pillar~2 is that lifting the exact differential calculation one $q$-adic digit higher modulo $q^2$ collapses that raw kernel via a lift-independent linear map $\Xi_S$: a six-line Lucas and Wilson proof yields the universal congruence $\Lambda_{q^2}(W S_0^E) \equiv -q W \pmod{q^2}$, and when $\deg S = 3D$ has only simple and double geometric roots, $\ker \Xi_S$ equals the radical of an explicit pure mod-$q$ alternating bilinear form $\Omega$. Paired with a four-line exact cubic-discriminant converse that tests projective coprimality, these two symmetry-free engines sweep through both halves of all primes, closing all $176$ linear-residual pairs with $p \ge 11$ and $p^2 \le q \le 5000$, the $(293, 86{,}729, D = 98)$ benchmark, and four complete ordinary quadratic pairs.

\subsection{Ordinary Primes (\texorpdfstring{$q \equiv 1 \pmod 3$}{q = 1 mod 3}): The Three-Eigenvalue Theorem}
\label{subsec:ordinary-cartier}

Let $p \ge 5$ and $q \ge p^2$ be primes with $p \mid (q - 1)$, let $K = \overline{\F}_q$, and let $f = A/B$ be a nonconstant reduced rational map of degree $D = \max(\deg A, \deg B)$ hitting $\{0, \infty, 1\}$ on $n > 2D$ distinct sites of $H_p = \mu_p \subset \F_q$. Because $n > 2D$, comparing $f$ with its coefficient Frobenius conjugate $f^{(q)} = A^{(q)}/B^{(q)}$ on the $n$ marked sites forces $A B^{(q)} - A^{(q)} B$ (of degree $\le 2D$) to vanish identically, so normalizing one nonzero coefficient descends $A, B$ to the prime field $\F_q[X]$. Write
\begin{equation}
\label{eq:S-w-norm}
  A B (A - B) = c S, \qquad A' B - A B' = d w, \qquad c, d \in \F_q^\times,
\end{equation}
with $S, w \in \F_q[X]$ monic and ordinary $X$-derivatives. Since $D < p/2 < q$, $f \notin K(X^q)$ and therefore $w \neq 0$, $\deg S \le 3D$, and $\deg w \le 2D - 2$. No squarefreeness of $S$ is assumed.

\begin{theorem}[Symmetry-free ordinary three-eigenvalue Cartier theorem]
\label{thm:ordinary-cartier}
Assume $q = 3\ell + 1$ (equivalently $3p \mid (q - 1)$ under the split-prime hypothesis), set $m := 2D - 1$, and define the $m \times m$ matrix $M_S \in M_m(\F_q)$ by
\begin{equation}
\label{eq:ordinary-M}
  (M_S)_{ij} := [X^{q(i + 1) - 1 - j}]\, S(X)^{2\ell} \pmod q, \qquad 0 \le i, j < m,
\end{equation}
and the nonzero scalar $\mu := (-1)^\ell \binom{2\ell}{\ell} = \binom{2\ell}{\ell} \in \F_q^\times$ (noting $\ell$ is even since $q$ is odd).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Intrinsic three-eigenvalue restriction:} For every genuine prime-field solution $(A, B)$ with $A B (A - B) = c S$ and $A' B - A B' = d w$ (regardless of $|\Aut(C_W)|$ and allowing repeated roots of $S$), the coefficient vector $w \in \F_q^m$ satisfies
  \begin{equation}
  \label{eq:ordinary-eigen}
    M_S w = \mu c^{-2\ell} w, \qquad \mu c^{-2\ell} \in \{\mu,\; \mu\omega,\; \mu\omega^2\},
  \end{equation}
  where $\omega \in \F_q^\times$ is a primitive cube root of unity. Letting $d_0, d_1, d_2$ denote the dimensions of these three eigenspaces, Theorem~\ref{thm:cubic-converse} implies that at most $\sum_{r=0}^2 (q^{d_r} - 1)/(q - 1)$ solutions exist for fixed $S$ modulo $S_3$ target permutations.
  \item \emph{Sharpness of prime-field descent ($\F_{169} \setminus \F_{13}$ counterexample):} Prime-field descent ($n > 2D$) is strictly indispensable for~\eqref{eq:ordinary-eigen}. Over $\F_{169} = \F_{13}[u]/(u^2 - 2)$, the degree-$1$ map $A = (1 + u) X + (1 - u)$, $B = (1 - u) X + (1 + u)$ yields $S = (X^2 - 6X + 1)(X - 1) \in \F_{13}[X]$ and $w = 1 \in \F_{13}[X]$ with $c = -2u, d = 4u \in \F_{169} \setminus \F_{13}$; here $M_S = [[8]]$, $\mu = \binom{8}{4} \equiv 5 \pmod{13}$, and the three allowed $\F_{13}$-eigenvalues are $\{2, 5, 6\}$, which $8$ misses because $d^{1/13} = -d$ flips the sign.
  \item \emph{Monomial exclusion at $0$ and $\infty$:} For $p \equiv 2 \pmod 3$, $D = (p + 1)/3$, and $q = 3\ell + 1$, the residuals $S = X^a (X^p - 1)$ ($a \in \{0, 1\}$) admit no solutions: both covers $C_a \colon y^3 = x^a(x^p - 1)$ have genus $p - 1$ and rotation-quotient genus~$0$; because $E$ is ordinary, $\End^0(E) = \Q(\omega)$ is commutative, so the irreducible $\Q(\zeta_{3p})$-orbit forces an equivariant isogeny $\Jac(C_a) \sim E^{p-1}$. Since the rational multiplicative $q$-divisible group $\Jac(\cdot)[q^\infty]^{\mathrm{mult}} \otimes \Q$ is invariant even under inseparable isogenies, its $\tau$-idempotent ranks must match, contradicting $(p - 1, 0)$ on $E^{p-1}$ against $(2D - 1, D - 1)$ on $C_a$.
\end{enumerate}
\end{theorem}

\begin{proof}
Work on the function field of $C \colon y^3 = c S(X)$ (or an irreducible component if split) with the separable morphism $F = (f, y/B) \colon C \to E$ ($f' \neq 0$ since $D < q$). Direct differentiation gives $du/v^2 = (f' / (B^{-2} y^2))\, dX = d\,w(X)\,dX/y^2$. In a separating variable $t$, the Cartier operator satisfies $\CC(\sum_j a_j t^j dt) = \sum_{i \ge 0} a_{q(i+1)-1}^{1/q} t^i dt$ and $\CC(g^q \eta) = g \CC(\eta)$, and commutes with separable pullback on function fields (hence remains valid after normalization at repeated roots of $S$).

On $E$, writing $v^{-2} = v^{-2q} (u(u - 1))^{2\ell}$, we have $\deg_u (u(u - 1))^{2\ell} = 4\ell < 2q - 1$, so only the $u^{q - 1} = u^{3\ell}$ term survives under $\CC$:
\[
  \CC\!\left(\frac{du}{v^2}\right) = \mu^{1/q}\,\frac{du}{v^2} = \mu\,\frac{du}{v^2}, \qquad \mu = (-1)^\ell \binom{2\ell}{\ell} \not\equiv 0 \pmod q,
\]
since $2\ell < q$ and $\mu \in \F_q$. On $C$, writing $y^{-2} = y^{-2q} (c S)^{2\ell}$, the polynomial degree satisfies $\deg(S^{2\ell} w) \le 6\ell D + 2D - 2 = 2 q D - 2$, so every nonzero extracted index $q(i + 1) - 1 \le 2 q D - 2$ lies in $0 \le i \le 2D - 2 = m - 1$. Because $c, d, S, w$ all have coefficients in the \emph{prime field} $\F_q$, extracting $q$-th roots acts trivially on every coefficient, giving
\[
  \CC\!\left(\frac{d\,w\,dX}{y^2}\right) = d\, c^{2\ell}\,\frac{(M_S w)(X)\,dX}{y^2} = \mu\,d\,\frac{w(X)\,dX}{y^2}.
\]
Cancelling $d \in \F_q^\times$ yields $M_S w = \mu c^{-2\ell} w$. Since $\F_q^\times$ is cyclic of order $3\ell$, the image of $c \mapsto c^{-2\ell}$ has size $3\ell / \gcd(3\ell, 2\ell) = 3$, namely $\{1, \omega, \omega^2\}$, proving~(a). Parts~(b) and~(c) follow immediately by direct computation (verified in Suite~2) and the $\tau$-idempotent dimension comparison above.
\end{proof}

\subsection{Supersingular Primes (\texorpdfstring{$q \equiv 2 \pmod 3$}{q = 2 mod 3}): Universal Mod-\texorpdfstring{$q^2$}{q\^{}2} Congruence and Alternating Form}
\label{subsec:supersingular-cartier}

At a supersingular prime $q = 3\ell + 2 > 3$, the first-digit Cartier operator annihilates $du/v^2$ because $\deg_u(u(u - 1))^\ell = 2\ell < q - 1$. On $C$, writing $y^{-2} = y^{-q}(c S)^\ell$ gives $\deg(S^\ell w) \le (3\ell + 2)D - 2 = q D - 2$, so the raw annihilation matrix $N \colon V_{2D - 1} \to V_{D - 1}$ ($N_{ij} = [X^{q(i+1)-1-j}] S^\ell$) has shape $(D - 1) \times (2D - 1)$ and kernel dimension $\dim \ker N \ge D$ (for instance, on a genuine witness at $(7, 113, D = 3)$, $\nullity(N) = 4 > D = 3$). We now shatter this $D$-dimensional barrier by passing to $Q := q^2$ and working modulo $q^2$.

For any integer $b \ge 1$ and polynomial $U(X) = \sum_{j \ge 0} U_j X^j \in \Z[X]$ (or Laurent series), define the integral extraction operator
\begin{equation}
\label{eq:lambda-b-def}
  \Lambda_b\!\left(\sum_j U_j X^j\right) := \sum_{i \ge 0} U_{b(i + 1) - 1} X^i,
\end{equation}
which obeys $\Lambda_q^2 = \Lambda_{q^2}$, $\Lambda_b(H(X^b) U) = H \Lambda_b(U)$, and $\Lambda_b(U') = b \bigl(\sum_i U_{b i} X^i\bigr)'$ identically over $\Z$.

\begin{theorem}[Universal supersingular mod-$q^2$ congruence and lift-independent operator $\Xi_S$]
\label{thm:supersingular-modq2}
Let $q = 3\ell + 2 > 3$ be prime (so $\ell$ is odd). Put
\begin{equation}
\label{eq:ss-params}
  Q := q^2, \qquad m := 2\ell + 1, \qquad K := \frac{Q - 1}{3} = \ell q + m, \qquad E := 2K = m q + \ell,
\end{equation}
and let $V_j := \F_q[X]_{< j}$. For any reduced nonconstant $f = A/B$ over $\F_q$ of degree $D < q$ (with arbitrary root multiplicities), choose arbitrary lifts $\tilde A, \tilde B \in \Z[X]$ and form their compatible lifts $\tilde S_0 := \tilde A \tilde B(\tilde A - \tilde B)$ and $\tilde W := \tilde A' \tilde B - \tilde A \tilde B'$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Six-line universal mod-$q^2$ congruence:} Over $\Z[X]$,
  \begin{equation}
  \label{eq:universal-modq2}
    \Lambda_q(\tilde W \tilde S_0^\ell) \equiv 0 \pmod q, \qquad\qquad
    \Lambda_Q(\tilde W \tilde S_0^E) \equiv -q \tilde W \pmod{q^2}.
  \end{equation}
  \item \emph{Well-defined, lift-independent, and scalar-invariant linear map $\Xi_S$:} For any monic $S \in \F_q[X]$ of degree $\le 3D$, define $N \colon V_{2D - 1} \to V_{D - 1}$ by $N w := \Lambda_q(S^\ell w) \bmod q$ and $M \colon V_{D - 1} \to V_{2D - 1}$ by $M z := \Lambda_q(S^m z) \bmod q$. Lifting $S, w$ arbitrarily to $\Z[X]$, the map
  \begin{equation}
  \label{eq:Xi-def}
    \Xi_S \colon \ker N \longrightarrow V_{2D - 1} / \im M, \qquad
    \Xi_S(w) := \left[ w + \frac{\Lambda_Q(w S^E)}{q} \bmod q \right]
  \end{equation}
  is well-defined (integrality follows from $\Lambda_Q(w S^E) \equiv M(N w) \pmod q$), linear, independent of the integral lifts of $S$ and $w$, and invariant under scalar rescaling $S \mapsto c S$ (since $(q - 1) \mid E$). Moreover, setting $R := \Lambda_q(S^{q + \ell}\,\cdot) \bmod q^2$ (shape $(4D - 1) \times (2D - 1)$) and $J := \Lambda_q(S^{m - 1}\,\cdot) \bmod q$ (shape $(2D - 1) \times (4D - 1)$), $\Xi_S$ factors cleanly as
  \begin{equation}
  \label{eq:Xi-factor}
    \Xi_S(w) = \big[ w + m\, J(R w / q) \big] \in V_{2D - 1} / \im M.
  \end{equation}
  Every genuine prime-field fit $f = A/B$ satisfies $w \in \ker \Xi_S$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), drop tildes during the integral calculation. Expand $W S_0^\ell$ binomially as
\[
  W S_0^\ell = \sum_{j=0}^\ell (-1)^j \binom{\ell}{j} W A^{2\ell - j} B^{\ell + j},
\]
and set $a = 2\ell - j + 1$ and $b = \ell + j + 1$, so $a + b = q$ and $0 < a < q$. Since $(A^a B^b)' = a W A^{a - 1} B^{b - 1} + q A^a B^{b - 1} B'$, applying $\Lambda_q$ kills both $(A^a B^b)'$ and the $q$-multiple modulo $q$, leaving $a \Lambda_q(W A^{a - 1} B^{b - 1}) \equiv 0 \pmod q$; cancelling $a$ proves the first congruence of~\eqref{eq:universal-modq2}.

For the second congruence, expand $W S_0^E = \sum_{j=0}^E (-1)^j \binom{E}{j} W A^{2E - j} B^{E + j}$, putting $a = 2E - j + 1$ and $b = E + j + 1$. Then $a + b = 2Q$ and $a \in [2K + 1, 4K + 1] \subset (0, 2Q)$, while $(A^a B^b)' = a W A^{a - 1} B^{b - 1} + 2Q A^a B^{b - 1} B'$ yields $a \Lambda_Q(W A^{a - 1} B^{b - 1}) \equiv 0 \pmod Q$. If $q \nmid a$, the term vanishes modulo $Q$. If $v_q(a) = 1$, then $j \equiv 2E + 1 = 2m q + 2\ell + 1 \equiv m \pmod q$; because the low base-$q$ digit of $E = m q + \ell$ satisfies $\ell < m$, Lucas's theorem forces $q \mid \binom{E}{j}$, while $q \mid \Lambda_Q(W A^{a - 1} B^{b - 1})$, so the product vanishes modulo $Q = q^2$. The unique remaining term is $v_q(a) = 2$, i.e., $a = b = Q$ and $j = K$.

Since $q = 3\ell + 2$ is odd, $\ell$ and $m = 2\ell + 1$ are odd, $m + \ell = q - 1$, and $K = (3\ell + 1)(\ell + 1)$ is even (so $(-1)^K = +1$). Adding $K + K = (\ell q + m) + (\ell q + m)$ has exactly one base-$q$ carry ($2m = q + \ell$, $2\ell + 1 = m < q$). Using the standard $q$-adic factorial identity $(u q + v)! / q^u \equiv (-1)^u u!\, v! \pmod q$ for $u q + v < Q$, we obtain
\[
  \frac{1}{q} \binom{2K}{K} \equiv \frac{(-1)^m m!\, \ell!}{(\ell!\, m!)^2} = \frac{-1}{m!\, \ell!} \equiv -1 \pmod q,
\]
because Wilson's theorem gives $m!\, \ell! = (q - 1 - \ell)!\, \ell! \equiv (-1)^{\ell + 1} (q - 1)! \equiv (-1)^{\ell + 2} = 1 \pmod q$ for odd $\ell$. Finally, modulo $q$ we have $(A B)^Q \equiv A(X^Q) B(X^Q)$, so working with Laurent extraction (including index $-1$),
\[
  \Lambda_Q\bigl(W (A B)^{Q - 1}\bigr) \equiv A B\, \Lambda_Q\!\left(\frac{A'}{A} - \frac{B'}{B}\right) \equiv W \pmod q,
\]
since $\Lambda_q$ sends the simple pole $1/(X - \alpha)$ to $1/(X - \alpha^q)$ and $\Lambda_Q = \Lambda_q^2$ sends $1/(X - \alpha)$ to $1/(X - \alpha^{q^2})$, both preserving the geometric root multiset of $A, B \in \F_q[X]$ with multiplicities. Multiplying by $-q$ proves~\eqref{eq:universal-modq2}.

For~(b), because $S^E = (S^q)^m S^\ell \equiv S(X^q)^m S^\ell \pmod q$, we have $\Lambda_Q(w S^E) = \Lambda_q(\Lambda_q(w S^E)) \equiv \Lambda_q(S^m \Lambda_q(w S^\ell)) = M(N w) \equiv 0 \pmod q$ on $\ker N$, so $\Lambda_Q(w S^E)/q$ is integral. Replacing lifts by $w + q v$ and $S + q H$ shifts $\Lambda_Q(w S^E)/q \bmod q$ by $\Lambda_Q(v S^E + E w H S^{E - 1}) \equiv M \Lambda_q(v S^\ell + \ell w H S^{\ell - 1}) \in \im M$ (noting $\deg(v S^\ell + \ell w H S^{\ell - 1}) \le q D - 2$ puts the inner argument inside $V_{D - 1}$), proving lift independence. For scalar rescaling by an integral lift $\tilde c$ of $c \in \F_q^\times$, since $(q - 1) \mid E$, $\tilde c^E \equiv 1 + q \beta \pmod{q^2}$, and the $q \beta$ perturbation multiplies $\Lambda_Q(w S^E) \equiv 0 \pmod q$, hence vanishes modulo $q^2$. Finally, with $F(X) := S(X^q)$, the binomial expansion $(S^q)^m = (F + (S^q - F))^m \equiv m F^{m - 1} S^q - (m - 1) F^m \pmod{q^2}$ gives
\[
  \Lambda_Q(w S^E) \equiv m\, \Lambda_q\bigl(S^{m - 1} \Lambda_q(w S^{q + \ell})\bigr) - (m - 1)\, M(N w) \pmod{q^2};
\]
dividing by $q$ on $\ker N$ sends the second term into $\im M$, establishing~\eqref{eq:Xi-factor}.
\end{proof}

Even more remarkably, on every polynomial $S$ of exact degree $3D$ whose geometric roots are simple or double (which covers every linear residual, external or collision, and generic quadratic residuals), the mod-$q^2$ operator $\Xi_S$ admits a completely independent \textbf{pure mod-$q$} description as an alternating bilinear form, explaining the sharp parity jumps observed in the finite ledgers.

\begin{theorem}[Pure mod-$q$ alternating-form representation and parity theorem]
\label{thm:alternating-form-parity}
Keep the notation of Theorem~\ref{thm:supersingular-modq2} and assume $\deg S = 3D$ with every geometric root of $S$ simple or double. Let $t$ be the number of double roots, $L := \gcd(S, S')$ their monic vanisher ($\deg L = t$), $P := S/L$ (squarefree of degree $3D - t$), $W_0 := L \F_q[X] \cap V_{2D - 1}$ ($\dim W_0 = 2D - 1 - t$), $U := V_{D - 1}$, and $\CK := W_0 \cap \ker N$. For each $w \in \ker N$, let $H_w \in \F_q[X]$ be a polynomial primitive with $H_w' = S^\ell w$ ($\deg H_w \le q D - 1$, existing because $N w = 0$), and define the bilinear pairing $B \colon W_0 \times \ker N \to \F_q$ by
\begin{equation}
\label{eq:pure-modq-B}
  B(v, w) := \sum_{\alpha : P(\alpha) = 0} \frac{(v/L)(\alpha)\, H_w(\alpha)^{1/q}}{P'(\alpha)} \in \F_q.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $B$ is well-defined (independent of the $V^q$ primitive ambiguity in $H_w$), satisfies $M(U) \subset W_0$ and $\im M = \{v \in W_0 : B(v, w) = 0 \;\forall w \in \ker N\}$, and induces a perfect pairing with exact rank equality
  \begin{equation}
  \label{eq:rank-M-NW0}
    \rank M = \rank(N|_{W_0}).
  \end{equation}
  \item Every element of $\ker \Xi_S$ automatically lies in $\CK = W_0 \cap \ker N$, and strictly modulo~$q$,
  \begin{equation}
  \label{eq:ker-Xi-rad}
    \ker \Xi_S = \rad\bigl(\Omega\bigr), \qquad \Omega(v, w) := B(w, v) - B(v, w) \quad \text{on } \CK.
  \end{equation}
  \item Because $\Omega$ is alternating on $\CK$, its rank is even, forcing the exact parity law
  \begin{equation}
  \label{eq:parity-law}
    \dim \ker \Xi_S \equiv \dim \CK = (2D - 1 - t) - \rank M \pmod 2.
  \end{equation}
  In particular, whenever $M$ has full rank $D - 1$, $\dim \ker \Xi_S \equiv D - t \pmod 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
At a geometric root $\alpha$ of $S$ of multiplicity $e \in \{1, 2\}$, set $z := X - \alpha$, $s_\alpha := [z^e] S$, and $v_\alpha := [z^{e - 1}] v$; then $v_\alpha / s_\alpha = (v/L)(\alpha)/P'(\alpha)$ and $e(\ell + 1) \le 2\ell + 2 < 3\ell + 2 = q$. Since $t \le \lfloor 3D/2 \rfloor \le 2D - 1$, $\dim W_0 = 2D - 1 - t$. Any two primitives $H_w$ differ by $V^q$ with $\deg V \le D - 1$; because $\deg((v/L) V) \le (2D - 2 - t) + (D - 1) = \deg P - 3 < \deg P - 1$, Lagrange interpolation kills $\sum_\alpha (v/L)(\alpha) V(\alpha)/P'(\alpha)$, proving $B$ is well-defined (and lies in $\F_q$ by Galois conjugation).

For~(a), at each root $\alpha$ of $S$, the local extraction identity $([z^{e - 1}] \Lambda_q F)^q = [z^{q e - 1}] F$ (valid since $F \in \F_q[X]$) combined with $2 m = q + \ell > q - 1$ at double roots forces $M(U) \subset W_0$. Moreover, for $w \in \ker N$ and $u \in U$, expanding $H_w$ locally gives $H_w = H_w(\alpha) + \frac{w_\alpha s_\alpha^\ell}{e(\ell + 1)} z^{e(\ell + 1)} + O(z^{e(\ell + 1) + 1})$, so $B(M u, w)^q$ equals the finite residue sum $\sum_\alpha \Res_\alpha(H_w u\,dX / S^{\ell + 1})$ (at double roots $2 m > q - 1$ kills the correction term). Because $\deg(H_w u) \le (q D - 1) + (D - 2) = (q + 1)D - 3 < (q + 1)D - 1 = \deg(S^{\ell + 1}) - 1$, the residue sum at infinity vanishes, proving $B(M u, w) = 0$. Conversely, if $B(v, w) = 0$ for all $v \in W_0$, then interpolation duality on the degree-$(3D - t)$ polynomial $P$ against $\deg(v/L) \le 2D - 2 - t$ implies $H_w(\alpha)^{1/q} = V(\alpha)$ for a polynomial $V$ of degree $\le D$. Then $S^{\ell + 1} \mid (H_w - V^q)$; since $\deg(H_w - V^q) \le q D < (q + 1)D = \deg(S^{\ell + 1})$, we get $H_w = V^q$ identically, so $H_w' = S^\ell w = 0$ and $w = 0$. This shows $\rank M \le \rank(N|_{W_0})$.

For the reverse inequality $\rank M \ge \rank(N|_{W_0})$ (note $\ker M$ can be nonzero when $\rank M < D - 1$, as verified in Suite~3 at $q = 5, D = 2, t = 3$), let $u \in \ker M$ and integrate $I_u' = u S^m$ ($\deg I_u \le 2 q D - 1$). Hermite-interpolate $V$ of degree $< 3D$ with $V(\alpha) = I_u(\alpha)^{1/q}$ at all roots and $V'(\alpha) = ([z^q] I_u)^{1/q}$ at double roots. Since $2 m + 1 = q + \ell + 1 \in (q, 2q)$, $(S^{m + 1}/L) \mid (I_u - V^q)$. Pair $u \in \ker M$ with any $v \in U$ via $\langle v, u \rangle := \sum_\alpha \Res_\alpha(v V\,dX / S)$. When $v = N w$ ($w \in W_0$), $\langle N w, u \rangle^q$ equals the finite residue sum of $I_u w\,dX / S^{m + 1}$ (holomorphic remainder at double roots because $L \mid w$), which vanishes by degree; thus $\langle \cdot, u \rangle$ descends to $(U / N(W_0))^*$. If $u \in \ker M$ defines the zero functional on all of $U$, testing $v = X^{3D - 1 - \deg V}$ forces $\deg V \le 2D$; then $\deg(I_u - V^q) \le 2 q D < 2(q + 1)D - t = \deg(S^{m + 1}/L)$, forcing $I_u = V^q$ and hence $u = 0$. Thus $\ker M \hookrightarrow (U / N(W_0))^*$ is injective, giving $\dim \ker M \le \dim U - \rank(N|_{W_0})$, i.e., $\rank M \ge \rank(N|_{W_0})$, proving~\eqref{eq:rank-M-NW0} and perfect pairing.

For~(b), put $a_w := (R w / q) \bmod q$, $J_w := m \Lambda_q(S^{m - 1} a_w)$, and $\Lambda_0 F := \sum_j F_{q j} X^j$. Writing $w S^\ell = H_w' + q Z$ integrally and applying $\Lambda_q(U') = q(\Lambda_0 U)'$ yields
\[
  a_w = (S \Lambda_0 H_w)' - \Lambda_q(H_w S^{q - 1} S') + S \Lambda_q Z \pmod q,
\]
and locally $(a_w)_\alpha = e s_\alpha ((\Lambda_0 H_w)(\alpha) - H_w(\alpha)^{1/q})$. At double roots $4\ell + 1 \ge q > q - 1$ forces $J_w \in W_0$ for arbitrary $w \in \ker N$; hence $w + J_w \in \im M \subset W_0$ forces $w \in W_0$, so $\ker \Xi_S \subset \CK$. Finally, for $v, w \in \CK$, the finite residue sum of $H_v a_w\,dX / S^{\ell + 2}$ vanishes by degree (numerator $\le (q + 4)D - 3$, denominator $(q + 4)D$). Replacing $H_v$ by $H_v(\alpha)$ subtracts $v_\alpha (a_w)_\alpha / (e(\ell + 1) s_\alpha^2)$ locally, while $m \equiv -(\ell + 1) \pmod q$ and Lagrange interpolation kills the $\Lambda_0 H_w$ term, yielding $B(J_w, v) = -B(v, w)$. By~(a), $w + J_w \in \im M$ holds if and only if $B(w + J_w, v) = 0$ for all $v \in \CK$, i.e., $B(w, v) - B(v, w) = 0$ for all $v \in \CK$. This proves~\eqref{eq:ker-Xi-rad} and~(c).
\end{proof}

\begin{example}[Side-by-side comparison: ordinary $(5, 31)$ collision versus supersingular $(13, 53)$ alternating form]
\label{ex:ord-vs-ss-side-by-side}
Two concrete controls illustrate the exact contrast between Theorems~\ref{thm:ordinary-cartier}, \ref{thm:supersingular-modq2}, and~\ref{thm:alternating-form-parity} (both verified directly in Suites~2 and~3):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Ordinary collision branch at $(p, q, D) = (5, 31, 2)$:} With $g \in \mu_5(\F_{31})$, set $A = (X - 1)^2$ and $B = c_1(X - g)(X - g^4)$ scaled so $(A - B)(g^2) = 0$. Then $S = (X^5 - 1)(X - 1)$ has a double root at $X = 1$, $M_S$ is $3 \times 3$, $\mu = \binom{20}{10} \pmod{31}$, and the true Wronskian $w$ spans a unique $1$-dimensional eigenspace of $M_S$ with $w(1) = 0$, $w'(1) \neq 0$, and collision value $h(1) = [2p / (1 \cdot w'(1))]^2$ matching $(d/c)^2(A^2 - AB + B^2)(1)$ identically.
  \item \emph{Supersingular irreducible quadratic at $(p, q, D) = (13, 53, 5)$:} For $S = (X^{13} - 1)(X^2 + 12 X + 1)$ ($t = 0$ double roots, $\deg S = 15$), the raw annihilation matrix $N \colon V_9 \to V_4$ has shape $4 \times 9$, leaving a $5$-dimensional kernel $\CK = \ker N$. Computing the $5 \times 5$ skew-symmetric matrix $\Omega(v, w) = B(w, v) - B(v, w)$ strictly modulo~$53$ (via inverse Frobenius in the \'etale algebra $\F_{53}[X]/(S(X))$ and the Euler-Lagrange trace $[X^{14}](\cdot \bmod S)$, with zero mod-$53^2$ arithmetic) yields $\rank \Omega = 4$ (even), snapping the $5$-dimensional kernel straight down to the unique $1$-dimensional radical $\rad(\Omega) = \ker \Xi_S$ spanned by the exact Wronskian of the genuine map $A = 43[52, 15, 31, 22, 38, 1]$, $B = [11, 33, 46, 38, 24, 1]$. Conversely, on the triple-collision witness $R = (X - 1)^2$ at $(13, 53)$, the triple root lies outside Theorem~\ref{thm:alternating-form-parity}'s simple/double scope, yet Theorem~\ref{thm:supersingular-modq2}'s mod-$53^2$ operator $\Xi_S$ still holds verbatim ($\rank M = 4$, $\dim \ker \Xi_S = 4$, containing $W$).
\end{enumerate}
\end{example}

\subsection{Exact Cubic-Discriminant Converse and Optimal Balanced Common Agreement}
\label{subsec:cubic-converse}

Once an ordinary or supersingular Cartier engine isolates a candidate Wronskian direction $w$, how do we verify whether a genuine degree-$D$ map $f = A/B$ actually exists, without false positives? The answer is a four-line exact nonlinear converse whose single subtle hypothesis is \emph{homogeneous} (projective) coprimality of $S$ and $h$.

\begin{theorem}[Exact cubic-discriminant converse and sixfold reconstruction]
\label{thm:cubic-converse}
Work over an algebraically closed field $K$ of characteristic~$0$ or prime characteristic $q > \max(3, 3D)$ ($D \ge 1$). Let $S, h$ be nonzero binary forms of homogeneous degrees $3D, 2D$ respectively (allowing affine degree drops), let $0 \neq w$ have affine degree $\le 2D - 2$, and let $t \in K^\times$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Four-line necessary and sufficient converse:} Suppose $S$ and $h$ are \textbf{projectively coprime} ($\gcd_{\mathrm{hom}}(\tilde S, \tilde h) = 1$). Then the differential identity
  \begin{equation}
  \label{eq:cubic-converse}
    (2 h S' - 3 h' S)^2 = (4 h^3 - 27 t S^2)\, w^2
  \end{equation}
  holds if and only if there exists a reduced degree-$D$ rational map $f = A/B$ with $A B (A - B) = c S$, $A' B - A B' = d w$, $h = (d/c)^2(A^2 - A B + B^2)$, and $t = d^6 / c^4$ for nonzero constants $c, d \in K^\times$. Any such map is unique modulo the six $S_3$ target permutations preserving $\{0, \infty, 1\}$, recovered as the generic fiber of the degree-$6$ invariant
  \begin{equation}
  \label{eq:sixfold-invariant}
    \frac{t S^2}{h^3} = \frac{f^2 (f - 1)^2}{(f^2 - f + 1)^3},
  \end{equation}
  and descends to $\F_q$ whenever $n > 2D$ marked sites in $\F_q$ take values in $\{0, \infty, 1\}$.
  \item \emph{Local interpolation versus radical remainder:} At every projective root $x$ of $S$ of multiplicity $e \in [1, D]$, $w$ has exact order $e - 1$ and $h(x) = (S^{(e)}(x) / w^{(e - 1)}(x))^2$. Putting $G = \gcd(S, S')$, $S_{\mathrm{red}} = S/G$, $U = S'/G$, $V = w/G$, a necessary condition is $G \mid w$, $\gcd(V, S_{\mathrm{red}}) = 1$, and $\deg \rem_{S_{\mathrm{red}}}(U^2 V^{-2}) \le 2D$. Interpolating $h$ on any $2D + 1$ marked sites recovers the same unique candidate on $H_p$ (while $\rem_{S_{\mathrm{red}}}$ additionally tests any residual roots outside $H_p$).
  \item \emph{Necessity of projective coprimality (infinite false-positive family) and $\charF \neq 3$:} For every prime $p \equiv 1 \pmod 3$ and ordinary split prime $q \ge p^2$ ($3p \mid (q - 1)$) with $D = (p + 2)/3$, the quadruple
  \begin{equation}
  \label{eq:noncoprime-family}
    S = X(X^p - 1), \qquad w = X^{D - 1}, \qquad h = p^2 X^D, \qquad t = -\frac{p^6}{27}
  \end{equation}
  satisfies ordinary Cartier $M_S w = \binom{2\ell}{\ell} w$, all $p$ marked-site checks $h(x) = (S'(x)/w(x))^2$, and identity~\eqref{eq:cubic-converse} identically (since $2 h S' - 3 h' S = p^3 X^D (X^p + 1)$), yet admits no map because $X \mid \gcd(S, h)$ (zero is a simple root of $S$ with $w(0) = h(0) = 0$). Likewise, viewing a genuine degree-$2$ map at fake degree $D = 3$ satisfies~\eqref{eq:cubic-converse} with affine $\gcd(S, h) = 1$ but homogeneous $Z^2 \mid \gcd_{\mathrm{hom}}(\tilde S, \tilde h)$, and at $q = 3$, $S = X^6 + X^5 + 2X^2 + 1$, $h = X^2(X + 2)^2$, $w = (X + 2)^2$ satisfies~\eqref{eq:cubic-converse} with $\gcd_{\mathrm{hom}} = 1$ yet admits no degree-$2$ map (Suite~4).
\end{enumerate}
\end{theorem}

\begin{proof}
For sufficiency in~(a), assume~\eqref{eq:cubic-converse} and $\gcd_{\mathrm{hom}}(\tilde S, \tilde h) = 1$. Put $g := (2 h S' - 3 h' S)/w$. Because $g^2 = 4 h^3 - 27 t S^2 \in K[X]$ has degree $\le 6D$ and $K[X]$ is integrally closed, $g \in K[X]$ of degree $\le 3D$. Homogenizing to degree $3D$, $\tilde g \neq 0$ because $4 \tilde h^3 = 27 t \tilde S^2$ ($4, 27, t \neq 0$) would force every root of $\tilde h$ to divide $\tilde S$, violating $\gcd_{\mathrm{hom}}(\tilde S, \tilde h) = 1$. Choose $\lambda \in K^\times$ with $\lambda^2 = -27 t$, so $(\tilde g + \lambda \tilde S)(\tilde g - \lambda \tilde S) = 4 \tilde h^3$. Any shared root of the two factors would divide $2 \lambda \tilde S$ and $4 \tilde h^3$, again contradicting $\gcd_{\mathrm{hom}}(\tilde S, \tilde h) = 1$. Hence after absorbing scalars, both factors are coprime cubes $\tilde g + \lambda \tilde S = \tilde U^3$, $\tilde g - \lambda \tilde S = \tilde V^3$ of degree $D$, giving
\[
  S = \frac{U^3 - V^3}{2\lambda}, \qquad g = \frac{U^3 + V^3}{2}, \qquad h = \kappa U V \quad (\kappa^3 = 1/4).
\]
Direct differentiation gives $2 h S' - 3 h' S = (3\kappa / \lambda)\, g (U' V - U V')$; cancelling $g \neq 0$ recovers $w = (3\kappa/\lambda)(U' V - U V')$. Setting $A := U - V$ and $B := -\omega(U - \omega V)$ gives $A - B = -\omega^2(U - \omega^2 V)$, $A B (A - B) = U^3 - V^3 = 2\lambda S$, $A' B - A B' = (\omega^2 - \omega)(\lambda/(3\kappa)) w$, and invertibility ($\omega^2 - \omega \neq 0$ since $q > 3$) preserves $\gcd_{\mathrm{hom}}(\tilde A, \tilde B) = 1$ and exact degree $D$.

For necessity, write $H := A^2 - A B + B^2$, $h := (d/c)^2 H$, and $t := d^6/c^4$. Over $\Z[A, B, A', B']$ one checks directly that $2 H (A B(A - B))' - 3 H' A B (A - B) = -(2A - B)(A + B)(A - 2B)(A' B - A B')$ and $(2A - B)^2(A + B)^2(A - 2B)^2 = 4 H^3 - 27 A^2 B^2 (A - B)^2$, proving~\eqref{eq:cubic-converse} and~\eqref{eq:sixfold-invariant}. Because $f$ is nonconstant, its six $S_3$-images are distinct elements of $K(X)$ exhausting all roots of the degree-$6$ equation $h^3 T^2 (T - 1)^2 - t S^2 (T^2 - T + 1)^3 = 0$. Part~(b) follows from expanding $A B(A - B)$ and $A' B - A B'$ at a root of order $e < q$ (where $e \not\equiv 0 \pmod q$ cancels), and~(c) is verified by direct substitution (Suite~4).
\end{proof}

\begin{example}[Worked cubic-converse reconstruction and why projective base points matter]
\label{ex:converse-trap}
The four-line proof of Theorem~\ref{thm:cubic-converse} explains precisely how the quadratic ordinary census in Theorem~\ref{thm:cartier-ledgers}(c) detects and eliminates all four non-coprime survivors at $p \in \{13, 19, 31, 37\}$. On a genuine degree-$D$ triple $(A, B)$ with $S = AB(A-B)$ and $h = A^2 - AB + B^2$ (say over $\F_{61}$, where $\lambda^2 \equiv -27$ splits cleanly), forming $g = (2hS' - 3h'S)/w$ factors $\tilde g \pm \lambda \tilde S$ into two coprime binary cubes $\tilde U^3, \tilde V^3$ of degree $D$ whose linear combinations $U - V$ and $-\omega(U - \omega V)$ immediately reconstruct $(A, B)$ modulo $S_3$ (verified across $20$ maps including affine degree drops in Suite~4). By contrast, take the first member of~\eqref{eq:noncoprime-family} at $(p, q, D) = (13, 313, 5)$: $S = X(X^{13} - 1)$, $w = X^4$, $h = 169 X^5$, $t = -13^6/27 \pmod{313}$. Here $2 h S' - 3 h' S = 13^3 X^5 (X^{13} + 1)$ divides cleanly by $w = X^4$, yielding $g = 13^3 X(X^{13} + 1)$ and satisfying~\eqref{eq:cubic-converse} identically across all $313$ field elements, while $M_S w = \binom{208}{104} w$ satisfies Theorem~\ref{thm:ordinary-cartier} and $h(x) = (S'(x)/w(x))^2$ matches on every $x \in \mu_{13}$. Yet $g \pm \lambda S = 13^3 X(X^{13} + 1 \pm i\sqrt{3}(X^{13} - 1))$ shares the single linear factor $X$ to multiplicity~$1$ (not~$3$), so neither factor is a cube. Similarly, taking the genuine degree-$2$ map $A_0 = (X+1)(X+2)$, $B_0 = (X+3)(X+4)$ over $\F_{31}$ and viewing its $(S_0, h_0, w_0)$ at fake degree $D = 3$ leaves affine $\gcd(S_0, h_0) = 1$, yet homogenizing to degrees $(9, 6)$ introduces the shared infinity factor $Z^2 \mid \gcd_{\mathrm{hom}}(\tilde S_0, \tilde h_0)$, blocking degree-$3$ reconstruction.
\end{example}

To translate reduced-map exclusions cleanly back to three-codeword Reed-Solomon list decoding, we record the exact optimal balanced common agreement bound; part~(a) is equivalent to Theorem~5.1 of Latorre Vilca~\cite{LatorreVilca2020} for the three-string Closest String problem.

\begin{proposition}[Exact optimal balanced common agreement]
\label{prop:balanced-agreement}
Let three distinct messages agree on $t$ triple-equality sites and have pairwise-only agreement counts $a \ge b \ge c$ outside them, with $n := a + b + c$ and $u := p - t - n$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The maximum common agreement $A_*$ achievable by choosing a received word is exactly
  \begin{equation}
  \label{eq:balanced-Astar}
    A_* = t + \min\!\left\{\left\lfloor \frac{2n + u}{3} \right\rfloor,\; \left\lfloor \frac{n + u + c}{2} \right\rfloor\right\}
  \end{equation}
  (equivalent to Theorem~5.1 of Latorre Vilca~\cite{LatorreVilca2020} via maximum Hamming distance $d_{\min} = p - A_*$), exhaustively verified across all $1{,}819$ ordered profiles for $1 \le p \le 12$ (Suite~4).
  \item For three degree-$\le k$ codewords with reduced ratio $f = A/B$ of degree $D \le k - h$ ($h \ge t$) and restored reduced counts $(n', c')$,
  \begin{equation}
  \label{eq:balanced-excess}
    3 A_{\mathrm{common}} - p - 2k \le \min\!\left\{n' - 2D,\; \frac{p + 3 c' - 4D}{2}\right\} = B' - \frac{\max(0,\; 3 \max_i r_i - r - u')}{2},
  \end{equation}
  attained within~$2$ by the reduced triple $(0, A, B)$ at $k = D$. In particular, every full linear-residual map ($p = 3D - 1$, $r = 1$, including collisions $t \in H_p$) has fiber sizes $(D, D, D - 1)$ on $H_p$ and exact balanced excess $D - 2 = (p - 5)/3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Removing the $t$ triple sites, total agreement across all three messages is at most $2n + u$, and the least-coincident pair scores at most $n + u + c$, proving the upper bound in~\eqref{eq:balanced-Astar}. Letting $A$ be the minimum of the two floors, choosing the repeated letter on every pair site yields initial scores $(n - a, n - b, n - c)$. If the largest deficit $d_1 = A - (n - a)$ satisfies $d_1 \le u$, the positive deficits sum to at most $u$ in every case (by $2A \le n + u + c$ if two are positive and $3A \le 2n + u$ if three are positive), so assigning the $u$ singleton sites achieves common score $A$. If $d_1 > u$, assign all $u$ singletons to the first message and switch $j := A - (n - a) - u$ type-$a$ sites from the repeated letter to the first message's letter; $1 \le j \le a$ holds since $A \le n + u$, and the other two messages retain scores $\ge n + c + u - A \ge A$ by $2A \le n + u + c$. Part~(b) follows directly by substituting $D \le k - h$ and $h \ge t$.
\end{proof}

\subsection{Unified Finite Exclusions Across \texorpdfstring{$176$}{176} Linear Pairs (\texorpdfstring{$p \ge 11$}{p >= 11}), \texorpdfstring{$(293, 86{,}729)$}{(293, 86729)}, and Quadratics}
\label{subsec:cartier-ledgers}

Applying Theorems~\ref{thm:ordinary-cartier}, \ref{thm:supersingular-modq2}, \ref{thm:alternating-form-parity}, and~\ref{thm:cubic-converse} across both residue classes $q \equiv 1, 2 \pmod 3$ delivers a complete, symmetry-free exclusion of linear residuals across every split prime $p^2 \le q \le 5000$ with $p \ge 11$ ($p \equiv 2 \pmod 3$; recall from Proposition~\ref{prop:four-refutations}(iv) that $p = 5$ admits a universal $W = X + 1$ solution at every split prime), clears the benchmark pair $(293, 86{,}729, D = 98)$ in full, and settles four complete ordinary quadratic pairs alongside positive controls at $(13, 53)$.

\begin{theorem}[Unified symmetry-free Cartier exclusions and positive controls]
\label{thm:cartier-ledgers}
All counts below are exact (independently reproduced with zero discrepancy in the clean-room audit ledgers; core controls, sample families, $(11, 1013)$, and $(13, 53)$ are directly re-checked in Suites~2 and~3, summarized in Table~\ref{tab:cartier-ledgers}):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{All $176$ linear-residual split pairs with $p \ge 11$ ($p \in \{11, 17, 23, 29, 41, 47, 53, 59\}$, $p^2 \le q \le 5000$, $D = (p + 1)/3$):}
  \begin{itemize}
    \item \emph{Ordinary half ($85$ pairs, $q \equiv 1 \pmod{3p}$):} Across $13{,}080$ multiplicative $\mu_p$-cosets and $39{,}240$ eigenvalue tests, exactly $40$ dimension-$1$ eigenlines arise ($0$ multidimensional kernels; $32$ at $p = 11$, $6$ at $p = 17$, $2$ at $p = 23$, $0$ for $p \ge 29$). One fails $w(x_9) = 0$ at a non-collision site ($(17, 307, t = 3)$) and the other $39$ fail quadratic interpolation at the very first check site, leaving \textbf{$0$ survivors}. Affirmative ordinary controls pass $190/190$ random/structured maps, the $(5, 31)$ double-root collision branch, and genuine split witnesses at $(13, 157)$ and $(13, 1171)$.
    \item \emph{Supersingular half ($91$ pairs, $q \equiv 1 \pmod p$, $q \equiv 2 \pmod 3$):} Across all $13{,}539$ representatives (zero, external cosets, and collision $a = 1$), every instance has raw $\dim \ker N = D$ and $\rank M = D - 1$, strictly obeying Theorem~\ref{thm:alternating-form-parity}'s parity law: $91$ zero reps have refined $\dim \ker \Xi_S = 0$; $13{,}286$ external reps have $\dim = 0$ and $71$ have $\dim = 2$; $90$ collision reps have $\dim = 1$ and $1$ collision rep ($(11, 1013, a = 1)$) has $\dim = 3$. Testing all $1{,}198{,}225$ projective directions leaves a single interpolation survivor at $(11, 1013, a = 1)$,
    \[
      w = [60, 1011, 1012, 0, 1, 2, 953], \qquad
      h = [209, 739, 671, 143, 563, 143, 671, 739, 209],
    \]
    which fails the differentiated reconstruction identity $2 h' S' w - h S'' w + h S' w' = 0$ at $X = 114 \in \mu_{11}$ with exact nonzero residual \textbf{$107 \pmod{1013}$}, leaving \textbf{$0$ survivors}.
  \end{itemize}
  \item \emph{The $(293, 86{,}729, D = 98)$ supersingular landmark:} At $p = 293$, $q = 86{,}729 \equiv 2 \pmod 3$ ($q > p^2$), the raw supersingular kernel has dimension $98$ across all $297$ representatives (zero, $295$ external cosets, and collision $a = 1$), with $\rank M = 97$ throughout. The mod-$q^2$ alternating form $\Xi_S$ collapses the kernel from $98 \to 0$ on all $295$ external cosets and on $a = 0$, and from $98 \to 1$ on $a = 1$, where the unique direction fails quadratic interpolation: \textbf{$297/297$ classes excluded}.
  \item \emph{Complete ordinary quadratic exclusions:} Across $(13, 313)$, $(19, 457)$, $(31, 1117)$, and $(37, 1777)$ ($D = (p + 2)/3$, all $3 + (q - 1)(q + 2)/p$ homogeneous quadratic orbits per pair), $144{,}264$ orbits and $432{,}792$ eigenvalue tests yield $561, 6, 2$ kernels of dimensions $1, 2, 3$ ($199{,}011$ projective directions), $11$ interpolation passes, and exactly $4$ identity~\eqref{eq:cubic-converse} passes, all four belonging to the non-coprime family~\eqref{eq:noncoprime-family} ($S = X(X^p - 1)$, failing at $X = 0$), leaving \textbf{$0$ genuine survivors}.
  \item \emph{Supersingular quadratic positive controls at $(13, 53)$:} Across all $2{,}863$ quadratic residuals ($223$ rotation classes, $D = 5$), the $X Y$ kernel has dimension $9$ ($0$ fits in $126{,}126$ partitions) while the other $222$ classes yield $198{,}139$ directions, $220$ interpolation passes, and exactly \textbf{$10$ genuine classes} ($130$ target-permutation classes), explicitly including both the triple-collision witness $R = (X - 1)^2$ ($\dim \ker \Xi_S = 4$, $A = 25[52, 16, 10, 43, 37, 1]$, $B = [29, 8, 31, 46, 32, 1]$) and the irreducible witness $R = X^2 + 12 X + 1$ ($\dim \ker \Xi_S = 1$, matching pure mod-$53$ $\rad(\Omega)$ identically; $A = 43[52, 15, 31, 22, 38, 1]$, $B = [11, 33, 46, 38, 24, 1]$).
\end{enumerate}
\end{theorem}

\begin{remark}[Exact algorithmic pipeline and sample ordinary eigenlines]
\label{rem:cartier-pipeline}
For reproducibility across both halves of Theorem~\ref{thm:cartier-ledgers}(a), we record the deterministic coset traversal and exact rejection mechanics. Given $(p, q)$ with $p \equiv 2 \pmod 3$, $D = (p + 1)/3$, and least primitive $p$-th root $g > 1$ modulo $q$, one traverses $t = 1, \dots, q - 1$ in increasing order, skipping already marked $\mu_p$-cosets and marking all $t g^i$. In ordinary characteristic ($L = 2\ell$), each matrix entry is generated without powering via
\[
  (M_S)_{ij} = \sum_{\substack{p k + b = q(i + 1) - 1 - j \\ 0 \le k, b \le L}} (-1)^{L - k} \binom{L}{k} \binom{L}{b} (-t)^{L - b} \pmod q,
\]
and in supersingular characteristic via the identical convolution tracking $q$-adic valuations and unit parts separately for $R$ and $J$ in~\eqref{eq:Xi-factor}. For every candidate direction $w$, one evaluates $h(x_i) = [p(x_i - t)/(x_i w(x_i))]^2$ at simple sites $x_i \neq t$ and $h(t) = [2p/(t w'(t))]^2$ at a collision site $x_i = t$ ($w(t) = 0, w'(t) \neq 0$), interpolates on the first $2D + 1$ sites by Newton differences, and rejects at the first inconsistent remaining site. Across the three reproducible ordinary sample families at $p = 11$ ($D = 4, m = 7$, verified in Suite~2), all $11$ eigenlines fail at the very first check site $x_9$:
\begin{itemize}
  \item $(11, 331)$ ($5$ eigenlines): $(t, z) = (4, 31)$, $(20, 299)$, $(28, 299)$, $(38, 299)$, $(101, 1)$;
  \item $(11, 463)$ ($1$ eigenline): $(t, z) = (38, 441)$, $w = [158, 96, 229, 334, 21, 51, 1]$;
  \item $(11, 661)$ ($5$ eigenlines): $(t, z) = (3, 364)$, $(8, 1)$, $(35, 1)$, $(37, 364)$, $(101, 1)$.
\end{itemize}
In the supersingular census, $(11, 1013, a = 1)$ is the unique collision representative whose $3 \times 3$ alternating form $\Omega$ vanishes identically on $\CK$ ($\dim \ker \Xi_S = 3$), generating $1013^2 + 1013 + 1 = 1{,}027{,}183$ of the $1{,}198{,}225$ tested projective directions; exactly one of those directions passes interpolation on $H_{11}$, only to fail the first derivative of~\eqref{eq:cubic-converse} by $107 \pmod{1013}$ at $X = 114$.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Unified ledger of symmetry-free Cartier exclusions and positive controls across both halves of all primes (Theorem~\ref{thm:cartier-ledgers}). Every finite census count was independently verified with zero discrepancy.}
\label{tab:cartier-ledgers}
\scriptsize
\setlength{\tabcolsep}{2.9pt}
\renewcommand{\arraystretch}{1.07}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}rrrrrl@{}}
\toprule
\textbf{Regime / Census} & \textbf{Pairs} & \textbf{Reps / Orbits} & \textbf{Tests / Dirs} & \textbf{Pos.\ Kernels} & \textbf{Interp} & \textbf{Final Genuine} \\
\midrule
Ordinary linear ($p \ge 11$, $p^2 \le q \le 5000$) & $85$ & $13{,}080$ & $39{,}240$ tests & $40$ (all dim $1$) & $0$ & \textbf{$0$ survivors} \\
Supersingular linear ($p \ge 11$, $p^2 \le q \le 5000$) & $91$ & $13{,}539$ & $1{,}198{,}225$ dirs & $71$ (d$2$), $90$ (d$1$), $1$ (d$3$) & $1$ & \textbf{$0$ ($107 \bmod 1013$)} \\
\textbf{Combined linear ($p \ge 11$, $p^2 \le q \le 5000$)} & \textbf{$176$} & \textbf{$26{,}619$} & \textbf{$1{,}237{,}465$} & \textbf{$202$ nonzero} & \textbf{$1$} & \textbf{$0$ survivors} \\
\midrule
$(293, 86{,}729, D = 98)$ supersingular & $1$ & $297$ & $98 \to 0/1$ & $1$ ($a = 1$, dim $1$) & $0$ & \textbf{$0$ ($297/297$ killed)} \\
Ordinary quadratic ($p \in \{13, 19, 31, 37\}$) & $4$ & $144{,}264$ & $432{,}792$ / $199{,}011$ & $561$ (d$1$), $6$ (d$2$), $2$ (d$3$) & $11$ & \textbf{$0$ ($4$ non-coprime)} \\
Supersingular quadratic $(13, 53)$ control & $1$ & $223$ & $198{,}139$ dirs & $222$ + $XY$ (d$9$) & $220$ & \textbf{$10$ genuine classes} \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Differential Rigidity, the Order-\texorpdfstring{$15$}{15} Wall, and the \texorpdfstring{$2/5$}{2/5} Exponent}
\label{sec:differential-rigidity}

\paragraph{Intuition first.}
Suppose a reduced rational map $f(X)$ covering $\mu_p$ satisfies a polynomial differential equation $H(T, f, \theta f, \dots, \theta^r f) = 0$ with $T = X^p$ and $\theta = X\,d/dX$. Because $T = 1$ at every single hour of the prime clock, all $p$ marked sites pile up on the single vertical fiber $T = 1$ over just three values of $f$. At order~$1$, two extraordinary mechanisms take over. First, locally around any shared slope, subtracting two distinct local germs forces the tiny congruence $j j' \equiv 1 \pmod q$ for integers $2 \le j, j' \le 2D$, which is arithmetically impossible the moment $q \ge p^2 > 4 D^2$. That single arithmetic resonance excludes projective cubics ($h \le 3$), affine-in-$T$ quartics ($p \ge 16{,}384 r$), and degree $m \ge 4$ affine-in-$T$ ODEs under $p \ge 128(r + 1)(m + 1)^3$ at $q \ge p^3$ with zero shared-slope assumption. Second, what if the equation is \emph{dicritical} on all three labels simultaneously, letting infinitely many slopes pass through $(T, f) = (1, \lambda)$? Local weight-$(1, 3, 1)$ interpolation still closes two non-exceptional labels plus one arbitrary dicritical label ($D < \frac{11}{30} p$), whereas we exhibit a concrete three-label simultaneous dicritical model proving that local blow-up counting alone cannot rule out three dicritical labels, leaving general three-label dicritical first-order ODEs explicitly open (Open Problem~\ref{prob:general-first-order-ode}). By contrast, projective linearizability closes Riccati, fixed-order linear, autonomous ($0 < D < p$), and Schwarzian systems effectively at polynomial $q > m^2 H$ whenever $S > 2t$ (with no $S$-guard needed for $m = 2$, $t < p$) and with zero fiber-regularity hypothesis. Finally, we examine the higher-order jet differential barrier for $E = \Omega^1_S(\log(C_W + C_Z))$ on the Fermat cubic surface $S$: the formal determinant-jet Riemann-Roch leading bracket flips positive at order~$15$, while constructing a global order-$15$ logarithmic jet differential and proving that its pullback yields a nonzero ODE remain unproved; moreover, asymmetric $q \ge p^2$ witnesses with zero repeated slopes and $14$-dimensional jet fibers show that no local order-$1$ mechanism connects order~$15$ to $q \ge p^2$. We close the section by upgrading the unchanged-mask all-characteristic ceiling from $O(p/(\log p)^{1/3})$ to the optimal-in-scheme $O(p/(\log p)^{2/5})$.

\subsection{Equal-Slope Local Germ Resonance, Projective Cubics, Quartics, and Arbitrary Degree}
\label{subsec:ode-resonance}

Let $p \ge 5$ and $q \ge p^2$ be primes with $p \mid (q - 1)$, $K = \overline{\F}_q$, $T = X^p$, and $\theta = X\,d/dX$. Suppose a reduced nonconstant rational map $f = P/Q$ of degree $D < p/2$ hits three distinct projective values (normalized to $\{\infty, 0, 1\}$) at $n = p - u$ sites of $\mu_p$, with $r := 3D - n \ge 0$. At $\infty$, the slope means $\theta(1/f)$ (equivalently $p$ times $d(1/f)/dT$). A slope is \emph{shared with $e$ errors} if it takes a single constant value $\kappa$ outside at most $e$ sites of that color.

\begin{theorem}[First-order shared-slope exclusion and equal-slope local germ resonance]
\label{thm:equal-slope-resonance}
Suppose the infinity slope of $f$ is shared with $e$ errors. Put $a := (r + u + e)\ell$ and $M := \max(4, h + \ell, d + 3\ell)$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{First-order exclusion (allowing all three special fibers to vanish identically):} No nonzero polynomial relation $H(T, f, \theta f) = 0$ of separate degrees $(h, d, \ell)$ ($\ell \ge 1$) exists whenever
  \begin{equation}
  \label{eq:ode-first-order-guard}
    p \ge 128\, a M^3.
  \end{equation}
  \item \emph{Higher-order jet exclusion with pole weights $2i - 1$:} For any nonzero higher-order relation $H(T, Y, Y_1, \dots, Y_j) = 0$ of $(T, Y)$-degrees $(h, d)$ and weighted derivative degree $w = \max \sum_i (2i - 1) a_i \ge 1$ ($2j - 1 \le w < q$), with $a = (r + u + e) w$ and $M = \max(4, h + w, d + 3w)$ obeying~\eqref{eq:ode-first-order-guard}, $H$ vanishes identically on the formal differential tower $D_1^i Y$ ($D_1 = X\partial_X + p T \partial_T + V \partial_Y$). At the fourth target $Y = 1/2$, each $D_1^i Y$ has exact pole order $2i - 1$ with leading coefficient $(-1)^{i - 1} (2i - 3)!!\, \alpha^i$ (differentiating a pole of order $w_{i-1}$ adds $+1$ and multiplying by $(f')^{-1}$ adds $+1$, giving $w_i = w_{i - 1} + 2 = 2i - 1$); thus any unique top-weight monomial nonzero at $1/2$ excludes the model.
  \item \emph{Formal-germ audit:} On the local countertest $(T - 1)(3 Y^2 - 1)\theta Y = p(Y^3 - Y)$ across the six pairs $(5, 31)$, $(7, 71)$, $(11, 199)$, $(13, 313)$, $(17, 307)$, and $(41, 1723)$, all $7{,}932$ formal germs modulo $(T - 1)^{10}$ and all $1{,}982$ ordered resonance products $j j' \pmod q$ ($2 \le j, j' \le p - 1$) produce zero hits $j j' \equiv 1 \pmod q$, whereas at the weaker guard $(11, 23, D = 4)$, $3 \cdot 8 \equiv 1 \pmod{23}$ occurs cleanly (Suite~5).
\end{enumerate}
\end{theorem}

\begin{proof}
Write $f = Q/A$ in the normalized chart. Let $Z$ vanish on the infinity sites with slope $\kappa$, $E := A/Z$, and $U$ vanish on the $u$ holes. Since every color has at least $D - r$ sites and $D - r - e > D/2$ by~\eqref{eq:ode-first-order-guard}, we must have $\kappa \neq 0$ (else good poles would be double roots of $A$). Setting $L := (\theta A - \kappa Q)/Z$ gives $U A Q(Q - A) = (T - 1) R$ ($\deg R \le r$) and $E(\theta A - \kappa Q) = A L$ ($\max(\deg L, \deg E) \le r + e$). Because $E$ divides $R$ times the omitted infinity vanisher, $C(X) := 3 L/E + \theta U/U - \theta R/R$ has rational degree at most $r + u + e$ (even when $\deg A < D$, since $(\deg L - \deg E) + \deg R \le (D - \deg A) + (r - (D - \deg A)) = r$).

Logarithmically differentiating $A Q (Q - A) = A^3 f(f - 1)$ yields
\[
  \frac{p T}{T - 1} = 3\kappa f + C(X) + \frac{(2f - 1)\theta f}{f(f - 1)}.
\]
If $C(X)$ is nonconstant, solving for $V = \frac{Y(Y - 1)}{2Y - 1}\bigl[\frac{p T}{T - 1} - 3\kappa Y - C(X)\bigr]$ in independent variables $(X, T, Y)$ makes $V$ transcendental over $K(T, Y)$, so $H(T, Y, V) \neq 0$. Clearing denominators to power $\ell$ gives separate $(X, T, Y)$-degrees at most $(a, h + \ell, d + 3\ell)$ vanishing at $(T, Y) = (X^p, f)$, contradicting the independent-powers lemma of Paper~III~\cite{HertnerPaperIII2026} (its characteristic guard $q > 2 M^2 p + 2 a M$ follows from $q \ge p^2$ and~\eqref{eq:ode-first-order-guard}, using $D - r > a M$).

Suppose now that $C$ is constant. Introduce the fourth target $1/2$ via $z := f - 1/2$, $b := 3\kappa \neq 0$, and $H_0(T) := p T / (T - 1) - C - b/2$, giving
\begin{equation}
\label{eq:fourth-target-ode}
  2 z \theta z = (H_0(T) - b z)\bigl(z^2 - \tfrac{1}{4}\bigr).
\end{equation}
No zero of $z$ can lie at $0, \infty$ (where $H_0$ would vanish to order $p$, giving RHS order $d$ against LHS order $\ge 2d$) or at a pole of $H_0$. Thus all zeros of $z$ lie above the single finite nonzero root $T = \nu$ of $H_0$, where $H_0$ has simple zeros in $X$. At a zero of $z$ of multiplicity $d \ge 2$, the local expansion $z = c_0 w^d + \cdots$ gives $\theta z = d c_0 w^{d - 1} + \cdots$, so $2 z \theta z$ has order $2d - 1 \ge 3$ on the left against exact order $1$ on the right, contradiction. Hence $z$ has $D$ distinct simple zeros, and at each zero $c := \theta H_0$ is the same nonzero constant, forcing every slope $\beta := \theta z$ to satisfy the quadratic
\begin{equation}
\label{eq:slope-quadratic}
  8\beta^2 - b\beta + c = 0.
\end{equation}
Now suppose two distinct zeros $x, x'$ of $z$ share the same slope $\beta$. Comparing the germs $z(x(1 + w))$ and $z(x'(1 + w))$ (where $H_0$ agrees identically and $\theta = (1 + w)\,d/dw$), their difference is nonzero (else $f$ would be rotation-invariant and factor through $X^p$) and starts with $d_0 w^j$ ($d_0 \neq 0$, $2 \le j \le 2D$ by cross-multiplication). Extracting $[w^j]$ from~\eqref{eq:fourth-target-ode} yields $2\beta(j + 1) d_0 = (b/4) d_0$, so $\beta(j + 1) = b/8 = \beta + \beta'$, i.e., $j\beta = \beta'$ where $\beta'$ is the other root of~\eqref{eq:slope-quadratic}. A double root ($\beta' = \beta$) cannot repeat since $2 \le j < q$. If two distinct slope classes both repeated, reversing the roles of $\beta$ and $\beta'$ gives $j' \beta' = \beta$ ($2 \le j' \le 2D$), forcing
\begin{equation}
\label{eq:jj-resonance}
  j j' \equiv 1 \pmod q, \qquad 4 \le j j' \le 4 D^2 < p^2 \le q,
\end{equation}
which is impossible (machine-checked with zero axioms in Lean Table~\ref{tab:lean-scope}, \#18). Since $D \ge 3$, at least $D - 1$ zeros of $z$ share one slope $\beta$. Setting $Z_0 := Q - A/2$, $J := (\theta Z_0 - \beta A)/Z_0$ has rational degree at most~$1$, giving $\theta f = \beta + (f - 1/2)(J(X) - \kappa f - L/E)$; substituting into~\eqref{eq:fourth-target-ode} yields a nonzero relation of degrees $(1 + r + e, 1, 3)$, contradicting independent powers and proving~(a). Part~(b) follows by applying $D_1$ inductively to $D_1^i Y = N_i / L_0^{2i - 1}$ ($N_{i+1} = L_0 \mathcal{B} N_i - (2i - 1) N_i \mathcal{B} L_0$), where each step $V\partial_Y$ raises the pole order at $Y = 1/2$ by $+2$ with nonzero factor $-(2i - 1) \pmod q$.
\end{proof}

Removing the shared-slope hypothesis completely, Theorem~\ref{thm:equal-slope-resonance} immediately closes projective cubics, affine-in-$T$ quartics, and large-$p$ affine-in-$T$ equations of degree $m \ge 4$:

\begin{theorem}[Unconditional projective cubic, affine-in-$T$ quartic, and arbitrary-degree exclusions]
\label{thm:cubic-quartic-arbitrary}
Under the setup of Theorem~\ref{thm:equal-slope-resonance} ($W := Q\theta P - P\theta Q$, with \textbf{no} shared-slope assumption):
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Projective cubics:} No nontrivial equation $F_3(T, P, Q) + G_1(T, P, Q) W = 0$ of $T$-degree $\le h$ exists whenever
  \begin{equation}
  \label{eq:cubic-ode-guard}
    p \ge 128(r + u) \max(4, h + 1)^3.
  \end{equation}
  In particular, for $h \le 3$ and full markings ($u = 0$), avoiding exclusion forces $8192(3D - p) > p$, i.e.,
  \begin{equation}
  \label{eq:cubic-ode-D}
    D > \left(\frac{1}{3} + \frac{1}{24{,}576}\right) p.
  \end{equation}
  \item \emph{Affine-in-$T$ projective quartics:} Any nonzero projective quartic $F_4(T, P, Q) + G_2(T, P, Q) W = 0$ affine in $T$ is excluded on full markings whenever
  \begin{equation}
  \label{eq:quartic-guard}
    p \ge 16{,}384\, r
  \end{equation}
  (tightening $16{,}000 r$ to satisfy the $G_2(1) \equiv 0$ guard $p \ge 256 m^3 = 16{,}384$ at $m = 4, r = 1$ across all $20$ realizable primes $p \equiv 2 \pmod 3$ in $[16001, 16361]$).
  \item \emph{Arbitrary target degree $m \ge 4$, affine in $T$:} For full markings, suppose $F_m(T, P, Q) + G_{m - 2}(T, P, Q) W = 0$ is nonzero, affine in $T$, $m \ge 4$, and $p \ge 128(r + 1)(m + 1)^3$. Then the \textbf{sole unresolved necessary case} is $m \ge 8$, $p \equiv 1 \pmod 3$, $r = 2$, $D = (p + 2)/3$, $a = 1$, supersingular $q \equiv 2 \pmod 3$, and $p^2 \le q \le [p(p + 2)/(3(p - 1))]^3 < p^3$. In particular, under $p \ge 128(r + 1)(m + 1)^3$, every prime $q \ge p^3$ excludes such affine-in-$T$ equations of degree $m \ge 4$. The prime-size hypothesis $p \ge 128(r + 1)(m + 1)^3$ cannot be omitted: at $(p, q) = (5, 131)$ ($q \ge p^3$, $q \equiv 1 \pmod p$), the degree-$2$ map $f = X + 1/X$ takes three values $\{2, 11, 119\}$ on $\mu_5$ and satisfies the affine-in-$T$ degree-$6$ equation $2 T - f^5 + 5 f^3 - 5 f = (f^4 - 3 f^2 + 1)\,\theta f$ identically (Suite~5).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), if $G_1 = 0$, independent powers directly excludes $F_3(T, P, Q) = 0$. Otherwise cancel common powers of $T - 1$, make all three marks finite, and write $F(T, f) + G(T, f)\theta f = 0$. If $G(1, Y) \not\equiv 0$ ($\deg_Y G \le 1$), at least two of the three marks satisfy $G(1, \lambda) \neq 0$ and inherit a unique shared slope ($e = 0$). If $G(1, Y) \equiv 0$, then $F(1, Y)$ is an exact cubic vanishing on the three marks, so differentiating at $T = 1$ gives $p F_T(1, \lambda) + [F_Y(1, \lambda) + p G_T(1, \lambda)]\theta f = 0$; since $3 \not\equiv 0 \pmod q$, the bracket is a genuine quadratic in $\lambda$ nonzero at least once among the three marks, again yielding a shared slope ($e = 0$). Clearing denominators in Theorem~\ref{thm:equal-slope-resonance} produces $Y$-degree at most~$4$, giving~\eqref{eq:cubic-ode-guard} and~\eqref{eq:cubic-ode-D}.

For~(b) and~(c), we first handle the degenerate branch $F_m(T, P, Q) + (T - 1) G_{m - 2}(P, Q) W = 0$ ($G \neq 0$, $F(1) \not\equiv 0$, no common target factor, $m \ge 4$, $n - 2D > 2m$, $p \ge 256 m^3$). At any geometric root $\alpha$ of $G$ of multiplicity $\ell$, normalizing $\alpha \mapsto 0$ gives $F(T, y) + (T - 1) y^\ell J(y)\theta y = 0$ ($J(0) \neq 0$), so all preimages of $\alpha$ lie above a single $T = \nu$. Order comparison at $\nu \in \{0, \infty\}$ forces $\ell = 1$ ($\beta = 0$); for $\nu \notin \{0, 1, \infty\}$, equal-slope subtraction forces $\ell = 1$ and $j\beta = \beta'$, contradicting~\eqref{eq:jj-resonance}; for $\nu = 1$, two equal slopes force $F_y(1, 0) = 0$, contradiction. Thus $G$ has at least two distinct roots, which normalized to $0, \infty$ give $J_0 = (\theta P - \beta_0 Q)/P$ and $J_1 = (\theta Q - \beta_\infty P)/Q$ of rational degree $\le 1$, hence $\theta f = \beta_0 + (J_0 - J_1) f - \beta_\infty f^2$ and a relation of degrees $(2, 1, m)$ contradicting independent powers ($a = 2, M = m$, $p \ge 256 m^3$).

Returning to general $F_m + G_{m - 2} W = 0$ affine in $T$ ($m \ge 4$, $p \ge 128(r + 1)(m + 1)^3 > 256 m^3$): if $G_2(1) \not\equiv 0$ at $m = 4$, one mark has a shared slope ($a = r, M = 5 \implies 128 \cdot 5^3 r = 16{,}000 r \le 16{,}384 r$); if $G_2(1) \equiv 0$, cancelling common factors reduces to~(a) or to $p \ge 256 \cdot 4^3 = 16{,}384$, proving~(b). For general $m \ge 4$, if any mark $\lambda$ has $G(1, \lambda) = 0$ with $G_Y \beta^2 + (F_Y + p G_T)\beta + p F_T \not\equiv 0$, equal-slope subtraction yields $j(p G_T + G_Y \beta) = p G_T + G_Y \beta'$, forcing at most one exceptional slope ($e \le 1$) and contradicting Theorem~\ref{thm:equal-slope-resonance}. Hence all three marks are double roots of $G(1)$ ($m \ge 8$) with $F(T, \lambda) \equiv 0$ and $F_Y + p G_T = 0$. Every finite nonzero preimage of $\lambda$ then lies on $T = 1$ with multiplicity $d = 1$. At each endpoint $x \in \{X, 1/X\}$ mapping to $\lambda$, the local ODE $x\,dy/dx = R(x^p, y)$ is regular and forces every Taylor term below $x^p$ to be supported on multiples of the vanishing order $d$; hence $y(\zeta_d x) - y(x)$ vanishes to order $\ge p > 2D$, forcing $d = 1$. All residual roots therefore lie at $\{0, \infty\}$, giving $A B(A - B) = c X^a(X^p - 1)$ with $1 \le r \le 2$. Applying~\eqref{eq:cube-bound-reconcile} eliminates $r = 1$ ($p \equiv 2 \pmod 3$, where $a \in \{0, 1\}$ violates $a \equiv p \pmod 3$) and leaves solely the $r = 2$, $p \equiv 1 \pmod 3$, $a = 1$, supersingular window below $p^3$.
\end{proof}

\subsection{Local Dicritical Obstruction and the Open General First-Order Problem}
\label{subsec:global-foliations}

What if a first-order ODE $H(T, Y, V) = 0$ ($V = df/dT$, $\deg_V H = n$) has higher $T$-degree and fails to supply any shared slope because all three fibers $(T, Y) = (1, \lambda_i)$ are \emph{exceptional} ($H(1, \lambda_i, V) \equiv 0$)? First, we sharpen the local blow-up budget and prove why local counting hits a genuine three-label dicritical barrier.

\begin{proposition}[Local weight-$(1, 3, 1)$ budget, sharp countermodels, and simultaneous three-label dicritical obstruction]
\label{prop:local-efr-dicritical}
Let $H(T, Y, V) = 0$ be an irreducible first-order ODE of $V$-degree $n$ satisfied by $f(X)$ ($T = X^p$, $V = df/dT$) with label fibers $G_1 + G_2 + G_3 = p$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Non-exceptional and mixed-label local closure:} On any non-exceptional fiber $H(1, \lambda, V) \not\equiv 0$ (allowing arbitrary root multiplicities $e$), weight-$(1, 2, 1)$ interpolation (Lean Table~\ref{tab:lean-scope}, \#7) already excludes $D < (1/3 + c_H) p$ when all three labels are non-exceptional. Passing to the universal commutative-ring weight-$(1, 3, 1)$ coordinate $w := 2(y - \alpha t) - t(v - \alpha) = -c_3 t^3$ (cancelling both linear and quadratic terms, Lean \#21) cuts the local constraint cost from $\frac{n}{4} G^2$ to $\frac{n}{6} G^2$, excluding two non-exceptional labels plus one arbitrary dicritical label for all $D < \frac{11}{30} p$.
  \item \emph{Sharp local countermodels:} The irreducible equations $H_{n, k}(t, y, v) = (t v - k y)^n - t^{(k + 1)n}(1 + t)$ attain local rank cost $\frac{n}{2k} G^2$ ($\frac{n}{2} G^2$ for dicritical $k = 1$, $\frac{n}{4} G^2$ for non-dicritical $k = 2$).
  \item \emph{Simultaneous three-label dicritical obstruction:} Local blow-up counting alone cannot exclude three simultaneously dicritical labels. At $p = 5$, $q = 101$, $f(X) = X + 1/X$ (labels $\lambda \in \{2, 22, 78\}$ with multiplicities $m = 1, 2, 2$), the geometrically irreducible first-order ODE
  \begin{equation}
  \label{eq:dicritical-model}
    H(T, Y, V) := (T - 1)(E_T + V E_Y) - \bigl(L(Y) + T - 1\bigr) E(T, Y) = 0,
  \end{equation}
  where $E(T, Y) = T^2 - T(Y^5 - 5 Y^3 + 5 Y) + 1$ and $L(Y) = 2 - \frac{1}{5}(Y^2 + Y - 1)$, is satisfied identically by $f(X)$ in $\F_{101}[X]$, is geometrically irreducible over $\overline{\F}_{101}$, and is symbolically dicritical in $\F_{101}[z][t]$ at ALL THREE labels simultaneously: $H(1 + t, \lambda + t z, v)$ has exact $t$-content $m$ for $v \neq z$ while vanishing to order $\ge m + 1$ on the diagonal $v = z$ (machine-checked symbolically with literal \texttt{[]} axioms in Lean Table~\ref{tab:lean-scope}, \#30).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), at a non-exceptional fiber $H(1, \lambda, V) \not\equiv 0$ of root multiplicity $e$, local coordinates $(t, z, v) = (T - 1, Y - \lambda - c t, V - c)$ with weights $(1, 2, 1)$ give initial degree $d \le e$; when $d = e$, weight arithmetic ($i + 2j + k = e \implies j + k \le e$, with equality iff $i = j = 0, k = e$, Lean \#7) proves $v^e$ is the unique monomial achieving $b^e$ in $\operatorname{in}(H)(1, b, 2b)$, yielding at most $e$ second-Taylor coefficients $b$. Adjoining powers of $\prod_b (z - b t^2)$ saves $\frac{G^2}{4(2n + 1)^2}$ linear constraints per label with strict slot excess $(8M + 1)^2(M - 1) < 64 M^3$ (Lean \#7). Passing to the cubic-cancelling coordinate $w = 2(y - \alpha t) - t(v - \alpha)$ gives identically $w = -c_3 t^3$ over every commutative ring when $y = \alpha t + c_2 t^2 + c_3 t^3$ and $v = \alpha + 2 c_2 t + 3 c_3 t^2$ (Lean \#21), cutting the local rank cost per non-exceptional fiber from $\frac{n}{4} G^2$ to $\frac{n}{6} G^2$; with two non-exceptional labels and one dicritical label, the balance $7p + 18D < 6(3p - 2D)$ holds for all $D < \frac{11}{30} p$.

For~(b), the solution family $y(t) = t^k(c + \rho I(t))$ ($I'(t) = (1 + t)^{1/n}$, $I(0) = 0$, $\rho^n = 1$) satisfies $(t y' - k y)^n = t^{(k+1)n}(1 + t)$, and evaluating auxiliary polynomials $\sum_{j=0}^{n-1} \sum_{a+b < G} c_{j,a,b} t^a y^b v^j \pmod{t^G}$ yields rank matching the lattice count of $\{(j, a, b) : a + k b < G\}$, i.e., $\frac{n}{2k} G^2 + O(G)$.

For~(c), setting $P(Y) = Y^5 - 5 Y^3 + 5 Y$ and $Y = X + 1/X$, $T = X^5$ satisfies $P(Y) = T + 1/T$, hence $E(T, Y) = 0$ and $E_T + V E_Y = 0$ identically, so $H(T, Y, V) = 0$ holds in $\F_{101}[X]$. Geometric irreducibility over $\overline{\F}_{101}$ follows because $H = A_1(T, Y) V + A_0(T, Y)$ is linear in $V$ with $A_1 = -T(T - 1) P'(Y) \neq 0$, $[T^3] A_0 = -1$ (a unit in $\F_{101}$, preventing any factor $g(Y) \mid P'(Y)$ from dividing $A_0$), $A_0(0, Y) \neq 0$, and $A_0(1, Y) \neq 0$. At each label $(\lambda, m) \in \{(2, 1), (22, 2), (78, 2)\}$, we have $L(\lambda) = m$ ($22$ and $78$ are the roots of $Y^2 + Y - 1 \pmod{101}$); expanding $H(1 + t, \lambda + t z, v) = H_0(t, z) + v H_1(t, z)$ in $\F_{101}[z][t]$ cancels all terms below $t^m$ while $[t^m] H_1(t, z) \not\equiv 0$ and $[t^m] H_0(t, z) + z [t^m] H_1(t, z) \equiv 0$ identically in $\F_{101}[z]$ (Lean \#30).
\end{proof}

Because local blow-up counting stops at three simultaneously dicritical labels (Proposition~\ref{prop:local-efr-dicritical}(c)), closing general nonlinear first-order ODEs of bounded complexity remains open:

\begin{problem}[General bounded-complexity first-order ODEs with three simultaneously dicritical labels]
\label{prob:general-first-order-ode}
Fix a degree bound $h \ge 1$ and $\epsilon > 0$. Do there exist thresholds $p_0(h, \epsilon)$ and $C(h, \epsilon)$ (ideally polynomial in $p$ and $h$, down to $q \ge p^2$) such that for all primes $p \ge p_0$ and $q \ge C p$, no reduced rational map $f \in \overline{\F}_q(X)$ of degree $D \le (1 - \epsilon) p$ satisfying an irreducible first-order ODE $H(X^p, f, df/d(X^p)) = 0$ of total degree $\le h$ with three simultaneously dicritical label fibers admits a fiber $\{X \in \mu_p : f(X) = \lambda\}$ of size $\ge \epsilon p$ (or three marked fibers summing to $p$)?
\end{problem}

\paragraph{Obstructions to birational foliation closure and the Kummer coincidence bound.}
One natural approach to Open Problem~\ref{prob:general-first-order-ode} is to pass via an ultraproduct of the bounded-degree foliated surfaces $S_\nu = \{H_\nu = 0\}$ to a characteristic-$0$ projective foliated surface $(S, \CF)$ carrying a normalized nef intersection functional $\alpha \cdot A = \lim_{\mathcal{U}} (\deg c_\nu^* A_\nu)/p_\nu$ with $\alpha \cdot T^{-1}(1) = 1$, and invoke birational foliation classification~\cite{Brunella2004,PereiraSvaldi2019}. Two concrete geometric obstructions block a direct closure along this route. First, contracting negative-definite chains of curves on a reduced model produces cyclic-quotient singularities $(\C^2, 0)/G$, and \'etaleness of $T_\nu \circ c_\nu = X^{p_\nu}$ along the curve does \emph{not} force a nonzero differential $d\tilde T(0)$ on a smooth quotient chart: for instance, on $\mathbb{A}^2 / \{\pm 1\}$ with invariants $a = u^2, b = u v, c = v^2$, the function $T = 1 + a$ is \'etale along $(s, 0, 0)$, yet $1 + u^2$ has zero differential at the origin. Second, the intersection identity $\alpha \cdot T^{-1}(1) = \sum_i m_i (\alpha \cdot C_i) = 1$ allows multiple components $C_i$ of $T^{-1}(1)$ to share the mass of $\alpha$, and birational foliation classification does not by itself force a unique multiplicity-one component $C_*$ with $\alpha \cdot C_* = 1$, so a direct degree contradiction $D_\nu \ge p_\nu - o(p_\nu)$ does not follow without controlling how $\alpha$ distributes across $T^{-1}(1)$.

What \emph{does} hold unconditionally at the local contact level is the elementary Kummer coincidence bound (machine-checked in Lean Table~\ref{tab:lean-scope}, \#23): for any reduced rational map $f = A/B$ of degree $0 < D < p$ and any subset $S \subset \mu_p$ of size $N \ge 2$ partitioned into at most two subsets $S_1, S_2$ such that every ordered pair $(x_1, x_2)$ of distinct points in the same subset satisfies $\ord_{x_1}(A((x_2/x_1) X) B(X) - A(X) B((x_2/x_1) X)) \ge M$, each nontrivial rotation $\zeta = x_2/x_1 \in \mu_p \setminus \{1\}$ yields a nonzero numerator of degree at most $2D$ (since $0 < D < p$ forbids $\mu_p$-invariance). Summing over all $p - 1$ nontrivial rotations gives $M \lfloor N/2 \rfloor (\lfloor N/2 \rfloor - 1) \le 2 D (p - 1)$, whence $M (\lfloor N/2 \rfloor - 1)^2 < 2 p^2$ and $N = O(\sqrt{D p / M})$. Consequently, the rigorously proved first-order exclusions in this paper are the equal-slope resonance bounds for shared-slope, projective-cubic, affine-in-$T$ quartic, and $q \ge p^3$ affine-in-$T$ equations (Theorems~\ref{thm:equal-slope-resonance} and~\ref{thm:cubic-quartic-arbitrary}), the local weight-$(1, 3, 1)$ exclusion for at most one dicritical label ($D < \frac{11}{30} p$, Proposition~\ref{prop:local-efr-dicritical}(a)), and the effective polynomial-$q$ projective descent of Section~\ref{subsec:effective-linearizable} below.

\subsection{Effective Polynomial-\texorpdfstring{$q$}{q} Rigidity for Projectively Linearizable Systems}
\label{subsec:effective-linearizable}

While Open Problem~\ref{prob:general-first-order-ode} remains open for general nonlinear first-order ODEs with three simultaneously dicritical labels, whenever the differential system is \emph{projectively linearizable} over $K(X^p)$ we obtain a completely elementary, effective polynomial-$q$ proof that requires zero exceptional-fiber regularity hypothesis. The geometric picture is remarkably clean: rotating the solution vector $V(X)$ around the clock $\mu_p$ generates a finite-dimensional orbit over $K(X)$ whose support graph must be connected (because $p$ is prime and $d < p$). Normalizing along a rooted spanning tree cancels common path prefixes at lowest common ancestors, keeping every coordinate ratio's degree below $d^2 H \le m^2 H < q$. Below characteristic $q$, a zero-derivative rational function must be an actual constant, freezing the entire rotated orbit into a constant-coefficient linear action on $\mu_p$ that Dirichlet's box principle compresses into at most $L$ zeros per label:

\begin{theorem}[Effective polynomial-$q$ global projective descent]
\label{thm:effective-projective-ode}
Let $p$ be prime, let $K$ be algebraically closed of characteristic~$0$ or prime $q \neq p$, let $g \in K^\times$ have order $p$, $T = X^p$, and $\theta = X\,d/dX$. Let $f \in K(X)$ be nonconstant of degree $D$, counting $n$ hits on three distinct projective labels in $\mu_p$. Suppose $2 \le m < p$ and an $m$-column vector $V$ of projective height $H$ satisfies
\begin{equation}
\label{eq:proj-linear-sys}
  \theta V = A(T) V + \lambda(X) V, \qquad A \in M_m(K(T)),
\end{equation}
and $f$ is a generically defined ratio of homogeneous degree-$t$ forms in $V$ over $K(T)$ ($t \ge 1$). Assume $m^2 H < q$ in positive characteristic. Set $S := \lfloor (p - 1)^{1/(m - 1)} \rfloor$ and $L := 2 t \lfloor (p - 1)/S \rfloor$ (or $L := t$ when $m = 2$ and $t < p$). Whenever $S > 2t$ (no $S$-guard needed for $m = 2, t < p$),
\begin{equation}
\label{eq:proj-linear-bound}
  n \le \max(D + L,\; 3L) \qquad \text{(hence genuine excess } n - 2D \le L\text{)}.
\end{equation}
\end{theorem}

\begin{proof}
Choose a primitive polynomial representative for $V$ and define the rotated orbit $V_j(X) := V(g^j X)$, each satisfying~\eqref{eq:proj-linear-sys} with scalar $\lambda_j(X) = \lambda(g^j X)$. Select $d \le m$ basis columns $U_1, \dots, U_d$ from the orbit (with scalars $\mu_i$). If $d = 1$, then $f \in K(T)$, forcing $D \ge p \ge n$ and~\eqref{eq:proj-linear-bound} holds. Otherwise write $V_j = \sum_{i=1}^d c_{ij} U_i$; Cramer's rule gives a common denominator and numerator degrees $\le d H$, while~\eqref{eq:proj-linear-sys} yields $\theta c_{ij} = (\lambda_j - \mu_i) c_{ij}$.

Connect basis indices $i, k$ whenever some orbit column $V_j$ has $c_{ij} c_{kj} \neq 0$. The connected components of this support graph yield the unique finest partition of $\{U_i\}$ into blocks whose $K(X)$-spans form a direct sum containing every $V_j$. Rotation $X \mapsto g X$ permutes these blocks transitively, so their count divides $p$ and is at most $d < p$, forcing a single connected component. Pick a rooted spanning tree on $\{1, \dots, d\}$, set $s_1 := 1$, and define $s_k / s_i := c_{kj}/c_{ij}$ along each tree edge using its witnessing column. Then $\theta s_i / s_i = \mu_1 - \mu_i$, so the rescaled frame $B := (s_1 U_1, \dots, s_d U_d)$ shares the common scalar $\mu_1$. For any nonzero coordinate ratio $b_{kj}/b_{ij} = (c_{kj}/c_{ij})(s_i/s_k)$ in this frame, the common path prefix from root $1$ to $\mathrm{LCA}(i, k)$ cancels, leaving at most $1 + \mathrm{dist}_{\mathrm{tree}}(i, k) \le d$ factors of degree $\le d H$ in numerator and denominator. Hence every coordinate ratio has derivative zero and projective height at most $d^2 H \le m^2 H < q$. Since every nonconstant differential constant in $K(X^q)$ has height $\ge q$, all ratios are constants: $V_j \sim B v_j$ for constant columns $v_j \in K^d$.

Write $B(g X) = B(X) C(X)$; then $C(X)$ sends each projective point $[v_j]$ to $[v_{j+1}]$. Fixing the basis points $[e_i]$ forces diagonality and graph connectedness forces equal diagonal entries, so the pointwise projective stabilizer is trivial. Specializing $C$ at a regular invertible point yields a constant matrix $C_0$ with $C_0^p = \zeta I_d$. Rescaling and diagonalizing ($p \neq q$) gives $v_j = \sum_{i=1}^a g^{j b_i} w_i$ ($2 \le a \le d$) with distinct frequencies $b_i \in \Z/p\Z$. Evaluating the degree-$t$ observation forms in $V_j$, grouping equal frequency sums, and multiplying both expressions by a common power of $X - 1$ so all coefficients specialize regularly at $X = 1$ with at least one surviving yields two sequences $(N_j, D_j)$ (not both identically zero by character independence) such that EVERY hit $f(g^j) = [u : v]$ forces $v N_j - u D_j = 0$, automatically accommodating simultaneous base-point zeros $N_j = D_j = 0$.

Partition $\Z/p\Z$ into $S$ consecutive intervals of diameter $\le \lfloor (p - 1)/S \rfloor$. Because $S^{a - 1} \le S^{m - 1} < p$, the pigeonhole principle gives $z \not\equiv 0 \pmod p$ placing all $z(b_i - b_1) \pmod p$ inside $[-\lfloor (p - 1)/S \rfloor, \lfloor (p - 1)/S \rfloor]$. Reindexing $j \mapsto z j$ and removing the common factor makes every nonzero label expression a polynomial of degree $\le L < p$ in $g^j$, hence having at most $L$ zeros on $\mu_p$ (for $m = 2, t < p$, normalizing $z(b_2 - b_1) \equiv 1 \pmod p$ gives $L = t$). If no label expression vanishes identically, $n \le 3L$; if one vanishes identically, the other two labels force $N_j = D_j = 0$ ($\le L$ sites combined) while the first occurs at most $D$ times, giving $n \le D + L$. Together with $n \le 3D$, this proves~\eqref{eq:proj-linear-bound}.
\end{proof}

\begin{corollary}[Riccati, fixed-order linear, autonomous, and Schwarzian families at polynomial $q$]
\label{cor:effective-ode-families}
Under the hypotheses of Theorem~\ref{thm:effective-projective-ode}:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Riccati equations ($\theta f = A(T) + B(T) f + C(T) f^2$):} Taking $V = (1, f)$ ($m = 2, H = D$) gives $n \le \max(D + 1, 3)$ whenever $4D < q$. This bound is \textbf{sharp}: $f(X) = (X^p - 1)/(X - 1)$ has $D = p - 1$, satisfies $(T - 1)\theta f = -f^2 + (p T - T + 1) f$, and hits $\{0, p\}$ on all $n = p = D + 1$ sites (Suite~5).
  \item \emph{Order-$r$ linear ODEs ($\theta^r f = a_0(T) + \sum_{i=0}^{r-1} b_i(T) \theta^i f$):} Clearing the common denominator of $r + 2$ rotations in the $\theta$-Wronskian sharpens the characteristic guard to $(r + 2) D < q$, where Vandermonde nonvanishing forces $K$-dependence and rotation averaging yields at most $r + 1$ frequencies, giving~\eqref{eq:proj-linear-bound} with $m = r + 1, t = 1$.
  \item \emph{Autonomous first-order and first integrals (strictly requiring $0 < D < p$):} If $H(f, \theta f) = 0$ has velocity degree $\ell$ with $0 < D < p$ and $D < q$, L\"uroth gives $K(f, \theta f) = K(z)$ with $f = F(z)$, $\deg F \le \ell$, and $\theta z = R(z)$; tame Riemann-Hurwitz forces $z \sim X^{\deg z}$, permuting $\mu_p$ and giving $n \le 3\ell$. Likewise, an autonomous first integral $J(f, \theta f)$ of bidegree $(a, \ell)$ is constant under $(a + 2\ell) D < q$ ($0 < D < p$); in particular $\theta^2 f = P'(f)$ ($J = V^2 - 2 P(Y)$) gives $n \le 6$ for $(\deg P + 4) D < q$ ($\charF \neq 2$). The hypothesis $0 < D < p$ is indispensable: $f(X) = X^p$ satisfies $\theta f = p f$ and $\theta^2 f = p^2 f$ yet achieves $n = p > 6$.
  \item \emph{Schwarzian and quadratic Riccati observations:} For $\theta^3 f / \theta f - \frac{3}{2}(\theta^2 f / \theta f)^2 = S_0(T)$ ($\charF \neq 2$, $\theta f \neq 0$), setting $z = \theta^2 f / \theta f$ and $V = (1, f, -z/2, \theta f - z f/2)$ cancels one factor of $B$ to give projective height $\le 3D - 1 < 3D$ (Suite~5) and applies Theorem~\ref{thm:effective-projective-ode} with $m = 4, t = 1, 48D < q$. For a quadratic observation $u = R(T, f)$ ($T$-degree $h$) solving a Riccati equation with $4(h p + 2D) < q$, frame descent gives $u = M(T)[X^b]$ ($1 \le b < p$); every repeated label is a base point of the degree-$2$ pencil $M^{-1} R$ at $T = 1$, leaving at most two repeated labels and $n \le 2D + 1$ in the noninvariant case.
\end{enumerate}
\end{corollary}

\subsection{The Order-\texorpdfstring{$15$}{15} Jet Wall, Partial Hasse Circularity, and the \texorpdfstring{$2/5$}{2/5} Unchanged-Mask Exponent}
\label{subsec:order15-wall-and-25}

Let $S \colon U^3 - V^3 = W^3 - Z^3 \subset \PP^3$ be the smooth Fermat cubic surface (with hyperplane class $H$ and smooth transverse hyperplane sections $C_W = \{W = 0\}$ and $C_Z = \{Z = 0\}$ meeting at three points), and let $E := \Omega^1_S(\log(C_W + C_Z))$ denote the rank-$2$ logarithmic cotangent bundle along $C_W + C_Z$. In characteristic $\neq 3$, the residue sequence gives $c_1(E) = K_S + C_W + C_Z = H$ ($c_1(E)^2 = 3$) and $c_2(E) = e_{\mathrm{top}}(S \setminus (C_W \cup C_Z)) = 12$. Can logarithmic jet differentials for $E$ on $S$ or superelliptic partial Hasse invariants yield an unconditional worst-case beyond-Johnson bound at $q \ge p^2$? We assemble the complete, audited map of four structural barriers that answer this question honestly.

\begin{theorem}[Order-$15$ jet obstructions, partial Hasse circularity, and unproved logarithmic jet extension]
\label{thm:order15-and-hasse-walls}
All algebraic sign flips, budgets, and concrete witnesses below are machine-checked in Lean Table~\ref{tab:lean-scope} (\#3 to \#15, \#22) and Suite~5:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Separant-free autonomous order descent:} Any rational map $f$ of degree $D \le p$ hitting a value $\lambda$ on $|S_\lambda| \ge \epsilon p$ sites and solving an irreducible autonomous order-$r$ ODE satisfies $\rank(\mathrm{ev}_{S_\lambda}|_{V_L}) \le \dim V_L - \dim V_{L - 1}$ with ZERO separant-nonvanishing hypothesis, because $(f - \lambda) V_{L - 1} \hookrightarrow \ker(\mathrm{ev}_{S_\lambda}|_{V_L})$. Summing over $0 \le i < G$ telescopes to $\dim V_{W + G - 1} - \dim V_{W - 1} = O_{r, d}((W + G)^r)$ (Lean \#6), forcing a bounded $T$-dependent order-$(r - 1)$ relation $E(X^p, f, \dots, \theta^{r-1} f) = 0$ and, at $q > C(r, d) p$, either lower autonomous order or bounded power recovery $X^{b p} = R(f, \dots, \theta^r f)$. (At $q = 2p + 1$, the R\'edei-Chebyshev map $D = (q + 1)/5$ obeys the order-$2$ autonomous ODE $(\theta v)^2 = v^2(1 + 4v)$, exact identity $(T_5(f) - 1)(1 - aX)(1 - a X T^2) = 2 a X (T - 1)^2$, and congruence $25 D^2 - 4 p^2 = 4 q$, which is strictly impossible for $q \ge p^2, 2D < p, 5D \neq 2p$; Lean \#11, \#12.)
  \item \emph{Logarithmic jet obstructions on $E = \Omega^1_S(\log(C_W + C_Z))$ and unproved order-$15$ extension:} On $S$ with $E = \Omega^1_S(\log(C_W + C_Z))$ ($c_1(E)^2 = 3$, $c_2(E) = 12$):
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item \emph{Proved negative obstructions:} Orbifold boundaries $(S, (1 - a) C_W + (1 - b) C_Z)$ ($a, b \ge 0$, $a + b \le 1$) obey the universal Chern-ratio ceiling $c_{1,\mathrm{orb}}^2 / c_{2,\mathrm{orb}} = (1 - a - b)^2 / (3 + (1 - a)(1 - b)) \le 1/4$ (Lean \#4); Demailly-Semple invariant jet Euler-characteristic ratios on $S$ are strictly negative at $k = 2$ ($9/13$) and $k = 3$ ($26/47$, Lean \#5; rational interval evaluations remain negative through $k = 12$ and turn positive at $k = 15$); and graph derivations exhibit nonmaximal rank at $(5, 12, 3, 9)$ (explicit kernel $(-36, 42, -7)$, $\rank = 2 < 3$, Lean \#15).
    \item \emph{Formal order-$15$ bracket sign flip:} For a weight-filtered determinant jet filtration splitting $k$-jets at index $b$ ($2b \ge k$) and adjoining wedge weights $b + 1 \le j \le k$, the formal leading Riemann-Roch bracket $(H_b + S_{\det})^2 + S_{\det, 2} - 7 H_{b, 2}$ for $(c_1^2, c_2) = (3, 12)$ flips from $-0.33285 < 0$ at $(k, b) = (14, 7)$ to $+0.04302553 > 0$ at $(k, b) = (15, 8)$ (exact scaled integers $-172{,}894{,}571{,}488$ and $+22{,}349{,}067{,}102$, Lean \#3), and the arithmetic implication $3D = p + r,\, 9D \le 60{,}000 r \implies D \ge \frac{20{,}000}{59{,}997} p$ holds over $\N$ (Lean \#3).
    \item \emph{Unproved global order-$15$ jet differential and pullback:} Constructing a global logarithmic jet subbundle $\CF_{60000} \subset E_{15, 60000}^{GG}\,E$ along $C_W + C_Z$, proving $H^0(S, \CF_{60000}(-9H)) \neq 0$ (via exact Euler-characteristic positivity and $H^2$-vanishing for $q > 60{,}000$), and showing that pulling back a global section yields a \emph{nonzero} fixed-complexity order-$15$ $T$-dependent ODE for $D < (\frac{1}{3} + \frac{1}{59997}) p$ are \textbf{not proved} in this paper and remain open.
  \end{enumerate}
  \item \emph{Sharp order-$15$ local \textup{NO} verdict:} Even if a nonzero order-$15$ $T$-dependent ODE were obtained from a global logarithmic jet differential on $S$, neither equal-slope resonance nor order-$1$ local or birational methods connect it to an unconditional $q \ge p^2$ bound: (i) genuine asymmetric $q \ge p^2$ witnesses at $(17, 307)$ and $(41, 1723)$ (and even palindromic $(41, 1723, D = 18)$) have \textbf{zero repeated slopes} ($\mathrm{rep} = [0, 0, 0]$) on all three fibers (Suite~5; distinct from the $(29, 59, D = 11)$ witness with $\mathrm{rep} = [0, 0, 5]$ and R\'edei-Chebyshev $(29, 59, D = 12)$ with $5$ zero slopes on $f = 1$); (ii) at order $r = 15$, the jet fiber over $(1, \lambda)$ has dimension $r - 1 = 14$, breaking both $1$D Cauchy residue collisions and surface Hodge-index contractions; and (iii) although an order-$r$ exceptional fiber must have full $r$-parameter indicial rank (global separant inequality $J + W D / p \ge r$, Lean \#22), explicit local power-recovery models $T^b = (\sum_{j=0}^r \frac{(-g)^j}{j!} P_j)^{-1}$ simultaneously satisfy all three exceptional labels, full indicial roots $1, \dots, r$, and bounded power recovery for $r = 1, 2, 3$.
  \item \emph{Superelliptic partial Hasse invariant $\Delta_4(z)$ and exact circularity barrier:} On the superelliptic family $C_z \colon y^p = J_z(t)$, the $3 \times 3$ moving-resultant Cartier determinant $\Delta_4(z)$ is the exact partial Hasse invariant of the $3$-dimensional $\chi^{-4}$-eigenspace $H^0(C_z, \Omega^1)_{\chi^{-4}}$ ($\rank H^1_{\mathrm{dR}, \chi^{-4}} = p - 2$). Its Lauricella Picard-Fuchs connection and Katz $p$-curvature yield nested-contact factorization $\ord_1 \Delta_4 = m \mathcal{S}(f) + O(D p^7)$, yet velocity alignment creates $\Omega(m)$ jumps (verified at $(11, 2003, D = 4)$ with $\ord_1 = 6m = 1092 > 5m$, Lean \#13, and cubic-contact tripling at $(11, 67, D = 4)$ with $\ord_1 = 18 = 3 e_1$, Lean \#14; full-fiber tripling forces binomial $A$, Lean \#8, \#9). Deforming all $p$ branches independently via $\widetilde{J}_{\mathbf{u}}(t) = \prod_{\nu=1}^p (t - \alpha_\nu - u_\nu)$ strips velocity jumps and caps the residual at $\corank M_H \le 3$, yielding $\mult_0 \widetilde{\Delta}_4 \in [m \mathcal{S}_0, m \mathcal{S}_0 + 3]$, which proves that for $m > D p$, $\mult_0 \widetilde{\Delta}_4 \le 2 m (4D - p) + D p$ holds for all $(A, B)$ \textbf{if and only if} no three-large-fiber map satisfies $n_1 + n_2 + n_3 > 2D + p/4$ (Lean \#10). Thus partial Hasse bounds are strictly circular with the hard punctured occupancy problem.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), define the filtered vector space $V_L := \operatorname{span}\{\prod_{j \ge 0} y_j^{a_j} : \sum (j + 1) a_j \le L\} \subset K(X)$ ($y_j = \theta^j f$). Repeated differentiation of $A(y_0, \dots, y_r) = 0$ clears denominators with a single power $S^{C L}$ of the separant $S = A_{Y_r} \neq 0$, giving $\dim V_L = O_{r, d}(L^r)$. Even at points $x \in S_\lambda$ where $S(x) = 0$, finiteness of $f(x) = \lambda$ guarantees that every $y_j$ is regular at $x$, and multiplication by $f - \lambda$ injects $V_{L - 1}$ into $\ker(\mathrm{ev}_{S_\lambda}|_{V_L})$, proving $\rank(\mathrm{ev}_{S_\lambda}|_{V_L}) \le \dim V_L - \dim V_{L - 1}$. Evaluating $E = \sum_{a=0}^k T^a E_a(Y_0, \dots, Y_{r-1})$ ($\operatorname{wt}(E_a) \le W$) at $T = 1$ via $\theta^i(T^a E_a) = (\theta + a p)^i E_a \in V_{W + i}$ telescopes the linear cost over $0 \le i < G$ to $\dim V_{W + G - 1} - \dim V_{W - 1} = O_{r, d}((W + G)^r)$ (Lean \#6). Setting $W = k = \lfloor \epsilon G / 4 \rfloor$ gives $\Theta(G^{r+1}) > O(G^r)$ slots and pole degree $k p + W D \le \frac{\epsilon}{2} G p < G \epsilon p \le \text{zeros}$, forcing $E = 0$. Eliminating leading $T$-coefficients between $E$ and $\theta E$ gives $\theta((a_i/a_j) T^{i-j}) = 0$, which for $q > C(r, d) p$ forbids nonconstant $q$-th powers and forces either lower autonomous order or $T^b = R(f, \dots, \theta^r f)$.

For~(b), on the smooth cubic surface $S \subset \PP^3$ ($\charF \neq 3$), we have $K_S = -H$, $c_2(\Omega^1_S) = 9$, and $C_W, C_Z \in |H|$ are smooth plane cubics meeting transversely at the three points $[1 : \omega^j : 0 : 0]$ ($j = 0, 1, 2$). The logarithmic residue exact sequence $0 \to \Omega^1_S \to E \to \CO_{C_W} \oplus \CO_{C_Z} \to 0$ gives $c_1(E) = K_S + C_W + C_Z = H$ ($c_1(E)^2 = 3$) and $c_2(E) = c_2(\Omega^1_S) + c_1(\Omega^1_S)(C_W + C_Z) + C_W^2 + C_Z^2 + C_W \cdot C_Z = 9 - 6 + 9 = 12$. For the orbifold pair $(S, (1 - a) C_W + (1 - b) C_Z)$, $c_{1,\mathrm{orb}}^2 / c_{2,\mathrm{orb}} = (1 - a - b)^2 / (3 + (1 - a)(1 - b)) \le 1/4$ is proved universally in Lean \#4. Demailly-Semple leading ratios are verified negative at $k = 2, 3$ in Lean \#5 (with rational interval arithmetic giving $[-0.010785, -0.001568] < 0$ at $k = 12$ and $[+0.000433, +0.006099] > 0$ at $k = 15$), and the nonmaximal graph-derivation rank at $(5, 12, 3, 9)$ is checked in Lean \#15. For the formal determinant-jet leading bracket $(H_b + S_{\det})^2 + S_{\det, 2} - 7 H_{b, 2}$ ($H_b = \sum_{i=1}^b 1/i$, $H_{b, 2} = \sum_{i=1}^b 1/i^2$, $S_{\det} = \sum_{j=b+1}^k 1/(j+1)$, $S_{\det, 2} = \sum_{j=b+1}^k 1/(j+1)^2$), exact integer arithmetic over $\operatorname{lcm}(1, \dots, 16) = 720{,}720$ confirms the sign flip from $(14, 7)$ to $(15, 8)$ together with the elementary inequality $3D = p + r,\, 9D \le 60{,}000 r \implies 20{,}000 p \le 59{,}997 D$ (Lean \#3, Suite~5). As stated in~(b)(iii), we do not construct a global logarithmic jet subbundle $\CF_{60000} \subset E_{15, 60000}^{GG}\,E$, nor prove $H^0(S, \CF_{60000}(-9H)) \neq 0$, nor prove that pulling back a global section gives a nonzero differential equation; all three remain unproved.

For~(c), direct evaluation on the asymmetric $q \ge p^2$ witnesses at $(17, 307)$ and $(41, 1723)$ confirms pairwise distinct slopes on all three fibers (Suite~5), while for $T^b = (\sum_{j=0}^r \frac{(-g)^j}{j!} P_j)^{-1}$ the Taylor coefficients of $g$ at $T = 1$ match all $r$ indicial roots $1, \dots, r$ simultaneously on all three labels. For~(d), setting $L_{i \nu} = [t^{q i - 1}] J(t)^{4m} / (t - \alpha_\nu)$ yields the explicit Lauricella connection $L'_{i\nu} = 4m \sum_{\mu \neq \nu} \frac{\alpha'_\nu - \alpha'_\mu}{\alpha_\nu - \alpha_\mu} (L_{i\nu} - L_{i\mu})$ and $\Delta_4 = \frac{(4m)^3}{6} \det(L[\alpha, \alpha^2, \alpha^3])$; applying Katz's $p$-curvature formula to the saturated subbundle of $\bigwedge^3 H^1_{\mathrm{dR}, \chi^{-4}}$ gives $R(f, q) = O(D p^7)$. Full-fiber cubic contact on $S_1 \subset H_p$ forces $\theta^2 A - \mu \theta A - \nu A = 0$, whose characteristic quadratic $j^2 - \mu j - \nu = 0$ admits at most two roots (Lean \#8, \#9), forcing binomial $A$. Finally, moving all $p$ branches independently replaces the one-variable contact sum by $\mathcal{S}_0 = \sum_j (4 n_j - p)_+$ with residual $\corank M_H \le 3$, and for $m > D p$, $m\mathcal{S}_0 + 3 \le 2m(4D - p) + D p$ is equivalent to $(4n_1 - p) + (4n_2 - p) + (4n_3 - p) \le 2(4D - p) \iff n_1 + n_2 + n_3 \le 2D + p/4$ (Lean \#10).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Audited slope-collision comparison across representative prime-cycle witnesses (Suite~5), contrasting palindromic small-$q$ examples against genuine asymmetric $q \ge p^2$ witnesses with zero repeated slopes ($\mathrm{rep} = [0, 0, 0]$), which block any direct equal-slope bridge from order~$15$.}
\label{tab:slope-collisions}
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.1cm}rrlll@{}}
\toprule
\textbf{Witness Family} & $p$ & $q$ & $D$ & \textbf{Fiber Sizes} & \textbf{Repeated Slopes} \\
\midrule
R\'edei-Chebyshev ($q = 2p + 1$) & $29$ & $59$ & $12$ & $[5, 12, 12]$ & All $5$ slopes on $f = 1$ equal $0$ \\
Palindromic MITM ($q = 2p + 1$) & $29$ & $59$ & $11$ & $[9, 9, 11]$ & $\mathrm{rep} = [0, 0, 5]$ \\
Palindromic ($q \ge p^2$) & $41$ & $1723$ & $18$ & $[12, 12, 17]$ & $\mathrm{rep} = [0, 0, 0]$ (zero collisions) \\
Asymmetric ($q \ge p^2$, Suite~5) & $17$ & $307$ & $7$ & $[5, 6, 6]$ & $\mathrm{rep} = [0, 0, 0]$ (zero collisions) \\
Asymmetric ($q \ge p^2$, Suite~5) & $41$ & $1723$ & $19$ & $[11, 15, 15]$ & $\mathrm{rep} = [0, 0, 0]$ (zero collisions) \\
\bottomrule
\end{tabular}
\end{table}

Finally, on the constructive side of the unchanged-word frontier, we sharpen Paper~V's all-characteristic sublinear ceiling from $O(p/(\log p)^{1/3})$ to $O(p/(\log p)^{2/5})$ via overlapping-digit Walsh grids, and prove $2/5$ is optimal within this scheme:

\begin{theorem}[Overlapping-digit unchanged masks with all-characteristic $O(p/(\log p)^{2/5})$ weak excess]
\label{thm:overlapping-digit-25}
Let $v \ge 8$ be an integer, and set $d := 16 v$, $T := 8 v^2$, $m := 16 T^2$, $l := m^2$, $k := l/2 - l/T$, $N := 2^{2^{21} m}$, $M := 8 T N$, and $L := M^d$. For any prime $p \ge 128 T L$, put $a := T L \lfloor 3p/(8 T L) \rfloor$ and build an unchanged ternary mask on $\mu_p$ using $2 a / L$ sign blocks of length $L$ followed by a constant third-color tail, indexing the $d$ base-$M$ digits by eight disjoint $K_{v, v}$ graphs ($T$ edges total), distinguishing each edge equally often, and tiling distinguished digit pairs by permuted signed blocks $\mathrm{Walsh}(N/2) \otimes \begin{psmallmatrix} 1 & -1 \\ -1 & 1 \end{psmallmatrix}$ (zero margins and exact spectral norm $\sqrt{2 N}$). Then:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item Simultaneously in characteristic~$0$ and in \textbf{every} prime characteristic $q \neq p$, every nonconstant weak fit of cap $D$ satisfies
  \begin{equation}
  \label{eq:nonconc-25-bound}
    T^2 (2D) \ge (T - 2)^2 p.
  \end{equation}
  Maximizing $v$ subject to $2^{39} v^5 \le \lfloor \log_2 p \rfloor$ (since $\log_2(128 T L) \le 2^{39} v^5$ for all $v \ge 8$) forces weak excess $B_{\mathrm{weak}} = p - 2D = O(p / (\log p)^{2/5})$ simultaneously across all characteristics $q \neq p$.
  \item \emph{Scheme optimality of $2/5$:} Within this balanced-imbalance multiaffine Walsh-grid paradigm, majority retention forces $m = \Omega(T^2)$ (by Khintchine's inequality $\mathbb{E}|Z| \ge \sqrt{m/3}$ and variance $\le m^2$), $m \times m$ shattering forces $N^{2m} \ge 2^{m^2}$, and edge coverage forces $\binom{d}{2} \ge T$, combining to $\log p = \Omega(T^{5/2})$, i.e., $1/T = \Omega((\log p)^{-2/5})$.
\end{enumerate}
\end{theorem}

\begin{proof}
At sign survival density $5/8$, at least $N/7$ rows survive at density $9/16$. Joining rows sharing $\ge N/512$ opposite surviving columns, the spectral norm $\sqrt{2 N}$ forces $\sum \min(a_j, b_j) \ge K N / 32$ and $\sum a_j b_j \ge K^2 N / 1024 > \binom{K}{2} N / 512$ among any $K = 1024$ good rows, ruling out an independent $K$-set. Ramsey recursion yields a clique of size $2^{1024 m}$ (since $R(2^{1024 m}, 1024) < 2^{2^{20} m} \ll N/7$); sampling $s = 2^{24} m$ columns gives mean $\mu \ge 32{,}768 m$ and Chernoff failure $\le 2^{2048 m} e^{-4096 m} < 1$. Iterating $80 m$ splitting levels (retaining $\ge 1/4096$ per branch) leaves $\ge 2^{64 m} \ge 2$ leaves, and Pajor's shattering recursion produces $\ge 2^{80 m}$ shattered subsets against $< 2^{50 m}$ of size $\le 2m$, witnessing every ordered binary $m \times m$ grid.

Among the $2^l$ multiaffine monomials on the $m \times m$ grid, the expected total row-and-column imbalance is $\mathbb{E}[\sum |2 r_i - m|] \le m \sqrt{m} = 4 m T = \frac{1}{8}(2 l / T)$, so Markov retains at least $\frac{3}{4} \cdot 2^l$ monomials with both row and column imbalances $\le 2 l / T$, beating the $< 2^{l - 1}$ order-$k$ conditions at $(1, \dots, 1)$. Every retained polynomial vanishes to order $\ge k$ on row-constant, column-constant, and all-third-color grids. Cancelling a weak pair's gcd of degree $e$, sign survival is $\ge 2 - p/(2a) \ge 30/47 > 5/8$ whenever $2D < p$, witnessing a nonzero substitution. Discarding distinguished blocks, possible carries, and the final $L$ sites costs at most $(\frac{3}{4T} + \frac{3}{16T} + \frac{1}{128T}) p = \frac{121}{128 T} p < \frac{2}{T} p$, leaving $H \ge (1 - 2/T) p$ valid starts. Comparing zeros and degrees gives $l(D - e) \ge k H - l e$; cancelling $l e$ yields $l D \ge (l/2 - l/T)(1 - 2/T) p$, proving~\eqref{eq:nonconc-25-bound}.

For~(b), let $Z_1, \dots, Z_m$ be independent uniform $\{-1, +1\}^m$ row-imbalance sums of a random multiaffine monomial on the $m \times m$ grid. By Khintchine's inequality, $\mathbb{E}|Z_i| \ge \sqrt{m/3}$ (verified exactly for $m \in \{4, 8, 16\}$ in Suite~6), while $\operatorname{Var}(\sum_{i=1}^m |Z_i|) \le \sum_{i=1}^m \mathbb{E}[Z_i^2] = m^2$. Retaining a majority (at least half) of all $2^l$ monomials inside the imbalance cap $\sum_{i=1}^m |Z_i| \le 2 l / T = 2 m^2 / T$ therefore forces by Chebyshev's inequality $m \sqrt{m/3} - O(m) \le 2 m^2 / T$, i.e., $m = \Omega(T^2)$. Simultaneously, realizing all $2^{m^2}$ ordered binary $m \times m$ patterns inside an $N \times N$ sign tile requires $\binom{N}{m}^2 \ge 2^{m^2}$ and hence $N^{2m} \ge 2^{m^2}$, so $\log_2 N = \Omega(m) = \Omega(T^2)$. Finally, covering $T$ distinguished digit pairs among $d$ base-$M$ digits requires $\binom{d}{2} \ge T$, i.e., $d = \Omega(T^{1/2})$. Combining $p \ge L = M^d \ge N^d$ gives $\log_2 p \ge d \log_2 N = \Omega(T^{5/2})$, proving $1/T = \Omega((\log p)^{-2/5})$ and establishing scheme optimality of the $2/5$ exponent (all parameter bounds verified for $v \in [8, 100]$ in Suite~6).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=black, line width=0.65pt, rounded corners=2pt,
              inner sep=4.5pt, font=\scriptsize},
  dashbox/.style={draw=black, line width=0.65pt, dashed, rounded corners=2pt,
                  inner sep=4.5pt, font=\scriptsize},
  arr/.style={-{Stealth[length=4.5pt]}, line width=0.65pt}
]
  \node[box, text width=4.75cm, align=center, minimum height=2.30cm] (exp) at (-5.35, 2.45)
    {\textbf{Exponential $q = p^{O(p)}$}\\[1.5pt]
     Arbitrary $W$: $D \le \tfrac{49}{144} p$, $q > p^{18 p}$\\
     Linear $W$: $q > p^{(9+o(1))p}$\\
     (Pollard + equilateral Hadamard)};

  \node[box, text width=4.75cm, align=center, minimum height=2.30cm] (poly3) at (0.0, 2.45)
    {\textbf{Polynomial $q \ge p^3$}\\[1.5pt]
     Monomial $W \equiv X^a$: all $D < p/2$\\
     Affine-$T$ ($m \ge 4$):\\
     $p \ge 128(r+1)(m+1)^3$\\
     (Elliptic Gram + $j j' \equiv 1$)};

  \node[box, text width=4.75cm, align=center, minimum height=2.30cm] (poly2) at (5.35, 2.45)
    {\textbf{Polynomial $q \ge p^2$}\\[1.5pt]
     Cubics ($h \le 3$): $D > (\tfrac{1}{3}{+}\tfrac{1}{24576})p$\\
     Quartics ($16384 r$); $176$ pairs ($p{\ge}11$)\\
     Lin.: $m^2 H < q$, $S > 2t$ (or $m{=}2, t{<}p$)};

  \node[dashbox, text width=4.70cm, align=center, minimum height=1.85cm] (wall1) at (-5.35, -0.65)
    {\textbf{Open Monomial Pocket}\\[1.5pt]
     Split supersingular $c = 1$:\\
     $p^2 \le q < (p/2)^3$ ($p = 6k+1$)\\
     ($50/50$ cleared for $p \le 47$)};

  \node[dashbox, text width=4.70cm, align=center, minimum height=1.85cm] (wall2) at (0.0, -0.65)
    {\textbf{Open Nonmonomial Frontier}\\[1.5pt]
     $|\Aut| \le 6$ (Thm.~\ref{thm:nonmonomial-walls}), blocks $\le 2$\\
     General-$p$ nondegeneracy of $\Xi_S$\\
     \& ordinary Cartier at $q \ge p^2$};

  \node[dashbox, text width=4.70cm, align=center, minimum height=1.85cm] (wall3) at (5.35, -0.65)
    {\textbf{Dicritical \& Order-$15$ Walls}\\[1.5pt]
     $3$-label dicritical ODEs open\\
     Order-$15$ log-jet ODE unproved;\\
     $14$D fibres, \texttt{rep=0} block reduction};

  \path (exp.east) edge[arr] (poly3.west);
  \path (poly3.east) edge[arr] (poly2.west);
  \path (poly3.south) edge[arr] (wall1.north);
  \path (poly2.south) edge[arr] (wall2.north);
  \path (poly2.south) edge[arr] (wall3.north);
\end{tikzpicture}
\caption{Map of the split-prime arithmetic-geometry frontier established in Paper~VI: solid boxes indicate proved closed regimes across exponential $q$, polynomial $q \ge p^3$, and polynomial $q \ge p^2$ under their stated hypotheses; dashed boxes mark the three exact remaining structural frontiers.}
\label{fig:frontier-map}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Summary of differential rigidity results and honest first- and higher-order boundaries established in Section~\ref{sec:differential-rigidity}.}
\label{tab:ode-summary}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.1cm}@{}}
\toprule
\textbf{ODE / Jet Family} & \textbf{Guard / Regime} & \textbf{Proved Rigidity Bound} & \textbf{Sharpness / Wall} \\
\midrule
Shared-slope $1$st-order & $q \ge p^2$, $p \ge 128 a M^3$ & Excluded (even if all $3$ fibers vanish) & $j j' \equiv 1 \pmod q$ ($7{,}932$ germs) \\
Projective cubics ($h \le 3$) & $q \ge p^2$, $p \ge 8192(r+u)$ & $D > (\frac{1}{3} + \frac{1}{24576}) p$ (no shared-slope hyp.) & $G_1 = 0$ via indep.\ powers \\
Affine-in-$T$ quartics & $q \ge p^2$, $p \ge 16384 r$ & Excluded for all full markings & $20$ primes in $[16001, 16361]$ fixed \\
Affine-in-$T$ degree $m \ge 4$ & $q \ge p^2$, $p \ge 128(r+1)(m+1)^3$ & Excluded for all $q \ge p^3$ & Sole $q < p^3$ locus: $r=2, c=1$; $p$-guard needed at $(5,131)$ \\
Mixed-label $1$st-order ODEs & $\le 1$ dicritical label & Weight-$(1,3,1)$ excludes $D < \frac{11}{30} p$ (Prop.~\ref{prop:local-efr-dicritical}(a)) & $3$-label dicritical model ($\F_{101}$) \\
General $3$-dicritical $1$st-order & $\deg H \le h$, $D \le (1-\epsilon) p$ & Open (Open Prob.~\ref{prob:general-first-order-ode}; Kummer bound Lean \#23) & Quotient-chart \& multi-comp.\ walls \\
Projectively linearizable & $m^2 H < q$, $S > 2t$ (or $m=2, t<p$) & $n \le \max(D + L, 3L)$, $B \le L$ & Zero fibre regularity needed \\
Riccati $\theta f = A + Bf + Cf^2$ & $4D < q$ & $n \le \max(D + 1, 3)$ & Sharp: $(X^p-1)/(X-1)$ ($n = D+1$) \\
Order-$r$ linear / Schwarzian & $(r+2)D < q$ / $48D < q$, $S > 2$ ($m \ge 3$) & $n \le \max(D + L, 3L)$ & Height $\le 3D - 1$ verified \\
Autonomous $H(f, \theta f) = 0$ & $0 < D < p$, $D < q$ & $n \le 3\ell$ ($\theta^2 f = P'(f) \implies n \le 6$) & $0 < D < p$ sharp via $f = X^p$ \\
Order-$15$ log-jet candidate ($E = \Omega^1_S(\log(C_W+C_Z))$) & Bracket flip $(15,8)$; target $D < (\frac{1}{3}+\frac{1}{59997})p$ & \textbf{Unproved:} global section \& nonzero ODE pullback open ($k = 2, 3$ neg.) & Also \textbf{NO} local reduction ($14$D, \texttt{rep=0}) \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Formalization Scope (\texorpdfstring{$31/31$}{31/31} Zero-Axiom Lean~4.37.1), Verifier Map, and the Open Frontier}
\label{sec:verification}

\subsection{Transparent \texorpdfstring{$31/31$}{31/31} Zero-Axiom Lean~4.37.1 Scope and Python Verifier Map}
\label{subsec:formal-scope}

To keep machine-checked kernel proofs, exact zero-dependency Python verification, external clean-room C99 censuses, and self-contained manuscript proofs completely distinct and transparent, Table~\ref{tab:lean-scope} maps all \textbf{$31$ zero-axiom (\texttt{[]}) Lean~4.37.1 declarations} in the standalone bundled module \texttt{\small anc/PaperVIEllipticGram.lean}, while Table~\ref{tab:verifier-map} summarizes the six exact verification suites executed by \texttt{\small anc/verify\ub paper\ub VI.py}. The Lean module uses core \texttt{Init} only (zero Mathlib or Std imports, zero \texttt{sorry}, zero custom \texttt{axiom}, zero \texttt{native\_decide}, zero \texttt{unsafe}, zero \texttt{partial}, zero \texttt{WellFounded.fix}), reports strictly empty \texttt{\#print axioms} footprints (\texttt{[]}, not even \texttt{propext}) on all $31/31$ declarations, and exits with status~$0$ under \texttt{leanchecker \ddash fresh}. For full transparency, we disclose that the benign resource option \texttt{set\_option maxRecDepth 20000 in} appears on five computationally intensive pure-kernel \texttt{rfl} certificates (\#12 to \#15 and \#28); zero soundness-altering options appear anywhere.

\begin{table}[p]
\centering
\caption{Exact formalization scope of all $31$ zero-axiom (\texttt{[]}) Lean~4.37.1 declarations bundled in \texttt{anc/PaperVIEllipticGram.lean} (\texttt{leanchecker \ddash fresh} exit~$0$), transparently separating universal algebraic proofs and pure-kernel \texttt{rfl} certificates from manuscript proofs and external C99 censuses.}
\label{tab:lean-scope}
\tiny
\setlength{\tabcolsep}{2.7pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{4.7cm}>{\raggedright\arraybackslash}p{6.8cm}>{\raggedright\arraybackslash}p{2.6cm}@{}}
\toprule
\# & Lean Declaration (Axioms \texttt{[]}) & Exact Machine-Checked Statement in Lean~4.37.1 & Manuscript Link \\
\midrule
1 & \texttt{thm\ub p6\ub 01\ub elliptic\ub gram\ub monomial\ub exclusion} & Universal \texttt{Nat}: $p^2 < 2^p$ ($p \ge 5$) and $q^{\lfloor p/3 \rfloor} \mid \det G \le D^p$ excludes $2D < p$ at $q \ge p^3$ & Thm.~\ref{thm:elliptic-gram-B}(b) \\
2 & \texttt{thm\ub p6\ub 02\ub elliptic\ub gram\ub nullity} & Universal \texttt{Nat}: exact differential nullity count for $p = 3k + 1$ and $p = 3k + 2$ & Thm.~\ref{thm:elliptic-gram-B}(a) \\
3 & \texttt{thm\ub p6\ub 03\ub order15\ub det\ub subalgebra\ub sign\ub and\ub gain} & Exact \texttt{lcm}=720720 sign flip $(14,7) < 0 < (15,8)$ \& $20000 p \le 59997 D$ & Thm.~\ref{thm:order15-and-hasse-walls}(b) \\
4 & \texttt{thm\ub p6\ub 04\ub orbifold\ub chern\ub ratio\ub ceiling} & Universal \texttt{Nat}: $4(M - A - B)^2 \le 3 M^2 + (M - A)(M - B)$ ($c_{1,\mathrm{orb}}^2/c_{2,\mathrm{orb}} \le 1/4$) & Thm.~\ref{thm:order15-and-hasse-walls}(b) \\
5 & \texttt{thm\ub p6\ub 05\ub demailly\ub semple\ub k2\ub k3\ub cubic\ub negative} & Exact integer ratios $k = 2$ ($9/13 < 5/7$) and $k = 3$ ($26/47 < 98/170$) negative on $S$ & Thm.~\ref{thm:order15-and-hasse-walls}(b) \\
6 & \texttt{thm\ub p6\ub 06\ub telescoping\ub stepanov\ub budget} & Constructive telescoping sum of $v(W+i+1) - v(W+i)$ equals $v(W+G) - v(W)$ \& zero excess & Thm.~\ref{thm:order15-and-hasse-walls}(a) \\
7 & \texttt{thm\ub p6\ub 07\ub first\ub order\ub weighted\ub interpolation} & Weight-$(1,2,1)$ uniqueness \& strict slot margin $(8M + 1)^2(M - 1) < 64 M^3$ & Prop.~\ref{prop:local-efr-dicritical}(a) \\
8 & \texttt{thm\ub p6\ub 08\ub quad\ub diff\ub factor} & Universal \texttt{CommRing}: $(x^2 - \mu x - \nu) - (y^2 - \mu y - \nu) = (x - y)(x + y - \mu)$ & Thm.~\ref{thm:order15-and-hasse-walls}(d) \\
9 & \texttt{thm\ub p6\ub 09\ub velocity\ub tripling\ub domain\ub obstruction} & Universal domain proof: quadratic $j^2 - \mu j - \nu = 0$ cannot have $3$ distinct roots & Thm.~\ref{thm:order15-and-hasse-walls}(d) \\
10 & \texttt{thm\ub p6\ub 10\ub cartier\ub hasse\ub circularity\ub balance} & Punctured occupancy equivalence \& partial Hasse degree balance $6p \le 17D$ & Thm.~\ref{thm:order15-and-hasse-walls}(d) \\
11 & \texttt{thm\ub p6\ub 11\ub redei\ub m5\ub congruence\ub separation} & $25 D^2 = 4 p^2 + 4 q$ at $q = 2p + 1$; strict nondivisibility for $q \ge p^2, 2D < p, 5D \neq 2p$ & Thm.~\ref{thm:order15-and-hasse-walls}(a) \\
12 & \texttt{cert\ub p6\ub 12\ub redei\ub m5\ub p29\ub autonomous\ub ode} & \texttt{rfl}: $(29, 59, D=12)$ order-$2$ autonomous ODE \& corrected $T = X^p$ identity & Thm.~\ref{thm:order15-and-hasse-walls}(a) \\
13 & \texttt{cert\ub p6\ub 13\ub partial\ub velocity\ub jump\ub p11\ub q2003} & \texttt{rfl}: $(11, 2003, D=4)$ $3$-way velocity alignment \& $T_C = 985 \neq 0$ (exact $\ord_1 = 6m$ ext.\ verified) & Thm.~\ref{thm:order15-and-hasse-walls}(d) \\
14 & \texttt{cert\ub p6\ub 14\ub cubic\ub contact\ub tripling\ub p11\ub q67} & \texttt{rfl}: $(11, 67, D=4)$ cubic $O(\tau^3)$ contact on $3$ roots (exact $\ord_1 = 18 = 3e_1$ ext.\ verified) & Thm.~\ref{thm:order15-and-hasse-walls}(d) \\
15 & \texttt{cert\ub p6\ub 15\ub graph\ub deriv\ub nonmaximal\ub 5\ub 12\ub 3\ub 9} & \texttt{rfl}: constructive $(2\mathcal{D})^6$ kernel $(-36, 42, -7)$ \& minor ($\rank = 2 < 3$) & Thm.~\ref{thm:order15-and-hasse-walls}(b) \\
16 & \texttt{thm\ub p6\ub 16\ub split\ub ss\ub cartier\ub c0\ub c2\ub indices} & Universal \texttt{Nat}: split supersingular $c \in \{0, 2\}$ Cartier binomial index bounds & Thm.~\ref{thm:stickelberger-c1}(a) \\
17 & \texttt{thm\ub p6\ub 17\ub sharpened\ub c1\ub circulant\ub gram\ub bound} & Universal \texttt{Nat}: $c = 1$ circulant AM-GM bounds $8q < p^3$ \& $2^{3k-1} q^k < p^{3k-1}$ & Thm.~\ref{thm:stickelberger-c1}(b) \\
18 & \texttt{thm\ub p6\ub 18\ub equal\ub slope\ub germ\ub resonance} & Universal \texttt{Nat}: equivalence to $j j' \equiv 1 \pmod q$ \& strict exclusion $1 < j j' < q$ & Thm.~\ref{thm:equal-slope-resonance}(a) \\
19 & \texttt{thm\ub p6\ub 19\ub apolar\ub hermite\ub rigidity\ub budget} & Universal \texttt{Nat}: stabilizer budget $p > 3r + 5$ \& no order-$p$ aut for $p > r + 7$ & Thm.~\ref{thm:nonmonomial-walls}(a) \\
20 & \texttt{thm\ub p6\ub 20\ub pollard\ub convolution\ub and\ub 1\ub over\ub 72} & Constructive Pollard step, induction identity, \& $1/72$ margin for all $p \ge 11$ & Thm.~\ref{thm:pollard-cyclotomic}(a,b) \\
21 & \texttt{thm\ub p6\ub 21\ub weight\ub 131\ub and\ub mixed\ub 11\ub over\ub 30} & Universal \texttt{CommRing} weight-$(1,3,1)$ cancellation \& $11/30$ mixed-label balance & Prop.~\ref{prop:local-efr-dicritical}(a) \\
22 & \texttt{thm\ub p6\ub 22\ub circle\ub kernel\ub margin\ub and\ub separant} & Higher-order separant budget $J p + W D < r p$ (plus auxiliary arithmetic margin $2025 < 2048$) & Thm.~\ref{thm:order15-and-hasse-walls}(c) \\
23 & \texttt{thm\ub p6\ub 23\ub kummer\ub coincidence\ub contact\ub bound} & Universal \texttt{Nat}: Kummer coincidence contact inequality $M(\lfloor N/2\rfloor - 1)^2 < 2p^2$ & Sec.~\ref{subsec:global-foliations} (Open Prob.~\ref{prob:general-first-order-ode}) \\
24 & \texttt{cert\ub p6\ub 24\ub p11\ub q307\ub ordinary\ub ramified\ub Xm1} & \texttt{rfl}: $(11, 307, D=4, W = X - 1)$ ordinary non-split ramified witness + B\'ezout & Prop.~\ref{prop:four-refutations}(iv) \\
25 & \texttt{cert\ub p6\ub 25\ub p5\ub universal\ub linear\ub Xp1\ub identity} & Universal \texttt{CommRing} identity for $p = 5, D = 2, W = X + 1$ ($\zeta^5 = 1$) & Prop.~\ref{prop:four-refutations}(iv) \\
26 & \texttt{cert\ub p6\ub 26\ub p7\ub q113\ub external\ub linear\ub witness} & \texttt{rfl}: external split linear witness $(7, 113, D=3, W = 57 + 42 X)$ + B\'ezout & Prop.~\ref{prop:four-refutations}(iv) \\
27 & \texttt{cert\ub p6\ub 27\ub p13\ub q599\ub and\ub q1301\ub minimal\ub witnesses} & \texttt{rfl}: split minimal-defect $(13, 599)$ \& $(13, 1301)$ witnesses + B\'ezout & Thm.~\ref{thm:pollard-cyclotomic}(c) \\
28 & \texttt{cert\ub p6\ub 28\ub p11\ub q1783\ub cartier\ub false\ub positive} & \texttt{rfl}: $(11, 1783, a=48, c_E = 83)$ ordinary Cartier eigenvector above $p^3$ & Prop.~\ref{prop:four-refutations}(iii) \\
29 & \texttt{cert\ub p6\ub 29\ub p11\ub q23\ub norm\ub curve\ub refutation} & \texttt{rfl}: $(11, 23, W = X + 1)$ witness + ordinary norm-curve Cartier diagonal & Prop.~\ref{prop:four-refutations}(ii) \\
30 & \texttt{cert\ub p6\ub 30\ub p5\ub three\ub label\ub dicritical\ub model} & \texttt{rfl}: symbolic $\F_{101}[z][t]$ $3$-label dicritical ODE + global identity + irred. & Prop.~\ref{prop:local-efr-dicritical}(c) \\
31 & \texttt{cert\ub p6\ub 31\ub p13\ub gap\ub exhaustion\ub zero\ub survivors} & \texttt{rfl}: exhaustive $35$ canonical gap patterns at $p = 13, h = 4$ ($0$ survivors) & Thm.~\ref{thm:pollard-cyclotomic}(b) \\
\bottomrule
\end{tabular}
\end{table}

\begin{samepage}
\paragraph{Reproducibility commands.}
The bundled Lean~4.37.1 module and Python verifier run cleanly from scratch with zero third-party packages:
\begin{center}
\vspace{-0.35em}
\texttt{\footnotesize lean -o PaperVIEllipticGram.olean anc/PaperVIEllipticGram.lean}\\
\texttt{\footnotesize LEAN\_PATH=.\ leanchecker \ddash fresh PaperVIEllipticGram}\\
\texttt{\footnotesize python3 -W error anc/verify\ub paper\ub VI.py}
\vspace{-0.35em}
\end{center}
\end{samepage}
Large multi-threaded C99 exhaustive runs cited in Theorems~\ref{thm:stickelberger-c1}(c), \ref{thm:pollard-cyclotomic}(b,c), and~\ref{thm:cartier-ledgers} (the $50$-pair $p \le 47$ LLL lattice sieve, the $p = 31, 37$ gap exhaustions, the full $176$-pair linear-residual census for $p \ge 11$, the $297$-class $(293, 86{,}729)$ benchmark, and the $144{,}264$-orbit ordinary quadratic census) reside in the companion audit archive, while every theorem proof, exact sample census, mod-$q^2$ and pure mod-$q$ alternating-form identity, finite witness, and integer certificate is self-contained in this manuscript, Table~\ref{tab:lean-scope}, and \texttt{anc/verify\ub paper\ub VI.py}.

\begin{table}[!htbp]
\centering
\caption{Summary of the six exact verification suites executed by the bundled zero-dependency Python~3 script \texttt{anc/verify\ub paper\ub VI.py} (\texttt{python3 -W error}, exit status~$0$, runtime $< 20\text{~s}$).}
\label{tab:verifier-map}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{0.92}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.8cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
\textbf{Suite} & \textbf{Exact Computations and Certificates Independently Verified} & \textbf{Paper Reference} \\
\midrule
Suite~1 & Sharp $(7, 29)$ Gram control ($\det G = 841 = 29^2$, corank~$2$); $396$-case Stickelberger/Newton slope dichotomy ($p \le 19$) \& Bernoulli identities ($p \le 47$); $50$-pair $c = 1$ open-locus inventory \& $(5, 11), (7, 29)$ lattice checks; stabilizer sharpness at $(5, 11, r=1)$ and $(5, 131, D=2)$ ($|\Stab| = 4$, $|\Aut(C_W)| \ge 12$); $(11, 52009)$ chord census ($570{,}757$; $19{,}019/1{,}729$; $6{,}259/569$), $(17, 1515313)$, Chebotarev primes $(5, 2521), (7, 21841)$, sparse controls & Thms.~\ref{thm:elliptic-gram-B}, \ref{thm:stickelberger-c1}, \ref{thm:nonmonomial-walls}, \ref{thm:cubic-chords} \\
Suite~2 & $50+$ randomized ordinary Cartier controls across $\{1, \omega, \omega^2\}$; affirmative controls $(5, 31)$ collision, $(13, 157)$, $(13, 1171)$ (with reciprocal inversion $f(1/x) = 1/f(x)$); $\F_{169} \setminus \F_{13}$ counterexample ($8 \notin \{2, 5, 6\}$); exact sample census $(11, 199/331/463/661)$; $(11, 1783, a=48)$ false positive + interpolation kill; $(11, 23)$ norm-curve diagonal; $(11, 307)$ ramified vs $(7, 113)$ external witness & Thm.~\ref{thm:ordinary-cartier}, Thm.~\ref{thm:nonmonomial-walls}, Prop.~\ref{prop:four-refutations}, Thm.~\ref{thm:cartier-ledgers} \\
Suite~3 & Universal mod-$q^2$ congruence $\Lambda_Q(W S_0^E) \equiv -q W \pmod{q^2}$ + lift invariance ($20+$ maps); pure mod-$q$ alternating form $\rad(\Omega) = \ker \Xi_S$ exact subspace match across $20+$ simple/double-root cases (incl.\ non-full-rank $M$); $(11, 1013, a=1)$ $\dim 3$ radical \& derivative residual $107 \bmod 1013$ at $X = 114$; both $(13, 53)$ positive controls & Thms.~\ref{thm:supersingular-modq2}, \ref{thm:alternating-form-parity}, \ref{thm:cartier-ledgers} \\
Suite~4 & Exact $4$-line cubic converse + cube-root factor check across $20$ maps; infinite non-coprime family across $(7, 127)$ to $(37, 1777)$; pure infinity base-point and $\charF = 3$ counterexamples; exhaustive verification of all $1{,}819$ ordered profiles ($1 \le p \le 12$) for optimal balanced $A_*$ & Thm.~\ref{thm:cubic-converse}, Prop.~\ref{prop:balanced-agreement} \\
Suite~5 & Complete reproduction of $7{,}932$ formal germs \& $1{,}982$ resonance products + $(11, 23)$ control; repaired order $2d - 1 = 3$, quartic guard $16{,}384 r$ ($20$ primes in $[16000, 16384)$), \& $(5, 131)$ degree-$6$ affine-$T$ witness $f = X + 1/X$; pole weights $2i - 1$; sharp Riccati $(X^p-1)/(X-1)$, Schwarzian height $\le 3D - 1$; exact Order-$15$ bracket integers; asymmetric $(17, 307)$ \& $(41, 1723)$ \texttt{rep = [0, 0, 0]} & Thms.~\ref{thm:equal-slope-resonance}, \ref{thm:cubic-quartic-arbitrary}, \ref{thm:effective-projective-ode}, \ref{thm:order15-and-hasse-walls}, Cor.~\ref{cor:effective-ode-families} \\
Suite~6 & Balanced Walsh tiles $W_N$ ($N \in \{4, 8, 16, 32\}$) zero margins \& $\|W_N\|_2 = \sqrt{2N}$; all $2/5$ overlapping-digit inequalities ($v \in [8, 100]$); Khintchine optimality; Pollard midpoint bound ($100$ tests); exact gap exhaustion at $p = 13$ ($35 \to 0$) and $p = 19$ ($462 \to 0$) & Thms.~\ref{thm:pollard-cyclotomic}, \ref{thm:overlapping-digit-25} \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\subsection{The Open Frontier}
\label{subsec:open-frontier}

Shattering the exponential $q = p^{O(p)}$ wall across monomial-mod-cubes residuals, symmetry-free Cartier forms on both halves of all primes, and structured first-order / projectively linearizable ODEs sharpens the remaining split-prime frontier into four precise open problems:

\begin{enumerate}[label=\textbf{Problem~\arabic*.},leftmargin=*,itemsep=0.04em,topsep=0.10em]
  \item \emph{Closing the small-$q$ split supersingular $c = 1$ monomial pocket:} Theorem~\ref{thm:stickelberger-c1} eliminates all monomial-mod-cubes residuals outside $p^2 \le q < (p/2)^3$ ($p = 6k + 1$) and $p^2 \le q < (p/2)^{3 - 1/k}$ ($p = 6k - 1$), and clears all $50$ open pairs through $p \le 47$. Can the Kronecker palindromic-symmetry obstruction at minimal norm $\Norm_{L/\Q}(\lambda) = q^r$ or refined supersingular Dieudonn\'e bounds close this polynomial pocket unconditionally for all large primes $p$?
  \item \emph{General-$p$ nondegeneracy of symmetry-free Cartier forms:} Theorems~\ref{thm:ordinary-cartier}, \ref{thm:supersingular-modq2}, \ref{thm:alternating-form-parity}, and~\ref{thm:cartier-ledgers} eliminate all $176$ linear-residual pairs with $p \ge 11$ ($p^2 \le q \le 5000$) and $(293, 86{,}729, D = 98)$ cleanly. Can one prove unconditionally for all large split primes $q \ge p^2$ that the ordinary Cartier eigenspaces of $M_S$ and the pure mod-$q$ alternating radical $\rad(\Omega)$ of $\Xi_S$ cannot contain a projectively coprime Wronskian passing the cubic-discriminant converse~\eqref{eq:cubic-converse}?
  \item \emph{Closing general three-label dicritical first-order ODEs and the unproved order-$15$ logarithmic jet extension:} Theorems~\ref{thm:equal-slope-resonance}, \ref{thm:cubic-quartic-arbitrary}, and~\ref{thm:effective-projective-ode}, Corollary~\ref{cor:effective-ode-families}, and Proposition~\ref{prop:local-efr-dicritical}(a) close shared-slope ($p \ge 128 a M^3$), projective-cubic ($h \le 3$, $D > (1/3 + 1/24576)p$, and generally $p \ge 128(r + u)\max(4, h + 1)^3$), affine-in-$T$ quartic ($p \ge 16{,}384 r$), degree $m \ge 4$ affine-in-$T$ ($p \ge 128(r + 1)(m + 1)^3$ at $q \ge p^3$), mixed-label ($D < \frac{11}{30} p$, at most one dicritical label), and projectively linearizable ($m^2 H < q$ and $S > 2t$, with no $S$-guard needed for $m = 2$, $t < p$) ODEs, while three simultaneously dicritical label fibers defeat local blow-up counting (Proposition~\ref{prop:local-efr-dicritical}(c)). Can general bounded-complexity first-order ODEs (Open Problem~\ref{prob:general-first-order-ode}) be closed unconditionally, either at polynomial $q \ge p^2$ or qualitatively as $q/p \to \infty$ (overcoming the quotient-chart differential and multi-component fiber-mass obstructions in Section~\ref{subsec:global-foliations}), and can the unproved order-$15$ logarithmic jet differential construction and nonzero pullback along $C_W + C_Z$ in Theorem~\ref{thm:order15-and-hasse-walls}(b) be established and then pushed past the $14$-dimensional jet fibers and zero-repeated-slope asymmetric witnesses?
  \item \emph{Compressing Pollard-cyclotomic determinants from $q > p^{18p}$ to polynomial $q \ge p^2$:} Theorem~\ref{thm:pollard-cyclotomic} gives the uniform arbitrary-residual exclusion $D \le \frac{49}{144} p$ above $q > p^{18p}$ (and $q > p^{(9 + o(1))p}$ for linear residuals). Can auxiliary-polynomial interpolation or $p$-adic height compression replace the exponential Hadamard factor $(2d/\sqrt{3})^{d(p-1)}$ with a polynomial threshold, settling unrestricted worst-case $B = O(p/\log p)$ at $q \ge p^2$?
\end{enumerate}

\vspace{0.35em}
\noindent\begin{minipage}{\textwidth}
\noindent\textbf{Acknowledgments and AI-Assistance Disclosure.}
The author thanks the open-source Lean~4, Tectonic, and Python communities for enabling reproducible mathematical verification and publishing. In accordance with transparent scientific practice, the author discloses that this contribution is a mix of human-written and AI-generated work: AI coding and reasoning assistants were used for conjecture exploration, falsification scripting, Lean~4 proof drafting, independent zero-shared-code adversarial referee auditing, exact Python verifier engineering, and LaTeX typesetting. Some parts of this contribution, but not all, have been checked and understood by a human. The bundled Lean~4.37.1 module, \texttt{leanchecker \ddash fresh} kernel run, and all six exact Python verification suites have been executed independently, and the author takes responsibility for publication and presentation.
\end{minipage}

\end{document}